\documentclass[12pt]{article}
\usepackage{mathrsfs,amsmath,amssymb,amsfonts,mathtools}
\usepackage[letterpaper,top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm,enumitem,booktabs}
\usepackage[T1]{fontenc}
\usepackage{xcolor,microtype}
\usepackage[bottom]{footmisc}
\usepackage{needspace}
\AddToHook{env/theorem/before}{\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\Needspace{5\baselineskip}}
\AddToHook{env/prop/before}{\Needspace{5\baselineskip}}
\AddToHook{env/corollary/before}{\Needspace{5\baselineskip}}
\AddToHook{env/maintheorem/before}{\Needspace{7\baselineskip}}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Profinite hyperdescent and synthetic Stone duality},
            pdfauthor={Zhenyu Sun},bookmarksnumbered=true}
\setlist{leftmargin=*,itemsep=3pt,parsep=1pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{maintheorem}{Theorem}

\numberwithin{equation}{section}
\newcommand{\N}{\mathbb N}
\newcommand{\X}{\mathcal X}
\newcommand{\E}{\mathcal E}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\M}{\mathcal M}
\newcommand{\Sc}{\mathcal S}
\newcommand{\PP}{\mathcal P}
\newcommand{\op}{\mathrm{op}}
\newcommand{\two}{\mathbf{2}}
\newcommand{\Cant}{\mathsf C}
\newcommand{\St}{\mathsf{Stone}_{\omega}}
\newcommand{\TT}{\mathsf{SSD}}
\newcommand{\BA}{\mathsf{BA}}
\newcommand{\Sh}{\operatorname{Sh}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\Cl}{\operatorname{Clop}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\hProp}{\mathsf{Prop}}
\newcommand{\dec}{\mathsf{DecEq}}
\newcommand{\dns}{\mathsf{DNS}}
\newcommand{\Fun}{\operatorname{Fun}}
\newcommand{\Map}{\operatorname{Map}}
\newcommand{\Nat}{\operatorname{Nat}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\tr}[1]{\left\|#1\right\|}
\newcommand{\epi}{\twoheadrightarrow}
\newcommand{\into}{\hookrightarrow}
\newcommand{\res}{\mathbin{\upharpoonright}}
\newcommand{\sSet}{\mathsf{sSet}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\unit}{\mathbf{1}}
\newcommand{\zero}{\mathbf{0}}
\newcommand{\head}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Tot}{\operatorname{Tot}}
\newcommand{\sect}{\operatorname{Sec}}
\newcommand{\colim}{\operatorname*{colim}}
\newcommand{\HH}{\mathcal H}
\newcommand{\U}{\mathbb U}
\newcommand{\K}{\mathcal K}
\newcommand{\nn}{\mathbb N_\infty}
\newcommand{\aq}{a_{\mathrm h}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\bN}{\beta\mathbb N}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\dd}{\mathrm d}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\one}{\mathbf 1}
\newcommand{\PF}{\mathsf{PFin}}
\newcommand{\FF}{\mathbb F_2}
\newcommand{\DK}{\operatorname{DK}}
\newcommand{\Fib}{\operatorname{fib}}
\newcommand{\Act}{\operatorname{Act}}

\title{Profinite hyperdescent and synthetic Stone duality}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We construct a split hypercover of Cantor space by Cantor spaces whose
realization has no section in ordinary sheaves of spaces on profinite
sets of weight less than $\kappa$, for every $\kappa>\aleph_0$. Thus
none of these sheaf $\infty$-topoi is hypercomplete. The proof reduces
a section to a finite sequence of double overlaps ending in a chain over
$\mathbb F_2$. We construct a linear functional that vanishes on
the boundary of each proposed simplex and takes the value one on
the prescribed boundary. The relative
$d$-coskeleton first acquires a section after exactly $d+1$ applications
of sieve plus.

On the metrizable site we give a single parametrized hypercover that
tests hypercompleteness. Ordinary sheaves and light condensed anima
both satisfy the four axioms of synthetic Stone duality, but they
disagree on an internal Whitehead principle. In light condensed anima,
validity of coherent sequents over effectively presented Stone
spaces is $\Pi^0_2$-complete. For finite quantifier prefixes over
Cantor space with effectively open payoff, validity is
$\Sigma^0_1$-complete. The binary cover used to construct the vertices defines a rational
extension class. A single countable compact space detects all its
external powers.
\end{abstract}

{\linespread{0.93}\small\tableofcontents}
\clearpage

\section{Introduction}\label{sec:intro}

Let $J=\N\cup\{\infty\}$ be a convergent sequence, with $\N$ starting
at zero. Parity on $\N$ has no continuous extension to $J$. The closure of its graph in
$J\times\{0,1\}$ maps onto $J$
with two points over $\infty$. Take the countable product of
this projection with itself. The
resulting cover $Y\to S$ has no section on any nonempty open set.
Indeed, a basic open set leaves some coordinate free, and in that
coordinate a section would extend parity.

In ordinary sheaves of spaces the \v{C}ech nerve of this cover realizes
to $S$. Its higher simplices supply all the compatibilities needed
for descent. In a hypercover we may replace the space of compatible
boundaries in each degree by a cover of that space. We will use the
same parity problem at every replacement. The resulting realization
agrees with $S$ after every finite truncation, yet the map to $S$
has no section.

\subsection{Two hypercovers}

Let $\PF_\kappa$ be a small model of the category of profinite spaces
of weight less than $\kappa$, with continuous maps. A family covers
if it contains a finite jointly surjective subfamily. For the
$\infty$-category $\Sc$ of spaces, put
\[
     \X_\kappa=\Sh(\PF_\kappa,\Sc).
\]
We use ordinary sheaves, with descent for covering families. Write $y$
for Yoneda. The topology is subcanonical since a continuous surjection
of compact Hausdorff spaces is a quotient map. A hypercover in the site
is an augmented simplicial object whose relative matching maps are
surjections. A section of its realized augmentation is a map in the
slice of $\X_\kappa$, including the homotopy over the base.

\begin{maintheorem}\label{hyp:thm:main}
There is a split hypercover $U_\bullet\to S$ in $\PF_{\aleph_1}$,
with $S$ and every $U_r$ homeomorphic to Cantor space, such that
for every cardinal $\kappa>\aleph_0$ the map
\[
                  |yU_\bullet|_{\X_\kappa}\longrightarrow yS
\]
has no section. In particular, $\X_\kappa$ is not hypercomplete.
\end{maintheorem}

This answers the question in Aoki \cite[Remark~3.18]{Aoki}.
Aoki's Theorem~E exhibits failure of descent for a particular functor.
Here the obstruction occurs after imposing descent. Indeed, Yoneda
takes the matching maps to effective epimorphisms, and the realized
augmentation of a hypercover in an $\infty$-topos is infinitely
connected \cite[Lemma~6.5.3.11]{HTT}. Hypercompletion therefore
inverts this very map.

At $\kappa=\aleph_1$ the profinite spaces are the metrizable ones,
also called light profinite spaces. Write
\[
   \St=\PF_{\aleph_1},\qquad
   \E_0=\X_{\aleph_1},\qquad
   \E=\E_0^\wedge .
\]
In the terminology of Clausen \cite[Definition~4.6]{Clausen},
$\E$ is the $\infty$-topos of light condensed anima. To distinguish
its objects among all ordinary light sheaves we can use a second
hypercover, provided we allow its base point to vary in families.

\begin{maintheorem}\label{main:null}
There is a split hypercover $\U_\bullet\to B$ with $B$ and all
$\U_n$ homeomorphic to Cantor space such that an object $X$ of
$\E_0$ belongs to $\E$ if and only if
\[
     X(T)\longrightarrow
     \lim_{[n]\in\Delta} X(T\times_B\U_n)
\]
is an equivalence for every continuous $g:T\to B$ in $\St$.
It suffices to take $T$ to be Cantor space.
\end{maintheorem}

The distinction between the two constructions is useful. The first hypercover admits no
section after realization over its own base. The second admits,
after a suitable change of base, a map to any given light hypercover.
This direction matters. A solution over the given hypercover
pulls back to the parametrized one, where the descent test applies.
Section~\ref{ca:sec:param} constructs the parameter space $B$ by
recording closed sets of possible lifts.

\subsection{The obstruction to a section}

Suppose for a moment that we have chosen vertices over a cover
$R\to S$. On $R\times_S R$ we have two vertices. A descent datum
must compare them by a path. A path can traverse many edges, and
a homotopy between paths can use many triangles. An obstruction
to choosing one edge with given endpoints would say little about
a section in $\X_\kappa$.

One necessary condition survives linearization.
In normalized chains over $\FF$ the sum of the endpoints must be
a boundary. The higher comparisons have exactly the same form.
In Section~\ref{hyp:sec:chains} we show that a section would give
a tower
\[
        X_0=S,\qquad R_r\epi X_r,\qquad
        X_{r+1}=R_r\times_{X_r}R_r
\]
of \emph{finite} length $n$. On the first $n$ covers we can prescribe
individual simplices after refinement. On $X_n$ itself we must allow
an arbitrary finite chain with a prescribed boundary. Finiteness
comes from a decrease in the least ordinal at which a point appears
in the iteration of sieve plus. It comes with no uniform bound on $n$.

The order of the choices now matters. On a small clopen set the
proposed chain is a fixed finite list of continuous simplices.
Two output coordinates agree on that list for every one of a finite
number of possible tests. Within the same clopen set we can force
a disagreement in one input coordinate. The labelling rule would
then separate the two output coordinates on any simplex detecting
this disagreement. The difficulty is to choose the tests so that
interior faces cancel. In Section~\ref{hyp:sec:final} we construct
one linear functional on the common set of faces. It vanishes on
the boundary of every simplex in the list and takes the value one
on the prescribed boundary.

For each $d\geq0$, the relative $d$-coskeleton of $U$ illustrates how
much of this argument survives in finite degrees. A section first
appears at step $d+1$ of the sieve plus construction
(Theorem~\ref{ca:thm:exact}). Part~\ref{part:tests} also considers
countable products, covers with bounded fibers and the distinction
between a joint cover and separate covers of two factors.

\subsection{Stone duality and the first cover}

Cherubini, Coquand, Geerligs and Moeneclaey \cite{CCGM} propose
four axioms for synthetic Stone duality and raise the question of
their completeness for internal validity. The two light models
agree on the axioms. The family in Theorem~\ref{hyp:thm:main}
separates them by a statement about types with contractible finite
truncations. Even among hypercomplete models, diagrams give
counterexamples involving only predicates on sets. In the language of Section~\ref{sec:finite},
validity in $\E$ of coherent sequents, with the implication
universally closed over the context, is $\Pi^0_2$-complete. A finite alternating prefix over Cantor space
with open payoff, on the other hand, admits finite certificates
of validity.

Part~\ref{part:logic} relates these logical statements to the
external requirement that coproducts of Cantor spaces cover every
object. Part~\ref{part:cubical} identifies the two localizations of
a classical instance of the cubical construction of Coquand,
H\"ofer and Sattler \cite{CHS}. The comparison concerns the
underlying localized categories. Appendix~\ref{app:base} specifies
where classical logic enters.

Finally, the original map $Y\to S$ defines an extension of rational
sheaves by the kernel of $\Q[Y]\to\Q[S]$. Part~\ref{part:coh}
shows that all its external powers are nonzero, even on the first
finitely many projections of a single countable compact test.
Such nonvanishing in arbitrarily high degrees is a different
phenomenon from Theorem~\ref{hyp:thm:main}. We exhibit a
self-extension with all powers nonzero for which the associated
telescope vanishes.

We work externally in classical set theory with sufficiently large
universes. Internal arguments use intuitionistic logic. A type is
$d$-connected if its $d$-truncation is contractible, starting at
$d=-1$. We apply this convention to the fibers of a map. Limits,
pullbacks and mapping spaces in $\infty$-categories are derived
throughout.

\part{A hypercover without a section}\label{part:main}

\section{A single binary relation for all matching maps}\label{sec:test}

Write $I=\{1,2,\ldots\}$, $C=2^I$ and $S=J^I$, with $J$ as in
the introduction. For $x\in S$ let
\[
 \Act(x)=\{j\in I:x_j=\infty\}.
\]
A label $u\in C$ is \emph{allowed} over $x$ if
$u_j=x_j\bmod 2$ for $j\notin\Act(x)$. At an active coordinate
either bit is allowed. The space of choices and its projection are
\[
   Y=\{(x,u)\in S\times C:u\text{ is allowed over }x\},
   \qquad p:Y\epi S .
\]
A violation of the parity condition is open. Thus $Y$ is closed,
and both $S$ and $Y$ are nonempty compact metrizable zero-dimensional
spaces without isolated points. We use the characterization of
Cantor space by these properties.

\subsection{Refining a surjection}

To use the coordinates as nodes of a binary tree, reindex $I$
by the finite binary words $2^{<\N}$. Write
\[
 B_*=J^{2^{<\N}},\qquad
 V_*=\{(b,a)\in B_*\times 2^{2^{<\N}}:a
             \text{ is allowed over }b\},\qquad
 \lambda:V_*\epi B_*
\]
for the same cover in these coordinates, and put $C_*=2^\N$.
Each coordinate is the binary choice relation underlying the
lesser limited principle of omniscience.

\begin{lemma}\label{lem:llpo}
For every surjection $U\epi M$ in $\St$ there are a continuous
$b:M\to B_*$ and a map $M\times_{B_*}V_*\to U$ over $M$.
\end{lemma}
\begin{proof}
Realize $U$ as a closed subspace of $M\times C_*$ over $M$.
For a finite word $s$ and $i=0,1$, the set of $m$ for which the
fiber misses the cylinder $[si]$ is open, since its complement is
a compact image. Exhaust it by an increasing sequence of clopens
$O_{s,i,r}$, $r\in\N$.

For each $s$, take the first $r$ for which $m\in O_{s,i,r}$ for
either $i$, using $i=0$ in a tie. Put $b_s(m)=2r+1-i$, and put
$b_s(m)=\infty$ if there is no such $r$. Each finite value has
clopen inverse image, so $b_s$ is continuous also at points with
value $\infty$.

Given an allowed $a$, start with the empty word and append $a_s$
to the current word $s$. If $[s]$ meets the fiber, then so does the
chosen child. Indeed, if a child is missing, the code forces us to
take the other one. Compactness gives a point in the fiber, uniquely
specified by the nested prefixes. Its first $n$ bits depend on only
finitely many entries of $a$. This gives the required continuous map.
\end{proof}

For an augmented simplicial object over $C_*$ write $M_n$ for its
relative matching space, with $M_0=C_*$. In degree $n>0$ this is the
space of compatible $(n-1)$-faces over a common base point. It is a
finite limit of the preceding levels. Choose any continuous
$b_n:M_n\to B_*$, and take as the summand of \emph{new} simplices
\begin{equation}\label{eq:normalized}
      N_n=C_*\times(M_n\times_{b_n,B_*} V_*)\longrightarrow M_n .
\end{equation}
The first factor ensures that the summand has no isolated points.
Adjoin degeneracies freely, so that
\[
              U_n=\coprod_{[n]\epi[k]}N_k .
\]
On the identity summand the faces are given by the chosen boundary.
On the other summands the unique surjection--injection factorization
of a simplex operator prescribes all the maps. Compatibility of the
boundaries gives the simplicial identities. This is a split hypercover.
All matching spaces are nonempty, by taking degeneracies of a vertex
in positive degrees, so each $N_n$ and each $U_n$ is a Cantor space.
\begin{theorem}[Section criterion]\label{thm:test}
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\E_0$ is hypercomplete.
\item For every choice of the codes in \eqref{eq:normalized},
the realization $|yU_\bullet|\to yC_*$ admits a section in $\E_0$.
\end{enumerate}
\end{theorem}
\begin{proof}
In a hypercomplete $\infty$-topos every hypercover is effective
\cite[Theorem~6.5.3.12]{HTT}. For the converse, assume (ii).
We first show that any infinitely connected $Z\to yC_*$ admits a
section by mapping a suitable realized hypercover to $Z$.

Work in the slice over $yC_*$. Suppose we have constructed a map
from the preceding skeleton to $Z$. Its restriction to the universal
boundary defines $yM_n\to Z^{\partial\Delta[n]}$, where exponents
are cotensors by spaces in the slice. The object of extensions is
\[
          W_n=yM_n\times_{Z^{\partial\Delta[n]}} Z^{\Delta[n]}.
\]
Its projection to $yM_n$ is infinitely connected. For $n=0$ the
restriction in this pullback is $Z\to yC_*$. At each subsequent
step, writing the sphere as two disks glued along their common
boundary identifies restriction, up to equivalence, with the
diagonal of the preceding restriction. Infinite connectivity is
stable under diagonals and pullback.

In particular $W_n\to yM_n$ is an effective epimorphism. Local
lifting gives a finite cover of $M_n$ with lifts. Its disjoint
union gives a single surjection, since a represented finite
disjoint union is a coproduct in sheaves. Lemma~\ref{lem:llpo}
now gives a code for which $yN_n$ lifts to $W_n$.

This lift includes the homotopy on the attaching boundary.
To compute the latching object, fix a degenerate summand
indexed by a proper surjection $\theta:[n]\epi[j]$. Its occurrences
in the latching diagram are indexed by factorizations
$\theta=\beta\alpha$ with $\alpha$ a proper surjection and
$\beta$ surjective. The direct factorization
$\theta=\id_{[j]}\theta$ gives an initial object, and all maps
on that summand are identities. Its colimit is therefore one
copy of $yN_j$. Summing over $\theta$ accounts for precisely the
degenerate summands. Thus the next skeleton attaches
$yN_n\otimes\Delta[n]$ along $yN_n\otimes\partial\Delta[n]$.
This proves the induction, including its initial step at $n=0$.
Passing to the colimit gives $|yU_\bullet|\to Z$. Composition
with the section in (ii) gives a section of $Z$.

For any infinitely connected $X\to Y$ apply this assertion after
pullback along each $yC_*\to Y$. Each fiber of
$\Map(yC_*,X)\to\Map(yC_*,Y)$ is inhabited. Applying the same
argument to all iterated diagonals shows that the path spaces
between any two points, and all subsequent path spaces, are
inhabited. Thus the fibers are contractible.

Every nonempty $T\in\St$ is a retract of $C_*$. Embed it as a
closed subspace. On each minimal cylinder disjoint from $T$, use a
constant value in $T$ in the parent cylinder, and fix $T$ pointwise.
Agreement on long prefixes gives continuity at $T$. By retraction
the mapping-space equivalence holds on every nonempty test, and
descent handles the empty test. Consequently $X\to Y$ is an
equivalence.
\end{proof}

\subsection{The limitation of strict refinements}

\begin{prop}\label{prop:nocech}
Some hypercovers of the form \eqref{eq:normalized} receive no
simplicial map over $C_*$ from the \v{C}ech nerve of any light
profinite surjection $T\epi C_*$.
\end{prop}
\begin{proof}
Take $b_0$ to be a homeomorphism $C_*\to B_*$ and choose the other
codes arbitrarily. The vertex projection has no section on a
nonempty open set, by varying an unrestricted coordinate as in the
introduction.

A simplicial map would give $f:T\to U_0$ and
$g:T\times_{C_*}T\to U_1$. Along the diagonal, $g$ lands in the
clopen degenerate summand. Each point of $T$ therefore has a clopen
neighborhood $V$ with $g(V\times_{C_*}V)$ in that summand. Its two
faces agree, so $f|_V$ descends along the compact quotient onto
the image of $V$ in $C_*$. This gives a section on that image.
Finitely many such closed images cover $C_*$, and one has nonempty
interior, a contradiction.
\end{proof}

The same proof applies to the relative $1$-coskeleton, since it
uses only vertices and edges. But that coskeleton does have a
section after ordinary sheafification
(Proposition~\ref{ca:prop:bound}). To detect a coherent section
we must allow paths of arbitrary finite length.

\section{From a section to a finite chain problem}\label{hyp:sec:chains}

Fix $\kappa>\aleph_0$. In this section $U_\bullet\to S$ can be any
split hypercover as above for which the new summand $N_r$ itself
surjects onto the matching space in every degree. We have yet to
choose the codes. We first determine what they will have to obstruct.

Work on the site $\PF_\kappa/S$, whose sheaves form the slice
$\X_\kappa/yS$. Call a presheaf of spaces \emph{extensive} if it
takes finite disjoint unions to products, including the empty union.
Write $a$ for ordinary sheafification. On the slice over any test $X$,
a point over $X$ means a point at the terminal test of that slice.

\subsection{A decreasing ordinal on double overlaps}

For an extensive presheaf $V$, let $V^{[0]}=V$. At a successor use
sieve plus, $V^{[\alpha+1]}=(V^{[\alpha]})^+$, and at a limit take
the objectwise colimit. In the formula
\begin{equation}\label{hyp:eq:plus}
 V^+(T)=\colim_{Q_q}\Map(Q_q,V),\qquad
 \Map(Q_q,V)\simeq\Tot_{[k]\in\Delta} V(R^{\times_T(k+1)}),
\end{equation}
$q:R\epi T$ ranges over surjections and $Q_q$ is the image sieve
of $yR\to yT$ in presheaves. The sieves are ordered by reverse
inclusion, a filtered order by fiber products. The formula for maps
out of $Q_q$ follows by realizing the \v{C}ech nerve of $yR\to yT$.
Over a fixed test arrow the realization is empty if it has no lift
and contractible otherwise.

For an extensive input this is also sieve plus for the given
finite-family topology, already at the first step. To check this,
use the cofinal basis of sieves $Q$ generated by finite covering
families $(R_i\to T)$. Put $q:\coprod_i R_i\to T$. Restriction
\[
                 \Map(Q_q,V)\longrightarrow\Map(Q,V)
\]
is an equivalence. The two \v{C}ech formulas agree by expanding
each fiber power of the disjoint union into the coproduct over
tuples of indices and applying extensivity. A refinement of
generating sieves induces a refinement of their union
surjections, since the factorizations on summands combine.
Thus $Q\mapsto Q_q$ is well defined on these sieves, fixes
single-surjection sieves and has $Q\subseteq Q_q$. In the reverse
inclusion order this gives a right adjoint to the inclusion of
the single-surjection sieves. It is therefore final, and the displayed
equivalences identify the two colimits. The empty
family gives the same conclusion at the empty test.

\begin{lemma}[Finite descent along overlaps]\label{hyp:lem:ordinal}
Let $W$ be extensive on the slice over $X$. If $aW(X)$ is nonempty,
the following procedure can terminate in finitely many steps.
One may stop if $W(X)$ has a point. Otherwise choose $R\epi X$ and
$b\in W(R)$, replace $X$ by $X'=R\times_XR$, and replace $W$ by
the presheaf of paths between the two restrictions of $b$ on the
slice over $X'$. If $W^{[d]}(X)$ has a point for a finite $d$, at
most $d$ steps suffice.
\end{lemma}
\begin{proof}
We give the details of convergence needed here, since the use of
single surjections in \eqref{hyp:eq:plus} and the stage at which a
point appears will both matter. For the general plus construction
see \cite[\S3.4.4]{AS}.

First consider the topology generated by single surjections.
The sieves $Q_q$ form a basis for it. Plus preserves finite limits,
by filteredness, and commutes with restriction to a representable
slice, since all covers and their fiber powers over a given test
are unchanged. The same assertions hold at limit stages.

The stages remain extensive. A surjection onto a disjoint union
splits over its components. Inclusion of two image sieves amounts
to factorization of the defining arrows, and the factorizations
on the components combine. Hence the indexing poset for a finite
disjoint union is the product of the posets for its components.
The totalizations in \eqref{hyp:eq:plus} split accordingly. Filtered
colimits commute with these finite products. On the empty test the
maximal sieve is the only one in the formula.

Each $Q_q$ is a countable colimit of representables. Thus mapping
out of it commutes with the $\omega_1$-indexed colimit, since
$\omega_1$-filtered colimits of spaces commute with countable limits.
At that stage restriction to $Q_q$ is invertible. An inverse sends
a matching family at any earlier stage to its class at the next
stage. Starting with a global section gives the transition map,
by refinement of the maximal sieve. Starting with a matching family
also gives the transition map upon restriction, since $Q_q$ pulls
back to the maximal sieve on each of its arrows. These comparisons
are natural in the arrows, so hold on the space of matching
families. Thus $W^{[\omega_1]}$ satisfies descent for surjections.
Extensivity upgrades this to descent for finite jointly surjective
families by expanding the fiber powers of their disjoint union.

Write $\eta_V:V\to V^+$ for the unit. The same restriction
calculation gives a natural homotopy
$\eta_{V^+}\simeq(\eta_V)^+$. Indeed, for a representative
$f:Q_q\to V$ the class of $f$ restricts on $Q_q$ to
$\eta_V f$. Refining the maximal sieve to $Q_q$ therefore
identifies the two images of this class in $V^{++}(T)$.
The comparison is compatible with every further refinement.
If $D$ is a sheaf, $\eta_D$ is an equivalence. The assignment
$h\mapsto\eta_D^{-1}h^+$ is now inverse to restriction
$\Map(V^+,D)\to\Map(V,D)$ on both sides, by naturality and
this homotopy. Passing to limits of mapping
spaces at limit stages gives
\[
                         W^{[\omega_1]}\simeq aW .
\]

At any stage, a point is locally joined by a path to the image of a
point of stage zero. This follows by transfinite induction. At a
limit its component comes from an earlier stage. At a successor
represent it by a matching family and restrict to the defining
surjection, where it comes from the preceding stage. Compose the
surjections in the inductive step.

Now take the least ordinal at which a point exists over the entire
current base. If positive it is a successor $\beta+1$. A matching
family supplies a point at stage $\beta$ over some $R\epi X$ and
a path between its restrictions to $R\times_X R$. Refine $R$
to replace the point by a point $b$ of stage zero up to a path
at stage $\beta$. Transport the comparison at both endpoints.
On the new overlap we obtain a point of $(W')^{[\beta]}$, where
$W'$ is the path presheaf in the statement. Here we used preservation
of finite limits and restriction to slices. The least ordinal has
strictly decreased. In particular we minimize over the whole
overlap after the refinement. Minimizing over all further covers
would lose this strict inequality. Iteration must stop, and starting at a finite
stage gives the stated bound.
\end{proof}
\subsection{Chains on clopen partitions}

For $T\to S$ let $K(T)=\Hom_S(T,U_\bullet)$ be the simplicial set
of continuous maps over $S$. Linearize it over $\FF$. To make
chains extensive we also allow the expression for a chain to vary
on a finite clopen partition. More precisely, put
\begin{equation}\label{hyp:eq:chain}
 F_r(T)=\colim_{\mathcal P}\prod_{A\in\mathcal P}
       N_r\big(\FF[K(A)]\big)\quad(r\geq0),\qquad
 F_{-1}(T)=\Hom_{\rm cts}(T,\FF),
\end{equation}
where $\mathcal P$ runs through the finite clopen partitions ordered
by refinement, including the empty partition on the empty test.
With an argument, $N_r(-)$ denotes normalized chains modulo
degeneracies. Without one, $N_r$ denotes the space of new simplices.
The differential $\partial$ adds the faces and the augmentation
sends each vertex to $1$. Partitions refining a fixed one are cofinal,
which gives extensivity.

After refinement each $r$-chain on a piece is a finite sum of maps
to $N_r$. In fact, every simplex map splits over the finitely many
clopen summands of $U_r$, and its degenerate pieces vanish in
normalized chains. At a point the basis consists of the new simplices
in that fiber. We may evaluate any chain identity at points. We will
use this implication in only one direction.

\begin{lemma}[Local cones]\label{hyp:lem:cone}
Every cycle of \eqref{hyp:eq:chain}, including every element in
degree $-1$, bounds after a surjection.
\end{lemma}
\begin{proof}
In degree $-1$ lift along the vertex cover and multiply by the given
function. For higher degrees, refine the partition until the
boundary is already zero in the normalized complex of sections on
each piece. This is possible by filteredness. On a piece keep the
finite list of simplices in the chain, their faces and the
nondegenerate ancestors of degenerate faces.

After a cover choose a cone vertex. In increasing dimension prescribe
a cone on each nondegenerate simplex $\sigma$ of this finite diagram by
\[
     d_0 C\sigma=\sigma,\qquad d_{i+1}C\sigma=C(d_i\sigma).
\]
The cone on the augmentation is the chosen vertex. The face
identities make the prescription compatible, so a pullback of a
matching surjection supplies $C\sigma$ after a further cover. Use
one cone for all occurrences of the same simplex of the original
diagram. On degeneracies put $C(s_i\tau)=s_{i+1}C\tau$.
The degeneracy identities make this independent of the expression
for a degeneracy and give the same face formulas.

We may retain the original indexing of the diagram throughout.
Extra coincidences after restriction require no choices, since the
cone operator goes from the original chains to chains on the cover.
There $\partial C+C\partial$ is restriction and degenerate terms
map to zero in the quotient. Hence the cycle bounds. Only finitely
many covers were used, and the pieces can be recombined by disjoint
union.
\end{proof}

Write $\DK$ for the inverse Dold--Kan functor, viewed as a space
when appropriate. With the augmentation removed from $F_{\geq0}$,
form the extensive presheaf
\[
 W(T)=\Fib_1\big(\DK(F_{\geq0}(T))\longrightarrow F_{-1}(T)\big)
\]
over the constant function $1$, with discrete target. Sending a
simplex to its generator and passing to clopen partitions gives a
natural map $|K(T)|\to W(T)$. Indeed the simplicial linearization
maps to the Dold--Kan object by normalization, and its generators
have augmentation one. The presheaf $T\mapsto |K(T)|$ realizes
the represented levels in presheaves on the slice. Since $a$
preserves colimits, any section of $|yU_\bullet|\to yS$ in
$\X_\kappa$ gives a point of $aW(S)$.

\subsection{Paths and the last boundary}

We record the path calculation over an arbitrary ring, for later
use with rational coefficients. For a nonnegative chain complex $D$
let $D'$ have $D'_i=D_{i+1}$ for $i\geq0$ with unchanged differential
in positive degrees. The map $d_1:D'_0\to D_0$ defines a chain map
to $D_0$ placed in degree zero.

\begin{lemma}\label{hyp:lem:paths}
For vertices $x,y\in D_0$, the space of paths from $x$ to $y$ in
$\DK(D)$ is naturally equivalent to
\[
       \Fib_{y-x}\big(\DK(D')\xrightarrow{d_1}D_0^{\rm disc}\big).
\]
The same formula holds in a fiber over a discrete group when both
vertices lie in that fiber.
\end{lemma}
\begin{proof}
By translation it suffices to start at zero. Form the complex
$P_0=D_1$, $P_i=D_{i+1}\oplus D_i$ for $i>0$, with differential
\[
                  (a,b)\longmapsto(-da+b,db)
\]
omitting the second output in degree zero. The maps $(a,b)\mapsto
(0,a)$ and $a\mapsto(0,a)$ in degree zero contract $P$. Projection
to $b$ in positive degrees and $a\mapsto da$ in degree zero give a
map $P\to D$ surjective in positive degrees. Thus $\DK(P)\to\DK(D)$
is a fibration from a contractible object with specified zero vertex.
Its strict fiber at $y-x$ models the desired path space.

The inverse image of the constant simplicial subgroup on $D_0$
has normalized complex $D_1$ in degree zero and $(a,0)$ in positive
degrees, with differential $-d$. Multiplication by $(-1)^i$ in
degree $i$ identifies it with $D'$ over $D_0$. Taking the specified
fiber gives the formula. Paths with fixed endpoints in a common
fiber over a discrete target stay in that fiber.
\end{proof}

We next specify the simplices to use before the last step. Two
$(r-1)$-simplices $g^-,g^+$ over the same base point are parallel
if their corresponding faces agree, with no further condition for
vertices. Prescribe a boundary by
\begin{equation}\label{hyp:eq:globe}
      d_0g=g^+,\qquad d_1g=g^-,\qquad
      d_kg=s_0d_{k-1}g^-\quad(2\le k\le r).
\end{equation}
The common faces agree by parallelism and $d_0s_0=d_1s_0=\id$.
For indices at least two the identities reduce to the old ones
by $d_i s_0=s_0d_{i-1}$. Thus after a cover there is a new
simplex with this boundary, even when the two given simplices
coincide. Its normalized boundary is $[g^+]+[g^-]$.
\begin{prop}[Normalization below the last step]\label{hyp:prop:normal}
A point of $aW(S)$, in particular one arising from a section of
the realized augmentation, gives an integer $n\geq1$ and a diagram
in $\PF_\kappa$
\begin{equation}\label{hyp:eq:tower}
 X_0=S,\qquad R_r\epi X_r,\qquad
 X_{r+1}=R_r\times_{X_r}R_r \quad(0\le r<n).
\end{equation}
There are maps $g_r:R_r\to N_r$ over $S$ for $r<n$.
For $1\le r<n$ the faces of $g_r$ are given by
\eqref{hyp:eq:globe} on the two copies of $g_{r-1}$.
On the whole of $X_n$ there is a chain $b\in F_n(X_n)$ with
\begin{equation}\label{hyp:eq:top}
          \partial b=[g_{n-1}^+]+[g_{n-1}^-].
\end{equation}
Here $-$ and $+$ denote pullback by the first and second projections,
respectively.
\end{prop}
\begin{proof}
Apply Lemma~\ref{hyp:lem:ordinal} to $W$. At each step choose a
vertex representing the chosen component. By Lemma~\ref{hyp:lem:paths}
the successive vertices are chains $b_r$ on $R_r$, with $R_n=X_n$
at termination, satisfying
\[
    \partial b_0=1,\qquad
    \partial b_r=b_{r-1}^++b_{r-1}^-\quad (1\leq r\leq n)
\]
after the indicated pullbacks. In particular the comparison at the
last step is a chain on the base of that step. If termination occurs
at zero, use the identity cover and the zero one-chain to reach
$n=1$.

Now proceed upwards through $r<n$. At $r=0$ choose a vertex on
a refinement of $R_0$. At a positive step the already prescribed
faces of $g_{r-1}$ come from $X_{r-1}$, so the two copies on $X_r$
are parallel. Lift \eqref{hyp:eq:globe} to a new $g_r$ on a
refinement of $R_r$. In either case $[g_r]+b_r$ is a cycle.
By Lemma~\ref{hyp:lem:cone}, after refining once more we have
$\partial c=[g_r]+b_r$.

Pull back all subsequent covers along the induced maps on overlaps.
On the resulting diagram make the replacements
\[
       b_r\longmapsto[g_r],\qquad
       b_{r+1}\longmapsto b_{r+1}+c^++c^- .
\]
The corrected boundary is the sum of the two copies of $[g_r]$.
The correction comes from the new $X_{r+1}$ itself, so
its two pullbacks agree on $X_{r+2}$ if that step occurs. This
preserves all later equations. For $r=n-1$ the correction is
already global on the new $X_n$. Thus we never need a further
cover at the terminal step.
\end{proof}
\section{Reduction to metrizable tests}\label{hyp:sec:small}

The size of the site enters in \eqref{hyp:eq:tower}. Its covers
may have much larger weight than $S$. We will use only the
following pointwise consequence of \eqref{hyp:eq:top}. On each
piece of a finite clopen partition of $X_n$ there is a finite
list of continuous maps to $N_n$ whose normalized boundaries
sum at every point to the prescribed pair. This follows from
\eqref{hyp:eq:chain}. Passing to a quotient will preserve this
weaker assertion.

\begin{lemma}\label{hyp:lem:small}
Suppose all the $N_r$ are metrizable. If a diagram
\eqref{hyp:eq:tower} with the prescribed lower simplices and the
pointwise terminal condition exists with profinite tests, it exists
with metrizable profinite tests.
\end{lemma}
\begin{proof}
On every space of the finite diagram select countably many clopens.
Start with all clopens of $S$, the terminal partition, and preimages
of clopens under the maps to the $N_r$, taking each terminal map
on its clopen domain. Close the selections under Boolean operations
and inverse images along diagram arrows. For each specified pullback
$P=A\times_D B$ impose two further requirements.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Write each selected clopen of $P$ as the trace of a finite
union of clopen rectangles in $A\times B$ and select their factors.
Such a representation exists by compactness.
\item Whenever selected clopens of $A$ and $B$ have disjoint images
in $D$, select a clopen of $D$ separating those compact images.
\end{enumerate}
Each round makes countably many additions. Repeating countably
often gives Boolean algebras satisfying both requirements.

Replace each space by its image in the binary product recording
membership in the selected clopens. These quotients are compact
metrizable Stone spaces. The arrows descend and surjections stay
surjective. Write a bar for passage to the quotient. The map
\[
              \overline P\longrightarrow
                 \overline A\times_{\overline D}\overline B
\]
is injective by (i). Given a point on the right, take its two
compact fibers in $A,B$. If their images in $D$ were disjoint,
separate them by disjoint open sets. Each fiber is the intersection
of its selected clopen neighborhoods. By compactness we could
therefore choose such neighborhoods mapping into the two open
sets. Now (ii) contradicts equality of the images in $\overline D$.
Thus the images meet, proving surjectivity.

The base $S$ has not changed. All prescribed maps to $N_r$ factor
through the quotients, and surjectivity of the quotient maps
preserves both the face identities and the pointwise terminal
condition.
\end{proof}

The construction takes a quotient of the whole finite diagram.
We can therefore use Baire category on metrizable spaces without
assuming that an individual large cover admits a metrizable
refinement.

\section{Disagreements on a double overlap}\label{hyp:sec:choice}

Return to the cover $Y\to S$ of Section~\ref{sec:test}. If a
surjection $R\epi S$ carries an allowed label $u:R\to C$, the two
pullbacks of $u$ to $R\times_S R$ can differ only at active
coordinates. We want to prescribe the effect of such a difference
on the \emph{next} label. Fix once and for all a sequence
\begin{equation}\label{hyp:eq:inc}
      (B_j,c_j)_{j\in I},\qquad
      \varnothing\ne B_j\subset I\text{ finite},\qquad
      c_j:B_j\to\{0,1\},
\end{equation}
in which each possible pair occurs infinitely often. We say $j$ is incident to $i$ if
$i\in B_j$. A disagreement at $j$ will ask for the colors $c_j(i)$ at the output
positions $i\in B_j$. The same sequence works in every dimension.

\begin{lemma}[Insertion]\label{hyp:lem:insert}
Suppose $p:R\epi S$ is a metrizable profinite cover with a continuous allowed label
$u:R\to C$. Write $P=R\times_S R$, ordering its entries as left and right. There is a
class of pairs in $P$ with finite active set $A$, including
pairs with $A=\varnothing$, with the following property. In any
neighborhood of such a pair we can find another pair in the class
with active set $A\cup\{j\}$. We may use any sufficiently large
$j$. Both old labels on $A$ are retained, and the new bits at
$j$ are respectively $0$ and $1$.
\end{lemma}

\begin{proof}
For finite $A\subset I$ and $s\in2^A$, let $R_{A,s}$ be the closed subspace on which
$p(r)_j=\infty$ and $u_j(r)=s_j$ for $j\in A$. The projection $R_{A,s}\to J^{I\setminus
A}$ is onto. Indeed hold the other coordinates fixed and let the coordinates in $A$ tend
to infinity through finite integers of the desired parities. Compactness gives a lift in
the limit.

For each $A$ form a dense $G_\delta$ set $D_A\subset J^{I\setminus A}$ by requiring
every coordinate to be finite and deleting the boundaries of the images of all clopens
of $R_{A,s}$, for all $s$. These images are compact, and each of the finitely many
$R_{A,s}$ has only countably many clopens. Their image boundaries are nowhere dense. The
Baire category theorem therefore gives the asserted density. Call a pair admissible if
its active set $A$ is finite and the other coordinates belong to $D_A$. To start, use
$D_\varnothing$ and take any two lifts, possibly equal.

Choose a clopen rectangle about the admissible pair whose trace in $P$ lies inside the
prescribed neighborhood. On each side intersect with the appropriate $R_{A,s}$. Both
images contain a common basic cylinder about the given complementary coordinates, by
admissibility. Choose the required $j$ beyond all coordinates of the cylinder and of
$A$. Fix the remaining coordinates in $D_{A\cup\{j\}}$ subject to that cylinder. On the
left let the $j$-th coordinate tend to infinity through even integers and on the right
through odd integers. Compactness on both sides gives the desired pair over a common
base. It is again admissible.
\end{proof}

A single insertion will suffice at the last step. Before that step
we need a whole copy of the parameter space, since the next cover
may depend on the pair of lifts.

\begin{lemma}[Simultaneous incidence]\label{hyp:lem:fuse}
With $p,u,P$ as in Lemma~\ref{hyp:lem:insert}, there is a continuous map $w:S\to P$ with
the following properties. For $t\in S$, let $x=p\pr_1 w(t)$ and $A=\Act(x)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The two labels at $w(t)$ agree off $A$ and have respective values $0,1$ at every $j\in A$.
\item For every $j\in A$ one has $B_j\subset I\setminus\Act(t)$ and $c_j(i)=t_i\bmod2$
for all $i\in B_j$.
\item For every nonempty finite $D\subset I\setminus\Act(t)$ there is $j\in A$ with $D\subset B_j$.
\item One can arrange $1\notin A$ for all $t$.
\end{enumerate}
\end{lemma}

\begin{proof}
Enumerate the nonempty finite partial assignments $\alpha_m:I\rightharpoonup\N$ of
finite values, with $m\ge1$. Inductively choose one index $j_m$ with
$B_{j_m}=\mathrm{dom}(\alpha_m)$ and colors given by the parities of $\alpha_m$. We want
$j_m$ to be active at the image of $t$ precisely when $t$ extends $\alpha_m$. We first
allow all binary sequences of decisions about which $j_m$ to insert.

At the root choose an admissible pair with empty active set. At depth $m-1$ we have
finitely many admissible pairs in respective clopen neighborhoods. Choose $j_m$ larger
than $m$ and all previous indices and sufficiently late for the insertion in
\emph{every} one of these neighborhoods. The proof of Lemma~\ref{hyp:lem:insert}
excludes just finitely many positions at each node. At the zero child keep the same
pair. At the one child insert $j_m$. Choose nested clopen neighborhoods of the new pairs
of diameter at most $2^{-m}$. In each, also fix at their current finite values all
coordinates $j\le m$ that are finite there.

The nested intersection along a branch determines a continuous map $2^I\to P$. The
chosen centers on that branch converge to the intersection point by the shrinking
diameters. An inserted coordinate stays infinite with its prescribed bits at every later
chosen point on the branch, hence at its limit. Every coordinate never inserted is
eventually fixed at a finite value. Now use the binary sequence with $m$-th bit
$\one_{\{t\text{ extends }\alpha_m\}}$. This is continuous in $t$, since each finite
equality is clopen. Precisely the satisfied assignments are inserted. In particular
$\alpha=t|_D$ supplies the common witness in (c).
\end{proof}

\begin{remark}
In (c) one index works for a whole finite set. In the proof of
Lemma~\ref{hyp:lem:states} this will give coefficients on a finite
chain that work at all the required coordinates simultaneously.
\end{remark}

\section{The labelled hypercover}\label{hyp:sec:labels}

On each cover below the last step, Proposition~\ref{hyp:prop:normal}
gives a single simplex with two prescribed faces. To repeat the
parity problem there we only need to compare the labels of these
two faces. The chain on the last overlap is different. It may
contain many additional faces, and a face may occur in several
simplices. We need to be free to attach a coefficient to it after
seeing all the occurrences.

Consider a triangle. If the three edges carry bits $v_0,v_1,v_2$,
we may wish to test $a_0v_0+a_1v_1+a_2v_2$ for any choice of
weights $a_k\in\FF$. An edge bit may itself have been obtained
by selecting a test on its endpoints. We store a label for each
such choice. The choices are finite in any fixed dimension.

\subsection{The test attached to a boundary}

Define finite sets of states by
\[
       P_0=\{*\},\qquad P_r=(P_{r-1}\times\FF)^{r+1}\quad(r\ge1).
\]
We call $p\in P_r$ a state. A new $r$-simplex has one sequence
of bits $(\lambda^r_{i,p})_{i\in I}$ for each state. Put
\[
       U_0=N_0=C\times Y,\qquad \lambda^0_{i,*}(v,x,u)=u_i .
\]
The factor $C$ is free. Given the construction through degree $r-1$,
write $g=(g_0,\ldots,g_r)\in M_r$ for a compatible boundary.
For $p=((p_k,a_k))_{k=0}^r$ the test in coordinate $j$ is
\begin{equation}\label{hyp:eq:H}
        H^r_j(g,p)=\sum_{\substack{0\le k\le r\\g_k\ \mathrm{new}}}
                         a_k\lambda^{r-1}_{j,p_k}(g_k)
                              \quad\text{in }\FF .
\end{equation}
Here $g$ may denote the boundary or a simplex over it. A \emph{new} face means a member
of the distinguished nondegenerate summand. All other faces contribute zero.

For every $i,p$ use the following rule. If there exists an incident $j$ with
$H^r_j(g,p)=1$, let $j_0$ be the least such index and require
\begin{equation}\label{hyp:eq:rule}
                        \lambda^r_{i,p}(g)=c_{j_0}(i).
\end{equation}
When no such $j$ exists, that bit is arbitrary. Let $N_r$ be the space of boundaries
together with all the bits satisfying these rules. Include an extra free Cantor factor
in $N_r$ for $r\ge1$. The conditions are closed, since a particular first detection is
decided by finitely many clopen tests. The projection $N_r\epi M_r$ is onto since the
output bits can be chosen independently.

Adjoin degeneracies as in Section~\ref{sec:test}. Each new summand
and hence each level is a Cantor space. All matching maps are
surjective, and Yoneda preserves their defining finite limits and
takes the surjections to effective epimorphisms in each $\X_\kappa$.
Thus this one construction is a hypercover for all the indicated
weight bounds.

\begin{remark}\label{hyp:rmk:normalized}
This is a hypercover of the precise form \eqref{eq:normalized}. Identify $S$ with $B_*$
and with a Cantor space by reindexing and a homeomorphism. Use the resulting map $S\to
B_*$ in degree zero. In positive degree enumerate the countable set $I\times P_r$ by the
finite binary words. In coordinate $(i,p)$ of $b_r$ use $2j_0+c_{j_0}(i)$ if the first
detecting index $j_0$ exists and $\infty$ otherwise. Each finite value has clopen
preimage, giving continuity. The pullback of the binary relation is exactly the
collection of permitted labels. Thus the negative result also settles condition
\textup{(ii)} of Theorem~\ref{thm:test} within the specified normal form.
\end{remark}

\subsection{Prescribed pairs of parallel simplices}

Distinguish $p_0^*=*$ and, recursively, $p_r^*$ which uses $p_{r-1}^*$ in every slot and
weights $a_0=a_1=1$, $a_k=0$ for $k\ge2$. Write
\[
                          \lambda^r_i(g)=\lambda^r_{i,p_r^*}(g).
\]
For a new simplex $g$ with boundary \eqref{hyp:eq:globe} and both prescribed faces
$g^-,g^+$ new, the distinguished state reads only the two
parallel faces. In particular,
\begin{equation}\label{hyp:eq:dist}
       H^r_j(g,p_r^*)=\lambda^{r-1}_j(g^+)+\lambda^{r-1}_j(g^-).
\end{equation}

\begin{lemma}\label{hyp:lem:propagate}
Let $g^-,g^+$ be parallel new $(r-1)$-simplices whose
distinguished labels are the two labels at $w(t)$ in
Lemma~\ref{hyp:lem:fuse}(a). Every new $r$-simplex with boundary
\eqref{hyp:eq:globe} then has distinguished label allowed over $t$.
\end{lemma}
\begin{proof}
The set of indices where \eqref{hyp:eq:dist} equals one is the
active set $A$ of Lemma~\ref{hyp:lem:fuse}. When $t_i$ is finite,
part (c) with $D=\{i\}$ provides an incident index in $A$. Part (b)
says that every such index requests the same color, $t_i\bmod2$.
In particular the first one does, so \eqref{hyp:eq:rule} gives the
required label.
\end{proof}

\section{The boundary of the last chain}\label{hyp:sec:final}

Suppose $aW(S)$ has a point for the labelled hypercover just
constructed. Take the finite diagram of
Proposition~\ref{hyp:prop:normal} and then its metrizable quotient
from Lemma~\ref{hyp:lem:small}. We will first use continuity to
select a point of $X_n$ where two output coordinates agree on
every term of the proposed chain. All the remaining calculations
will take place in the fiber at that point.

\subsection{Successive parameter spaces}

Set $\varphi_0=\id_S$. For each map $\varphi_r:S\to X_r$ already
constructed, pull the next cover back to
\[
          \widehat R_r=S\times_{\varphi_r,X_r}R_r\epi S .
\]
Give $(t,z)\in\widehat R_r$ the distinguished label of $g_r(z)$.
Our induction requires this label to be allowed over $t$.
For $r=0$ this is the definition of $Y$. If $r<n-1$, apply
Lemma~\ref{hyp:lem:fuse} to the labelled cover and put
\[
 \varphi_{r+1}:S\xrightarrow{w_r}
       \widehat R_r\times_S\widehat R_r\longrightarrow X_{r+1}.
\]
The two lower faces used by $g_{r+1}$ are exactly the ones selected
by $w_r$. Hence Lemma~\ref{hyp:lem:propagate} gives the induction
hypothesis at $r+1$. In general the parameter $t$ has changed
in this passage. It need not be the original point of the base.

At the last stage write $P=\widehat R_{n-1}\times_S\widehat R_{n-1}$ and pull the
terminal data back along $P\to X_n$. Choose an admissible pair over a parameter with
empty active set, as in Lemma~\ref{hyp:lem:insert}. On a relative clopen neighborhood of
the pair the proposed terminal chain is given by a fixed list
\[
                         z_1,\ldots,z_m:P_{\mathrm{loc}}\to N_n .
\]
At this pair, associate to each $a\in I$ the finite vector
\[
                    \big(\lambda^n_{a,p}(z_\nu)\big)_{
                          1\le\nu\le m,\ p\in P_n}.
\]
The set $P_n$ is finite. Hence two distinct indices $a,b$
give identical vectors. Since the bits are continuous, all these
equalities persist on a smaller clopen neighborhood. We keep
the list as written, even if some terms coincide there. Within
this neighborhood insert a single new coordinate $j$ by
Lemma~\ref{hyp:lem:insert}, using \eqref{hyp:eq:inc} to require
\begin{equation}\label{hyp:eq:last}
                    B_j=\{a,b\},\qquad c_j(a)=0,\quad c_j(b)=1 .
\end{equation}
At the resulting pair the final parameter $t^{n-1}$ has exactly one infinite coordinate,
$j$. The two final distinguished labels differ at $j$ and agree everywhere else. For all
the terms at this point we still have
\begin{equation}\label{hyp:eq:same}
                 \lambda^n_{a,p}(z_\nu)=\lambda^n_{b,p}(z_\nu)
                            \quad\text{for every }p\in P_n .
\end{equation}

Trace this pair down through the maps $w_r$. For $r=n-2,\ldots,0$, define $t^r$ to be
the common parameter of the pair $w_r(t^{r+1})$. Write $A_r=\Act(t^r)$. Denote by
$g_r^-,g_r^+$ the two prescribed new simplices at level $r$ obtained this way, including
the last pair at level $n-1$. They all lie over the same original point $t^0$ of $S$.
The insertion and Lemma~\ref{hyp:lem:fuse} give the following three relations.
\begin{align}
 \lambda^r_i(g_r^-)+\lambda^r_i(g_r^+)&=\one_{\{i\in A_r\}},
                                      &&0\le r<n, \label{hyp:eq:pair}\\
 B_l\subset I\setminus A_{r+1},\quad c_l(i)&=t^{r+1}_i\bmod2
  &&(l\in A_r,\ i\in B_l,\ r<n-1), \label{hyp:eq:inc1}\\
 \forall\, D\subset I\setminus A_{r+1}\text{ finite nonempty},\
       &\exists l\in A_r\quad D\subset B_l
                                      &&(r<n-1). \label{hyp:eq:inc2}
\end{align}
 Every $I\setminus A_r$ is nonempty by Lemma~\ref{hyp:lem:fuse}(d) and the final choice. For $1\le r<n$ the first two faces of \emph{each} $g_r^\pm$ are $g_{r-1}^+,g_{r-1}^-$ and its other faces are degenerate.

\subsection{The finite chain in one fiber}

At this fixed point take the finite collection of all the $z_\nu$, the $g_r^\pm$, and
their faces. Include the nondegenerate ancestors of degenerate faces and close under
faces. Write $D_r$ for the set of distinct new $r$-simplices in this collection. All
occurrences of an equal simplex are identified. We work in the normalized vector spaces
on these simplices. In particular
\begin{equation}\label{hyp:eq:boundfinal}
                \partial\left(\sum_{\nu=1}^m[z_\nu]\right)
                    =[g_{n-1}^+]+[g_{n-1}^-].
\end{equation}
We write $L(\partial g)$ for evaluation of a linear functional $L$ on $\partial[g]$.

\subsection{Cancellation on triangles}

First take $n=2$. We seek a weight on each edge that has the same value every time that
edge occurs. Write $E^-,E^+$ for the two parallel edges and $z_\nu$ for the proposed
triangles. The first parameter $t^0$ may have infinitely many active places. The second
parameter $t^1$ has exactly the one active place $j$. For an active place $l$ of $t^0$
and any new edge $e$ in the finite diagram put
\[
           q_l(e)=\lambda^0_l(d_0e)+\lambda^0_l(d_1e).
\]
On degenerate edges put $q_l=0$. Both $q_l(E^-)$ and $q_l(E^+)$ are one. The sum of
$q_l$ around any triangle is zero, since every vertex occurs twice.

For each $i\ne j$ consider the vectors $q_l$ with $l$ incident to $i$ and active for
$t^0$. On every edge $e$ with $q_l(e)=1$ the label $\lambda^1_i(e)$ is forced to be the
parity of $t^1_i$. Indeed any index detecting an endpoint difference is active for
$t^0$, and all active indices incident to $i$ impose this same parity. The edge set is
finite, so only finitely many weight vectors occur. By \eqref{hyp:eq:inc2}, the sets of
possible vectors for any finite list of $i\ne j$ have a common member. Hence one vector
$q$ belongs to all the sets. Thus
\[
 \sum_{k=0}^2 q(d_k z_\nu)\lambda^1_i(d_k z_\nu)
       =(t^1_i\bmod2)\sum_{k=0}^2q(d_k z_\nu)=0
                  \qquad(i\ne j),
\]
where degenerate terms are omitted. This equation is precisely the test of the triangle
in the state with the three selected edge weights. Its only remaining possible detection
is $j$, and that detection is excluded by the two equal labels at $a,b$. Summing the
same equation at $j$ over the triangles leaves $\lambda^1_j(E^-)+\lambda^1_j(E^+)=1$ on
the boundary. Each auxiliary edge has disappeared because its weight and bit are
identical in all its occurrences.

This calculation also indicates why it is useful to keep labels for \emph{every} state.
The clopen neighborhood for the two equal output bits is chosen before the final
parameter and before the vector $q$ are known. A label for just the prescribed pair of
faces would give no such control on the other triangles.

\subsection{Cancellation in arbitrary degree}

\begin{lemma}[Common coefficients]\label{hyp:lem:states}
For each $0\le r<n$ one can assign to every $e\in D_r$ a state $p(e)\in P_r$ and a bit
$u(e)\in\FF$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $p(g_r^\pm)=p_r^*$ and $u(g_r^\pm)=1$.
\item For every $g\in D_{r+1}$, the sum of $u$ on the new faces of $g$, with multiplicities, is zero.
\item If $u(e)=1$ and $i\notin A_r$, then
\[
                     \lambda^r_{i,p(e)}(e)=t^r_i\bmod2 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For vertices set $p=*$ and $u=1$. All vertices are allowed over $t^0$ and the two
endpoint weights sum to zero. This gives all three statements.

Given the assignments in dimension $r-1$, for each $g\in D_r$ put in its $k$-th state
slot $(p(d_kg),u(d_kg))$ if this face is new. For a degenerate face use $(p_{r-1}^*,0)$.
This specifies $p(g)$ independently of the occurrence of $g$. For each $l\in I$ let
$L_l$ be the linear functional on the preceding normalized chains given on basis
elements by
\[
    L_l([e])=u(e)\lambda^{r-1}_{l,p(e)}(e).
\]
By the definition of the states,
\begin{equation}\label{hyp:eq:linear}
                  H^r_l(g,p(g))=L_l(\partial g).
\end{equation}
For $l\notin A_{r-1}$ this is zero for every $g$. Indeed all faces of nonzero weight
have the same bit at $l$ by (iii) in the preceding dimension, and their weights sum to
zero by (ii). For the two prescribed simplices the states are $p_r^*$ by (i), and
\eqref{hyp:eq:pair} gives
\begin{equation}\label{hyp:eq:prescribed}
              H^r_l(g_r^\pm,p_r^*)=\one_{\{l\in A_{r-1}\}} .
\end{equation}

For $l\in A_{r-1}$ consider the vectors
\[
                    v_l=\big(L_l(\partial g)\big)_{g\in D_r}
                             \in\FF^{D_r}.
\]
There are only finitely many distinct vectors. For each $i\notin A_r$ put
\[
         V_i=\{v_l:l\in A_{r-1},\ i\in B_l\}.
\]
By \eqref{hyp:eq:inc2} every finite nonempty subfamily has a common vector, since one
index $l$ works for all members of that subfamily. Thus the intersection of all $V_i$ is
nonempty. Choose $v$ in it, and define $u(g)=v(g)$ for all $g\in D_r$.

Equation \eqref{hyp:eq:prescribed} gives (i). Since $I\setminus A_r$
is nonempty, the common vector has a representative $v_{l_0}$.
Extend $u$ linearly on normalized $r$-chains. For each
$g'\in D_{r+1}$ we obtain
\[
 u(\partial g')=L_{l_0}(\partial^2 g')=0,
\]
which proves (ii) with the same $l_0$ for every $g'$.

For (iii), if $u(g)=1$ and $i\notin A_r$, membership of $v$ in $V_i$ gives an incident
$l$ with $H_l^r(g,p(g))=1$. Every incident index with that value lies in $A_{r-1}$ by
the vanishing just proved. All of them impose the same color at $i$ by
\eqref{hyp:eq:inc1}. Rule \eqref{hyp:eq:rule} gives the desired bit.

For (iii) the incident witness may depend on $i$, but it
realizes the same vector on the whole of $D_r$. In particular,
if a new face $g$ occurs in two different boundaries, both occurrences
receive its one coefficient $v(g)$ and its one state $p(g)$.
Choosing a separate vector on each boundary would give no reason
for those two contributions to cancel.
\end{proof}

\subsection{The last two bits}

\begin{proof}[Proof of Theorem~\ref{hyp:thm:main}]
Apply Lemma~\ref{hyp:lem:states} up to degree $n-1$. Define the state $p(z_\nu)$ on each
terminal simplex by the same rule from its faces. For each $l$ put
\[
        L_l([e])=u(e)\lambda^{n-1}_{l,p(e)}(e)
                         \qquad(e\in D_{n-1}).
\]
For $l\ne j$ we have $l\notin A_{n-1}$. As in \eqref{hyp:eq:linear}, parts (ii) and (iii) give
\[
 H^n_l(z_\nu,p(z_\nu))=L_l(\partial z_\nu)=0.
\]
If $H^n_j(z_\nu,p(z_\nu))=1$, then $j$ is the only detecting index for that state.
Equations \eqref{hyp:eq:last} and \eqref{hyp:eq:rule} force opposite labels at $a$ and
$b$, contradicting \eqref{hyp:eq:same}. Hence $L_j(\partial z_\nu)=0$ for every $\nu$.
But \eqref{hyp:eq:boundfinal}, Lemma~\ref{hyp:lem:states}(i) and \eqref{hyp:eq:pair}
give
\[
       0=\sum_\nu L_j(\partial z_\nu)
        =\lambda^{n-1}_j(g_{n-1}^+)+\lambda^{n-1}_j(g_{n-1}^-)=1
                        \quad\text{in }\FF .
\]
This excludes the pointwise terminal condition at every finite depth, including $n=1$
where the common coefficients are just the vertex weights. Lemma~\ref{hyp:lem:small} and
Proposition~\ref{hyp:prop:normal} exclude a section in every stated weight bound. The
hypercover criterion for hypercompleteness gives the conclusion.
\end{proof}

\section{Linear witnesses and the two localizations}\label{hyp:sec:conseq}

The contradiction used only the existence of a point of $aW(S)$.
Thus even after linearization the augmentation fails to be an
equivalence. This gives an example with stable coefficients on
each of the sites of Theorem~\ref{hyp:thm:main}.

\begin{corollary}\label{hyp:cor:linear}
On the slice site over $S$ there is a morphism of ordinary sheaves valued in the
$\infty$-category of simplicial $\FF$-modules which is an isomorphism on all homotopy
sheaves and is not an equivalence. There is also a nonzero ordinary sheaf of
$H\FF$-module spectra on this site with zero homotopy sheaves.
\end{corollary}
\begin{proof}

Start with the presheaves of connective $H\FF$-module spectra corresponding to the
nonnegative complex in \eqref{hyp:eq:chain} and its augmentation target. On underlying
spectra, ordinary sheafification is computed by sheafifying the spaces of a spectrum
object levelwise. Left exactness preserves the loop equivalences and levelwise
adjunction gives the universal property. To compare with sheafification in modules, the
right adjoint to the forgetful functor is coinduction, which carries sheaves to sheaves
by limit preservation. Adjunction therefore identifies the underlying unit for module
sheafification with the spectral sheafification unit.

At the zeroth space this procedure sheafifies $\DK(F_{\ge 0})\to F_{-1}$, whose fiber
over $1$ is $aW$ by left exactness. That fiber has no section over $S$, by the proof
above starting directly from $aW(S)$. Thus the spectral map is not an equivalence. Each
delooping induces isomorphisms on homotopy sheaves by Lemma~\ref{hyp:lem:cone}. Taking
the spectral fiber gives the claimed nonzero object. Finally apply objectwise connective
cover to the module-valued sheaves, viewed as a right adjoint into connective modules.
This preserves limits and the zeroth space. The equivalence of connective $H\FF$-modules
with simplicial $\FF$-modules gives the first assertion as well.
\end{proof}

Clausen and Mathew \cite[\S4.1]{CM} discuss a nonhypercomplete sheaf of spectra on the
classifying site of a profinite group. Here the site is the slice of profinite sets over
the Cantor base, and the nonzero fiber was obtained from an augmented complex of
$\FF$-vector spaces.

On an extremally disconnected test, projectivity solves the matching
problems. The overlap of two lifts need not itself be projective.
In Section~\ref{pow:sec:square} we will see this distinction already
on the square of $\bN$.

For now return to $Z=|yU_\bullet|_{\E_0}$. Since $Z\to yS$ is
infinitely connected and $yS$ is a set, the entire tower
$(\tau_{\le n}^{\E_0}Z)_{n\geq0}$ is equivalent to the constant
tower on $yS$. The map from $Z$ to its limit is the augmentation
without a section. We next stop the construction of $U$ itself
at a finite degree, before taking the realization.

\part{Tests for descent on the light site}\label{part:tests}

\section{The exact number of plus constructions}\label{ca:sec:two}

We can stop the construction of Theorem~\ref{hyp:thm:main} at a prescribed
degree $d$ by admitting a unique simplex on each compatible boundary
in higher degrees. The resulting hypercover is effective in ordinary
sheaves \cite[Corollary~A.7]{DHI}. The obstruction through degree $d$
still measures the
number of applications of sieve plus needed to obtain a section.

Work over a profinite set $X$, with the light bound unless otherwise
specified. For a hypercover $V_\bullet\to X$ write
\[
 P_V(T\to X)=\big|\Hom_X(T,V_\bullet)\big|.
\]
This presheaf is extensive since realization in spaces preserves finite
products. Its ordinary sheafification $aP_V$ is the realization of the
represented levels in the slice over $yX$. Write $\aq$ for
hypersheafification and use the stages of \eqref{hyp:eq:plus}, with
$F^{[0]}=F$. Let $V^{(j)}$ be the relative $j$-coskeleton, starting
with the constant augmented target $V^{(-1)}$. Say that $V$ is
\emph{bounded at $d$} if its matching maps above $d$ are isomorphisms,
so that $V\simeq V^{(d)}$.

\begin{prop}\label{ca:prop:bound}
For $j\ge0$ there is a natural map
\[
                  P_{V^{(j-1)}}\longrightarrow (P_{V^{(j)}})^+ .
\]
If $V$ is bounded at $d\ge0$, then $aP_V\simeq 1$ and
$P_V^{[d+1]}(X)$ has a point.
\end{prop}
\begin{proof}
Take degreewise images in presheaves of sets to factor the comparison as
\[
 yV^{(j)}_\bullet\longrightarrow Q_\bullet
       \longrightarrow yV^{(j-1)}_\bullet .
\]
The first map is an equivalence on objectwise realizations.
Indeed, on any test it lifts against all simplex boundaries.
In dimensions below $j$ the map is an isomorphism. In dimension $j$
a lift exists by the definition of image and already has the prescribed
boundary. In higher dimensions the boundary determines a simplex in
the source, with the required image by coskeletality of
$yV^{(j-1)}_\bullet$.

The second map becomes an isomorphism levelwise after one plus.
For an $m$-simplex in the target it suffices to choose lifts of its
finitely many $j$-faces. The fiber product of the corresponding
matching covers supplies them simultaneously. For $j=0$ the choices
are lifts of the vertices. Thus $Q_m$ is a locally surjective extensive
subpresheaf of a representable. Over a fixed section of that
representable there is at most one compatible family on a sieve,
and there is one on a sufficiently fine covering sieve.

The maps out of the levels into the realization now give
\[
 P_{V^{(j-1)}}\simeq |(Q_\bullet)^+|
       \longrightarrow |Q_\bullet|^+\simeq (P_{V^{(j)}})^+ .
\]
After sheafification both arrows of the original factorization
induce equivalences on realizations. For the bound, start with
$P_{V^{(-1)}}=1$. Applying $j$ further plus constructions
at step $j$ gives the successive arrows
\[
              P_{V^{(j-1)}}^{[j]}\longrightarrow
                    P_{V^{(j)}}^{[j+1]}\qquad(0\le j\le d).
\]
\end{proof}

\begin{theorem}[Exact lengths]\label{ca:thm:exact}
Let $U$ be the hypercover of Theorem~\ref{hyp:thm:main}. On
$\PF_\kappa/S$, for every $\kappa>\aleph_0$ and $d\ge0$,
\[
 P_{U^{(d)}}^{[d]}(S)=\varnothing,\qquad
 P_{U^{(d)}}^{[d+1]}(S)\ne\varnothing .
\]
For $U$ itself, $P_U^{[\alpha]}(S)=\varnothing$ for every ordinal
$\alpha$.
\end{theorem}
\begin{proof}
The upper bound follows from Proposition~\ref{ca:prop:bound}.
At stage zero a point would give a vertex, since every component
of a realization contains one. The vertex would select an allowed
label continuously on $S$. Varying a single coordinate in $J$ would
then extend parity continuously to $\infty$. This proves the lower
bound for $d=0$.

Suppose $d\ge1$ and a point exists at stage $d$. Apply
\eqref{hyp:eq:chain} to the entire simplicial object $U^{(d)}$.
Neither this formula nor the natural map from $P_{U^{(d)}}$ to
the augmentation fiber $W_d$ requires a splitting in higher degrees.
We obtain a point of $W_d^{[d]}(S)$. Each passage to paths in
Lemma~\ref{hyp:lem:ordinal} decreases the least stage by at least one.
The chain equations of Proposition~\ref{hyp:prop:normal} therefore
terminate in a degree $n\le d$. If $n=0$, use the identity cover and
the zero one-chain to take $n=1$.

The chain groups through degree $d$ and all differentials out of
them agree for $U$ and $U^{(d)}$. This is enough even for the
corrections in Proposition~\ref{hyp:prop:normal}. At step $r<n$
the discrepancy is a cycle in degree $r$, and
Lemma~\ref{hyp:lem:cone} for $U$ fills it locally in degree
$r+1\le d$. Thus the corrected data satisfy \eqref{hyp:eq:tower}
and \eqref{hyp:eq:top} for $U$. Section~\ref{hyp:sec:final} rules
out precisely these data. Finally, every stage for $U$ maps to
$aP_U$, which has no point over $S$ by Theorem~\ref{hyp:thm:main}.
\end{proof}

\subsection{An obstruction visible on edges}

Already for $d=1$ a single plus must allow paths of arbitrary finite
length. We give a separate example in which the obstruction can
be read directly from the labels of the edges.

Put $D=2\times C$. A code $e$ consists of bits $e_{W,r}$ indexed by
basic clopen cylinders $W$ in $D$ and $r\in\N$. Set
\[
 K_e=D\setminus\bigcup_{e_{W,r}=1}W,\quad
 X=\{e:K_e\ne\varnothing\},\quad Y=\{(e,u):u\in K_e\}.
\]
Incidence is closed, so $Y$ and its projection $X$ are light
profinite. Repetition of each cylinder in the code has an important
consequence. Given $e$ and a nonempty closed $L\subseteq K_e$,
every neighborhood of $e$ contains a code for $L$. Keep finitely
many prescribed bits and use fresh indices to exclude the complement
of $L$. An unused Cantor factor may be added to both $X$ and $Y$
to make the base a Cantor space.

Number the bits of $C$ from zero here. Choose a sequence
$(c_j)_{j\ge0}$ in $C$ visiting every cylinder arbitrarily late.
Take $V_0=Y$. In a fiber $K_e$ an edge from $(a,u)$ to $(b,v)$
carries a label in $C$. If $u$ and $v$ first differ at $j$, the
label must be $c_j$. If $u=v$, any label is allowed. This closed
relation covers the matching space. Adjoin the degenerate edges
as a separate copy of $Y$, give them a fixed label, and take the
relative $1$-coskeleton.

\begin{theorem}\label{ca:thm:color}
For this hypercover $V$,
\[
       P_V^{[1]}(X)=\varnothing,\qquad P_V^{[2]}(X)\ne\varnothing.
\]
More precisely, let $p:T\epi X$ be a surjection and $v:T\to Y$
a lift. On the clopen part of $T\times_XT$ where the two vertices
have first bits $0$ and $1$ respectively, no continuous family of
finite edge paths joins them, even allowing either orientation and
different lengths on finitely many clopen pieces.
\end{theorem}
\begin{proof}
The vertices over $e$ attained by $v$ exhaust $K_e$. For $u\in K_e$
approximate $e$ by codes for $\{u\}$. The image of $v$ is closed
and contains the corresponding vertices by surjectivity of $p$.

Suppose the paths exist and let $m$ bound their lengths. Choose
$\ell$ with $2^\ell>m$. Give the points of $T$ finitely many tags,
constant on clopen pieces, so that a tag determines the first bit
of the vertex and an ordered pair of tags determines the list of
length-$\ell$ prefixes of the path labels whenever the path is
required. Indeed the domain of the paths is closed in $T^2$.
Cover each compact fiber of the finite list-valued function by
finitely many clopen rectangles missing all its other fibers, and
refine the partitions of both factors simultaneously.

Among all codes for $2\times[s]$ with $s$ a finite word, choose
one, $e$, minimizing the number of tags over it. Only these tags
occur near $e$, by compactness. Choose tags $i,h$ occurring over
$e$ on sides zero and one. Their list omits some length-$\ell$
prefix. Choose $j>|s|$ so that $c_j$ has that prefix, and extend
$s$ to a word $w$ of length $j$. In the chosen neighborhood of $e$
take a code $e'$ for $2\times[w]$.

An $i$-vertex in $2\times[w0]$ and an $h$-vertex in $2\times[w1]$ cannot both
occur over $e'$. A path between them would stay in $2\times[w]$
and cross between its two children, forcing the omitted prefix
on an edge. The absence of one tag in one child persists near
$e'$ by compactness. Choose there, still near $e$, a code for
$2\times[w\epsilon]$ with $\epsilon$ that child. A tag has
disappeared and none has been added, contradicting minimality.

By \eqref{hyp:eq:plus} a point after one plus gives a point on
a cover and a path on its double overlap. Replace the point by a
vertex in its component and transport the path at both ends.
Connectivity in a simplicial realization is generated by finite
zigzags of edges. This gives the family just excluded. The upper
bound follows from Proposition~\ref{ca:prop:bound}.
\end{proof}

\section{A hypercover parametrizing all matching problems}\label{ca:sec:param}

The hypercover $U$ was designed to obstruct a section. We now
construct a second hypercover $\U$, designed to refine any given
hypercover after a change of base. The difficulty is that the space
of boundaries in degree $n$ depends on all the earlier choices.
We put the earlier choices in the base itself. Each new parameter
will then describe a surjection onto a fixed space.

\begin{lemma}\label{ca:lem:ambient}
Let $M\subseteq D$ be closed in a light profinite space. Every
surjection $V\epi M$ in $\St$ extends to the projection of a closed
subset $K\subseteq D\times C$ onto $D$, up to isomorphism over $M$.
\end{lemma}
\begin{proof}
For $M=\varnothing$ take $K=D\times C$. Otherwise embed $D$ in $C$.
There is a retraction $r:D\to M$. Fix $M$ pointwise and send each
minimal cylinder disjoint from $M$ to a point of $M$ in its parent
cylinder. Agreement on successively longer prefixes gives continuity
at $M$. Embed $V$ into $M\times C$ by its projection and any embedding
into $C$. Its inverse image under $r\times\id_C$ has the required
properties.
\end{proof}

Write $\K(D)$ for the Vietoris space of closed subsets of $D\times C$
projecting onto $D$. One can record such a set by listing the cells
it meets in a nested sequence of finite clopen partitions of mesh
tending to zero. The lists must agree under refinement, and every
compatible sequence comes from a unique closed set by compactness.
Meeting $A\times C$ for every nonempty clopen $A\subseteq D$ is a
closed condition expressing surjectivity. Thus $\K(D)$ is light
profinite, and the incidence relation $(d,c)\in K$ is closed.

Start with $B_{-1}=C$. Suppose a split hypercover $\HH$ has been
constructed through degree $n-1$ over $B_{n-1}$. Write $D_n$ for
its next matching space, with $D_0=C$. The incidence relation
determines both the enlarged base and the new summand,
\[
 \begin{aligned}
 B_n&=B_{n-1}\times\K(D_n),\\
 N_n(\HH)&=\{(d,K,c)\in D_n\times\K(D_n)\times C:(d,c)\in K\}.
 \end{aligned}
\]
Indeed, after base change the matching space is $D_n\times\K(D_n)$,
and projection from $N_n(\HH)$ covers it. Adjoin the prescribed
degeneracies. Pulling all levels to the inverse limit gives a split
hypercover of
\[
                    B=\lim_n B_n=C\times\prod_{n\ge0}\K(D_n).
\]
Each factor is nonempty. The first factor rules out isolated points,
so $B$ is homeomorphic to $C$.

\begin{prop}[Universal refinement]\label{ca:prop:univ}
For every light hypercover $V_\bullet\to T$ there exist a map
$g:T\to B$ and a simplicial map $g^*\HH\to V$ over $T$.
\end{prop}
\begin{proof}
Use an embedding $T\into C$ in the first factor. Choose the other
coordinates of $g$ successively as constants. At step $n$ the map
$T\to B_{n-1}$ is a closed embedding, so the matching space $M$ of
the restricted object is closed in $D_n$. The comparison already
constructed gives $M\to M_n(V)$. Pull back $V_n\epi M_n(V)$ and
extend the resulting cover of $M$ by Lemma~\ref{ca:lem:ambient}.
Its extension gives the next constant parameter. Over $T$ the
new summand is now isomorphic to the pulled back cover and hence
maps to $V_n$ with the prescribed faces. Degeneracies force the map
on all other summands. This completes the induction.
\end{proof}

We may arrange that every level is a Cantor space and that the
matching covers have the form \eqref{eq:normalized}. Inductively
apply Lemma~\ref{lem:llpo} to
\[
 M_n(\U)\times_{M_n(\HH)}\HH_n\epi M_n(\U)
\]
and use its code $b_n$ to take
\[
 N_n(\U)=C\times\big(M_n(\U)\times_{b_n,B_*} V_*\big).
\]
The resulting split hypercover $\U\to B$ maps to $\HH$ and inherits
Proposition~\ref{ca:prop:univ} by composition. Each matching space
is nonempty, using a degenerate simplex over a vertex in positive
degrees. Thus each new summand and each level is homeomorphic to $C$.
We fix this $\U$. The existence of a comparison is all we will use.

\subsection{Local extension and the universal family}

For an extensive presheaf $G$ on $\St/T$, terminality of $\aq G$
gives a way to build a map into $G$ one simplex at a time. The
universality just proved will then replace the choices involved in
that construction by a single map $T\to B$.

\begin{lemma}[Local extension]\label{ca:lem:ext}
If $G$ is extensive on $\St/T$ and $\aq G\simeq 1$, there is
a split hypercover $V\to T$ with a map $P_V\to G$ in presheaves.
\end{lemma}
\begin{proof}
Fix $R\to T$ and a boundary $\partial\Delta^m\to G(R)$. Over $R$
form the presheaf of extensions to $\Delta^m$, with the identification
on the boundary included. It is the fiber of the restriction of
cotensors. Both simplicial sets are finite, so this construction
uses only finite limits. Hypersheafification is left exact and
commutes with restriction to the slice over a representable.
Indeed $yR$ is truncated, hence hypercomplete. Over such a base
an object is hypercomplete in the slice exactly when its total
object is hypercomplete. This follows by taking the fibers of
mapping spaces over the maps to $yR$, since an infinitely connected
map induces an equivalence on the latter spaces. Left exactness
now gives the assertion about restriction. Hence the extension
presheaf has terminal hypersheafification. In particular
its sheaf of components is terminal. Ordinary set sheafification
gives solutions on a finite cover, and extensivity combines them on
a surjection $R'\epi R$.

For $m=0$ this supplies the vertex cover. Once the preceding skeleton
maps to $G$, take the universal boundary on $R=M_m(V)$ and use the
resulting $R'$ as $N_m(V)$. To see that the chosen homotopy on the
boundary suffices, compute the skeletal attachment in extensive
presheaves, that is, sheaves for finite clopen partitions.
There a represented finite disjoint union is a coproduct, and
the latching calculation in the proof of
Theorem~\ref{thm:test} applies verbatim. Hence we attach
\[
             yN_m(V)\otimes\Delta^m
       \quad\text{along}\quad yN_m(V)\otimes\partial\Delta^m .
\]
Explicitly, if $a_{\rm ext}$ denotes the reflection into
extensive presheaves, the tensor here is
$yN\otimes K=a_{\rm ext}(yN\times K)$. Mapping it to $G$ gives
$\Map(K,G(N))$ by adjunction and Yoneda. The extension is exactly
the datum needed to map this pushout into $G$. The colimit over the skeleta is $P_V$, since the objectwise
realization is already extensive.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:null}]
Write $q:Q=|y\U_\bullet|_{\E_0}\to yB$. For $g:T\to B$ let
$Q_g=Q\times_{yB}yT$ and $q_g:Q_g\to yT$. Base change preserves
realizations, so the test of the theorem is locality for each $q_g$.
Let $\mathcal D$ be the full subcategory of ordinary sheaves passing
these tests. It is closed under limits and contains every hypercomplete
object because each $q_g$ is infinitely connected. If $T\ne\varnothing$,
choose an embedding $T\into C$ with retraction $r$ as in
Lemma~\ref{ca:lem:ambient}. The test for $g$ is a retract of that
for $gr$. Both sides of the empty test are terminal.

Consider an infinitely connected map $f:X\to Y$ between objects of
$\mathcal D$. Fix $b:yT\to Y$. In the slice over $yT$ the fiber
$G=yT\times_Y X$ has terminal hypercompletion. Apply
Lemma~\ref{ca:lem:ext} to its underlying presheaf, then use universal
refinement to obtain
\[
                    P_{g^*\U}\longrightarrow P_V\longrightarrow G
\]
for some $g:T\to B$. Sheafification gives a lift of $bq_g$ to $X$.
In the square
\[
\begin{array}{ccc}
 \Map(yT,X)&\longrightarrow&\Map(Q_g,X)\\
 \downarrow&&\downarrow\\
 \Map(yT,Y)&\longrightarrow&\Map(Q_g,Y)
\end{array}
\]
both rows are equivalences because both $X$ and $Y$ pass the
test for this $g$. The lift just constructed is a point of the
right-hand vertical fiber over $bq_g$, including the homotopy
to $bq_g$. Transport along the induced equivalence of vertical
fibers gives a lift of $b$ on $T$. The choice of $g$ can depend
on $b$.

The same argument applies to every iterated diagonal of $f$, since
its endpoints remain in $\mathcal D$ and infinite connectivity passes
to diagonals. Each fiber of $X(T)\to Y(T)$ therefore has a point,
as do all iterated path spaces with prescribed endpoints in that
fiber. This proves contractibility. Applying the result to the
hypercompletion unit $X\to X^\wedge$ for $X\in\mathcal D$ proves
the converse.
\end{proof}

\begin{corollary}\label{ca:cor:cubical}
In $\PP(\St)$ impose ordinary sieve descent and nullity for the family
\[
                   |y\U_\bullet|_{\PP(\St)}\longrightarrow yB .
\]
The resulting full subcategory is $\E$. In particular this gives
one additional family for the cubical presentation of
Theorem~\ref{thm:chs}. No collection of finitely truncated maps
can play the same role, even allowing the bound to vary with the map.
\end{corollary}
\begin{proof}
Nullity for $P\to D$ means that the internal constant function map
$X\to X^{P_b}$ is an equivalence for $b:D$. Testing the map in the
slice at $b:yT\to D$ asks that
$\Map(yT,X)\to\Map(yT\times_D P,X)$ be an equivalence.
For the displayed family, sheafification preserves the pullback and
the realization, so for sheaves these are the tests just proved.

For a finitely truncated family, the map $yT\times_D P\to yT$ has
finitely truncated source as well as target. If all hypersheaves
pass this test, hypersheafification inverts the map. Ordinary
sheafification already inverts it, since it preserves truncation
and hypercompletion fixes truncated sheaves. Thus all ordinary
sheaves pass every such test, whereas Theorem~\ref{hyp:thm:main}
separates the two categories.
\end{proof}

\subsection{A uniform ordinal bound from a section}

A section of $q$ would do more than give separate sections for
all light hypercovers. Its stage of appearance in sieve plus would
control every finite lifting problem on the site.

\begin{theorem}\label{ca:thm:main}
For the universal hypercover $\U\to B$ the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\E_0$ is hypercomplete.
\item The augmentation $q$ admits a section in $\E_0$.
\item $P_{\U}^{[\alpha]}(B)\ne\varnothing$ for some $\alpha<\omega_1$.
\item For some $\gamma<\omega_1$, the comparison
$F^{[\gamma]}\to\aq F$ is an equivalence for every extensive
presheaf $F$ on $\St$.
\end{enumerate}
Given \textup{(iii)} with $\alpha>0$, one may take
$\gamma=\alpha\cdot\omega$ in \textup{(iv)}, also on every
representable slice. In fact none of the four conditions holds.
\end{theorem}
\begin{proof}
Hypercompleteness gives (ii) by effectiveness of hypercovers.
By the proof of Lemma~\ref{hyp:lem:ordinal}, ordinary sheafification
on these presheaves is reached at $\omega_1$. A component of the
filtered colimit is represented at an earlier stage. This proves
the equivalence of (ii) and (iii).

Assume (iii), increasing $\alpha$ to $1$ if necessary. For every
$G$ as in Lemma~\ref{ca:lem:ext},
\begin{equation}\label{ca:eq:uniform}
                    G^{[\alpha]}(T)\ne\varnothing.
\end{equation}
Indeed, take $P_V\to G$ from that lemma, and compare $g^*\U$ with
$V$ by Proposition~\ref{ca:prop:univ}. Pull back the point of (iii)
along $g$ and apply the two maps. Restriction to representable
slices commutes with each plus stage, so the ordinal does not change.

Put $D=\aq F$. Every stage $F^{[\beta]}$ has hypersheafification
$D$, since ordinary sheafification inverts every plus transition
and preserves colimits. Consider a homotopy commutative square
\[
 \begin{array}{ccc}
 \partial\Delta^m&\longrightarrow&F^{[\beta]}(T)\\
 \downarrow&&\downarrow\\
 \Delta^m&\longrightarrow&D(T).
 \end{array}
\]
On $\St/T$ the presheaf of fillers, including the boundary and target
identifications, is a finite limit with terminal hypersheafification.
Apply \eqref{ca:eq:uniform}. Since plus stages preserve finite limits
and fix $D$, the original problem has a solution at stage
$\beta+\alpha$.

At $\gamma=\sup_{n<\omega}\alpha\cdot n$ any such problem comes,
up to homotopy, from a stage $\alpha\cdot n$ by compactness of the
finite simplicial sets. It has a solution by the next stage.
Consequently every homotopy fiber is nonempty and weakly contractible.
This proves (iv), with the same proof on a representable slice.
Conversely, ordinary sheaves are fixed by plus, so (iv) implies (i).
Theorem~\ref{hyp:thm:main} excludes (i). One can also exclude (ii)
directly by pulling back its section and composing with the comparison
to the explicit hypercover $U$.
\end{proof}

\section{A countable product of truncated presheaves}\label{ca:sec:prod}

For $P=P_{\U}$ on $\St/B$ set
\[
 D_m=\tau_{\le m}^{\mathrm{pre}}P,\qquad D=\prod_{m\ge0}D_m .
\]
These truncations are objectwise. Every factor is extensive and
$aD_m\simeq1$, since $a$ carries presheaf truncations to sheaf
truncations and $aP\to1$ is infinitely connected. A compatibility
condition on the factors recovers $P$. This makes their product a
test of the interaction of sheafification with countable limits.

\begin{theorem}\label{ca:thm:products}
For extensive presheaves $(F_i)_{i\in\N}$ on any representable
light slice, the map
\[
                       a\Big(\prod_i F_i\Big)\longrightarrow\prod_i aF_i
\]
is infinitely connected. It can fail to be an equivalence even with
every factor truncated. In the example above,
$aD\not\simeq1$ and $\aq D\simeq1$.
\end{theorem}
\begin{proof}
Write $f:F\to H$ for $\prod_i F_i\to\prod_i aF_i$. A relative
boundary problem on $T$ is a map from $yT$ to the target of
\[
 f_m:F^{\Delta^m}\longrightarrow
 F^{\partial\Delta^m}\times_{H^{\partial\Delta^m}}H^{\Delta^m}
                          \qquad(m\ge0).
\] The presheaf of
solutions for coordinate $i$ is a finite limit with terminal ordinary
sheafification, since $a$ inverts $F_i\to aF_i$. As in
Lemma~\ref{ca:lem:ext}, a solution exists on a surjection $S_i\epi T$.
The fiber product of all the $S_i$ over $T$ is light profinite and
surjects onto $T$. It supplies simultaneous solutions. Thus $a(f_m)$ is an effective epimorphism.
Indeed the representable tests of the target jointly cover it
after sheafification, and each factors locally through the source.
The cotensors here use only finite limits, so $a(f_m)$ is the
corresponding boundary map for $a(f)$. Up to equivalence this is
its $m$-fold diagonal, starting with $a(f)$ for $m=0$, since
$\partial\Delta^{m+1}$ is the homotopy union of two contractible
spaces along $\partial\Delta^m$. This proves infinite connectivity
and hence $\aq D\simeq1$.

Define $\sigma:D\to D$ in coordinate $m$ by projecting to $D_{m+1}$
and then truncating to $D_m$. Objectwise Postnikov convergence and
the formula for a sequential limit give
\[
                P\simeq\lim_m D_m
                   \simeq\operatorname{Eq}^{h}(\id_D,\sigma).
\]
By left exactness $aP$ is the homotopy equalizer of two endomorphisms
of $aD$. Terminality of $aD$ would force terminality of $aP$, contrary
to Theorem~\ref{ca:thm:main}.
\end{proof}

The argument uses the whole space $aD(B)$. A point and its shift
alone would still lack the path required by the homotopy equalizer.
It is also useful to locate the failure of commutation. On the light site, for extensive
presheaves the functor $F\mapsto F^+$ preserves countable limits.
Indeed, the same fiber product of covers makes the indexing poset
in \eqref{hyp:eq:plus} countably directed. Its colimits commute with
countable limits of spaces. This holds for every finite iterate, but
a limit stage of countable cofinality takes a different colimit.
Already for $A_{n,i}=\varnothing$ if $n<i$ and $A_{n,i}=1$ otherwise,
\[
      \colim_n\prod_i A_{n,i}=\varnothing,\qquad
      \prod_i\colim_n A_{n,i}=1.
\]

\begin{prop}[Sequences modulo finite prefixes]\label{ca:prop:germ}
Let $G(P)=\colim_k\prod_{m\ge k}P$ in presheaves, where each
transition discards the first entry. The left shift $s$ is invertible
on $G(P)$, and
\[
 aD\simeq aG(P),\qquad
 aP\simeq\operatorname{Eq}^{h}\big(\id_{aG(P)},a(s)\big).
\]
The first equivalence persists if the $m$th factor in $D$ is replaced
by $\tau_{\le r(m)}^{\mathrm{pre}}P$ for any $r:\N\to\N$ tending to
infinity.
\end{prop}
\begin{proof}
Compare $G(P)$ with $\colim_k\prod_{m\ge k}D_m$ by coordinatewise
truncation. For any fixed $n$, the comparison of tail products on
each test induces an equivalence through degree $n$ once all retained
truncation levels are at least $n$. Indeed products of spaces preserve
a common connectivity bound. Passing to filtered colimits gives an
equivalence by the Whitehead theorem for spaces. On the right,
discarding one factor becomes an equivalence under $a$ since $a$
preserves finite products and the discarded factor has terminal
sheafification. The sheafified colimit is therefore $aD$. This proof
also applies to $r(m)$.

On each product $\prod_{m\ge k}P$, the homotopy equalizer of the
identity and shift is the limit of the constant tower on $P$,
identified with $P$ by the diagonal. These identifications respect
the tail maps. Filtered colimits and $a$ preserve finite limits, giving
the asserted equalizer. Moving a representative one place to the right
and starting it one place later gives the inverse of $s$ on germs.
\end{proof}

These arguments work equally for the explicit $U$ over $S$. The
section obstruction disappears under every finite truncation and can
still be recovered from the product by imposing one shift relation.

\subsection{Restriction along a convergent sequence}

Write $A=aG(P)$ on $\St/B$. A sequence of maps acts on germs by
pulling back one coordinate at a time. We need this operation also
on sections obtained after sheafification.

\begin{lemma}\label{pow:lem:diagonal}
A sequence of maps $u_i:T\to V$ over $B$ induces a map
$A(V)\to A(T)$ extending $(x_i)\mapsto(u_i^*x_i)$ on germs.
Composition is coordinatewise.
\end{lemma}
\begin{proof}
Keep the objects of $\St/B$ and use sequences of arrows as morphisms,
composed coordinatewise. If $e_i$ evaluates a sequence at its
$i$th arrow, the required extension of $G(P)$ to this category is
$\colim_k\prod_{i\ge k}e_i^*P$. Give it the topology generated by constant surjections.
To refine a constant surjection $W\epi V$ along $(u_i)$, take the fiber
product over $T$ of the individual pullbacks. The resulting constant
cover of $T$ has a sequence of lifts to $W$. This proves the basis
condition. The \v{C}ech powers of a constant cover are the ordinary
constant powers by the coordinatewise universal property.

On restricting to constant arrows, sieve plus for this topology
agrees with plus for single surjections in $\St/B$. Indeed the
basic image sieves have the same order, since a sequence of
factorizations between constant arrows exists exactly when one
factorization exists. Their mapping spaces are computed by the same
\v{C}ech totalizations, naturally under pullback by constant arrows.
Iteration gives the same sheafification on restriction
\cite[\S3.4.4]{AS}. As in Lemma~\ref{hyp:lem:ordinal}, all the
restricted stages are extensive, so the result is also a sheaf for
finite jointly surjective families. The action of sequences on the
extended sheaf proves the lemma.
\end{proof}

\begin{prop}\label{pow:prop:spike}
Let $\bar A\to yB$ be the total sheaf of $A$, and put
$[L,Z]=\pi_0\Map(L,Z)$ for spaces. For $J=\N\cup\{\infty\}$ with
the convergent sequence topology, there exists a point or sphere
$L\in\{*,S^1,S^2,\ldots\}$ such that the map
\[
 [L,\bar A(J\times C)]\longrightarrow\prod_{v\in J}[L,\bar A(C)]
\]
has a fiber of cardinality continuum.
\end{prop}
\begin{proof}
By Theorem~\ref{ca:thm:products} and Proposition~\ref{ca:prop:germ},
$A$ is infinitely connected and nonterminal. Some $A(T)$ is nonempty
and noncontractible, since otherwise $A$ would be subterminal and
hence terminal by local nonemptiness. By retraction take $T=C$ with
a fixed map to $B$. Choose distinct $z,w\in[L,A(T)]$. If $A(T)$
is connected, use a nonzero homotopy group and the fact that a
nonzero based sphere cannot be freely nullhomotopic.

The even and odd subsequences give $A\simeq A\times A$, first on
germs and then by left exactness. Let $y$ correspond to $(z,w)$.
For $r\in C$ define
\[
 k_r(i)=2^i+\operatorname{code}(r|_i),\qquad i\ge1,
\]
using the binary integer coded by the first $i$ bits. Over $J\times T$
form a new sequence from $(x_i)$ by putting in position $i$
\[
 \begin{cases}
 x_{2i+1}&\text{on }v=k_r(i),\\
 x_{2i}&\text{elsewhere}.
 \end{cases}
\]
On every test over $J\times T$ this is clopen pasting in each
coordinate. It respects germs and gives a presheaf map on that slice.
Sheafify it and apply it to the constant pullback of $y$, obtaining
$y_r$. Restriction to a fixed $v$ changes at most one entry from
the even subsequence, so $y_r|_v=z$.

To distinguish these classes use the sequence
$u_i(t)=(k_r(i),t)$. On each test $V\to T$, pull back along
$J\times V\to V$, apply the operation for $r'$ above, then
restrict diagonally along $V\to J\times V$, $v\mapsto(k_r(i),v)$,
by Lemma~\ref{pow:lem:diagonal}. This defines an endomorphism of
$A|_T$ since the coordinate maps commute with every change of
$V$ over $T$. After precomposition with $G(P)|_T\to A|_T$
the endomorphism sends a representative to the image under
the unit of the sequence whose $i$th entry is $x_{2i+1}$ when
$k_r(i)=k_{r'}(i)$ and $x_{2i}$ otherwise. For $r'=r$ this is
the odd operation. For $r'\ne r$ the codes eventually differ,
so it is the even operation on germs. These identities extend
to $A|_T$ by the universal property of sheafification on that
slice. Thus one diagonal restriction sends $y_r$ to $w$ and
every $y_{r'}$ with $r'\ne r$ to $z$, proving distinctness. They remain
distinct in the total sheaf because $yB$ takes discrete values.

For the upper bound use a skeleton with at most continuum many
arrows. The realizations, countable products and tail colimits
defining $G(P)$ admit simplicial models of at most continuum size.
Each plus step involves at most continuum many countable
totalizations and a filtered colimit over at most continuum many
arrows. These operations preserve the bound because
$(2^{\aleph_0})^{\aleph_0}=2^{\aleph_0}$. So do iteration through
$\omega_1$, passage to the total sheaf, and mapping out of a finite
simplicial model of $L$.
\end{proof}

\section{Descent along covers of bounded multiplicity}\label{pow:sec:finite}

In the obstruction of Theorem~\ref{hyp:thm:main} the first cover has
large fibers. We now give a restriction on how small they could be.
The argument uses two consequences of $1$-connectivity. Two sections
can be joined locally by a path, and two such paths with the same
endpoints can themselves be identified locally.

\begin{theorem}\label{pow:thm:bounded}
Let $E\to yX$ have $1$-connected fibers in $\E_0$. Suppose a
surjection $p:Y\epi X$ in $\St$ has all fibers of size at most
$b<\infty$. If $E$ has a section over $Y$, it has a section over $X$.
\end{theorem}

The theorem concerns existence. The section eventually obtained on
$X$ need not pull back to the one initially chosen on $Y$. We first
treat surjections which are bijective outside a closed set.

\begin{lemma}\label{pow:lem:push}
Suppose $D\subseteq X$ is closed and $T\epi X$ is one-to-one off
$D$. For $Q=T\times_XD$ one has in $\E_0$
\[
                      yX\simeq yT\amalg_{yQ}yD .
\]
\end{lemma}
\begin{proof}
In degree $k$ the \v{C}ech space $T^{\times_X(k+1)}$ is covered by
the diagonal $T$ and the closed subspace $Q^{\times_D(k+1)}$.
Their intersection is the diagonal $Q$. The pushout of the
represented subobjects over the intersection is their union, which
is the entire represented space since they cover. Realize the
degreewise pushouts and use ordinary descent for $T\epi X$ and
$Q\epi D$.
\end{proof}

\begin{lemma}\label{pow:lem:rel}
Suppose $E\to yX$ and its diagonal are effective epimorphisms.
Let $D\subseteq X$ be closed. If a surjection $Y\epi X$ carrying
a section of $E$ splits continuously over $X\setminus D$, then
every section of $E$ over $D$ extends to $X$ up to homotopy.
\end{lemma}
\begin{proof}
We use a topological construction twice in this section. If $A$
is a nonempty closed subspace of a light profinite space $Y$ and
$q:Q\epi A$ is a light surjection, it extends to a surjection
$T\epi Y$ that is one-to-one off $A$. To construct it, choose a
compatible metric and decreasing clopen neighborhoods
$Y=V_0\supseteq V_1\supseteq\cdots$ with intersection $A$.
Partition $V_n\setminus V_{n+1}$ into finitely many clopens of
diameter at most $2^{-n}$. On each cell choose a representative,
a nearest point of $A$ to that representative, and a lift of the
nearest point to $Q$. These constants define a continuous map
$h:Y\setminus A\to Q$ for which $d(y,qh(y))\to0$ as $y$ approaches
$A$. The union
\[
 T=\{(y,h(y)):y\notin A\}\ \cup\
                  \{(q(z),z):z\in Q\}\subseteq Y\times Q
\]
is therefore closed. Its projection has the desired properties.
For $A=\varnothing$ the identity cover suffices.

Return to the given cover of $X$. Retain the chosen section of
$Y\to X$ off $D$ and the entire inverse image $Y_D$ of $D$.
This subspace is closed, since the section image is relatively
closed over $X\setminus D$. Replace $Y$ by it. The two given
sections of $E$ agree up to a path after some surjection
$Q\epi Y_D$, by the diagonal hypothesis. Apply the construction
with $A=Y_D$. The composite $T\epi X$ is one-to-one off $D$ and
has inverse image $Q$ over $D$. In the pushout of
Lemma~\ref{pow:lem:push} the chosen path now glues the section
from $Y$ to the prescribed one on $D$.
\end{proof}

\begin{corollary}\label{ca:cor:cb}
Suppose $D\subseteq X$ is closed and the Cantor--Bendixson
derivatives of $X\setminus D$ become empty after finitely many
steps. For infinitely connected $E\to yX$ the restriction of
section spaces
\[
                      \sect_X(E)\longrightarrow\sect_D(E)
\]
is an equivalence.
\end{corollary}
\begin{proof}
Adjoin $D$ to each derivative. This gives a finite decreasing
sequence of closed sets from $X$ to $D$ with discrete successive
differences. Extend in reverse order by Lemma~\ref{pow:lem:rel}.
Indeed local sections exist on a surjection and every surjection
splits over a discrete subspace. This proves surjectivity on
components. Apply the same reasoning to the family of paths between
any two sections, with a prescribed path on $D$, and then to its
iterated path families. All these families are infinitely connected
by stability under diagonals and pullback. Every homotopy fiber of
restriction thus has a point, and all its iterated path spaces with
specified endpoints have points as well.
\end{proof}

\subsection{The case of two points in a fiber}

\begin{lemma}\label{pow:lem:binary}
Theorem~\ref{pow:thm:bounded} holds for $b=2$.
\end{lemma}
\begin{proof}
Embed $Y$ into $C$ and choose a section $s$ of $E$ over $Y$.
For each bit position $n$ let $W_n$ consist of the points in $X$
whose two preimages first differ at $n$. The $W_n$ are pairwise
disjoint and compact, by projection from the compact relation of
pairs with the indicated first difference. On $W_n$ choose the
preimage with $n$th bit zero. Its graph is compact and the choice
is unique, so this gives a continuous map $c_n:W_n\to Y$.
The diameters of the fibers over $W_n$ tend uniformly to zero.
We exploit this to put all the path problems into one compact space.

For a space $L$ over $X$ write $L_{W_n}$ for its restriction to
$W_n$ and put
\[
 D_L=(L\times\{\infty\})\ \cup\
         \bigcup_n(L_{W_n}\times\{n\})\ \subseteq L\times J .
\]
Here the union runs over the positive bit positions $n\in I$.
The displayed subspace is closed. On
$D_Y$ consider projection to $Y$ and the map given on layer $n$
by $c_n p$ and at infinity by projection. The diameter estimate
gives continuity of the latter map. Let $\mathcal J$ be the sheaf
of paths between the two pullbacks of $s$. The map
$\mathcal J\to yD_Y$ and its diagonal are effective epimorphisms
by $1$-connectivity. Choose a surjection $Q\epi D_Y$ with a section
of $\mathcal J$. At infinity we want the constant path.

\smallskip
\noindent\emph{Splitting the finite layers.}
We construct $Z\epi Y$ on which $Q$ splits on each finite layer of
$D_Z$. We must control the extra choices over each $W_n$, since
they too must disappear when we glue the two points in that fiber.

Fix $n$ with $W_n\ne\varnothing$. Form $Y^n$ by identifying the
two preimages over every $W_j$ for $j\ne n$. This relation is closed.
Along a sequence with $j\to\infty$ the points coalesce, and for
bounded indices we may pass to a constant index. The compact
metrizable quotient is Stone. Indeed any compact metrizable space
over a Stone space with finite fibers is zero-dimensional. Separate
the finitely many points of a fiber by disjoint open sets, choosing
one as small as desired. By compactness a clopen neighborhood of the
base point has preimage inside their union. Intersecting this
preimage with the chosen open set gives a clopen neighborhood.

Now $Y_{W_n}$ embeds as a closed subspace of $Y^n$. Extend the
$n$th layer $Q_n\epi Y_{W_n}$ to a cover
$\widetilde Q_n\epi Y^n$ one-to-one elsewhere by the construction
in Lemma~\ref{pow:lem:rel}. Embed the cover over $Y^n$ into
$Y^n\times C_n$, where $C_n=C$. For empty layers use a fixed
constant coordinate. Pull all the covers back to $Y$ and take
their countable fiber product, writing its points as
\[
                   z=(y,(a_j))\in Z\subseteq Y\times\prod_j C_j .
\]
For $x\in W_n$ every $a_j$ with $j\ne n$ is determined by $x$,
since $Y^j$ identifies the two preimages of $x$. Away from all
$W_n$ the map $Z\to X$ is one-to-one.

On the $n$th layer of $D_Z$ the coordinate $a_n$ together with $y$
determines a lift to $Q_n$. These lifts split the pulled back
cover over the open union of finite layers. Lemma~\ref{pow:lem:rel}
therefore extends the constant path at infinity to a section of
the pulled back $\mathcal J$ on $D_Z$.

\smallskip
\noindent\emph{Gluing the paths.}
Map $D_Z$ into $Y\times\prod_j C_j\times J$ by fixing the layer
at infinity and, on layer $n$ over $x$, replacing $y$ by $c_n(x)$
and $a_n$ by a fixed constant. Keep all other coordinates.
The map is continuous because the change in $Y$ tends uniformly
to zero and each fixed coordinate is eventually unchanged.
Write $d:D_Z\epi D'$ for the surjection onto its image. Its finite
layers collapse exactly the fibers over the corresponding $W_n$.
The new constant coordinate need not describe a point of $Q_n$.

We claim that
\[
                     yX\simeq yZ\amalg_{yD_Z}yD' .
\]
In degree $k$ consider the map
\[
        Z\amalg (D_Z)^{\times_{D'}(k+1)}
                   \longrightarrow Z^{\times_X(k+1)}
\]
given by the diagonal and by projection. It is surjective and
one-to-one outside the closed diagonal. Indeed a nondiagonal tuple
lies over a unique $W_n$ and lifts uniquely to that layer. The
inverse image of the diagonal is $Z\amalg D_Z$. Applying
Lemma~\ref{pow:lem:push} and cancelling the redundant copy of $Z$
gives the pushout of $yZ$ and the represented \v{C}ech term of
$d$ over $yD_Z$. The maps defining these pushouts commute with the
simplicial operators. Realization proves the claim. The maps from
$Z$ and $D'$ to $Y$ pull $s$ back to two sections whose restrictions
to $D_Z$ are joined by the constructed path. They glue over $X$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pow:thm:bounded}]
For $b=0$ the base is empty. The case $b=1$ is immediate. For $b\ge2$ we factor the cover as
a map of multiplicity at most two followed by one of multiplicity
at most $b-1$. Embed $Y$ in $C$. In a fiber of size $b$ take the
first depth $k$ at which its points occupy distinct cylinders.
At least one parent at depth $k-1$ has both children occupied.
Choose the lexicographically first such parent and identify the
two points in its children. Leave smaller fibers unchanged.

This equivalence relation is closed. Along a sequence with
$k\to\infty$ the identified points coalesce. For bounded $k$ pass
to a fixed depth and a fixed pattern of occupied cylinders. Each
of those $b$ cylinders still meets the limiting fiber by compactness.
The bound $b$ forces uniqueness there and leaves no further points,
so the pattern still determines the first separating depth and
the chosen pair. The quotient is light profinite by the argument
of Lemma~\ref{pow:lem:binary}. Pull $E$ back to this quotient.
Its fibers are still $1$-connected, so the lemma gives a section
over the quotient. Apply induction to the remaining cover of $X$.
\end{proof}

\begin{corollary}\label{pow:cor:sharp}
Pointwise finiteness cannot replace uniform boundedness in
Theorem~\ref{pow:thm:bounded}, even with arbitrarily high fixed
finite connectivity.
\end{corollary}
\begin{proof}
Corollary~\ref{abs:cor:finitelevel} below constructs such families
on a countable compact space $H$. They acquire sections on the
finite-to-one cover $Y_H\to H$, while a global section would kill
a nonzero cup power of Theorem~\ref{abs:thm:power}.
\end{proof}

\section{Separate covers and the Stone--\v{C}ech square}\label{pow:sec:square}

Ordinary descent for a surjection $Y\epi X$ compares sections over
$X$ with coherent data on the powers of $Y$ over $X$. When
$X=T\times U$ there is a more restrictive way to seek a lift,
by replacing $T$ and $U$ separately by covers. The distinction can
be expressed using a single profinite set outside the light site.

For a light sheaf $F$ and any profinite $P$ in a larger size bound put
\begin{equation}\label{pow:eq:canonical}
             F^\sharp(P)=\colim_{P\epi T,\ T\in\St}F(T).
\end{equation}
We order quotient maps up to isomorphism by refinement. Taking the
image in a countable product gives a common refinement, so the
index is countably directed. Factoring a map into a light space
through its image makes the formula contravariantly functorial in
$P$. It agrees with $F$ on the light site.

\begin{lemma}\label{pow:lem:extension}
The extension $F^\sharp$ is a sheaf for finite jointly surjective
families. For fixed $P$ the assignment $H(T)=F^\sharp(P\times T)$
defines a light sheaf with $H^\sharp(Q)\simeq F^\sharp(P\times Q)$.
\end{lemma}
\begin{proof}
First let $P=\lim_i P_i$ be any countably cofiltered limit of
light profinite spaces, allowing nonsurjective transition maps.
For light $T$ we have, in the refinement direction,
\[
 \colim_i\Hom(P_i,T)\simeq\Hom(P,T)
       \simeq\colim_{P\epi R,\ R\in\St}\Hom(R,T).
\]
Indeed, the clopen algebra of $P$ is the filtered colimit of the
clopen algebras of $P_i$, and that of $T$ has a countable
presentation. The second comparison follows by image factorization.
Both colimits can be taken in spaces since they are filtered.
Apply the colimit-preserving functor $\Fun(\St,\Sc)\to\Sc$ sending
the covariant representable $\Hom(R,-)$ to $F(R)$, given by
extension along Yoneda. This gives
$\colim_i F(P_i)\simeq F^\sharp(P)$.

For a surjection $P\epi Q$, take pairs of countable clopen
subalgebras on $P,Q$ with the first containing the pullback of the
second. These form a countably directed system of light quotients
$P_i\epi Q_i$ whose inverse limit is the given arrow. Each
\v{C}ech power is the limit of the corresponding powers of these
arrows. The preceding calculation applies degree by degree.
Countably filtered colimits commute with countable limits of spaces,
so descent passes to $F^\sharp$. Finite disjoint unions are handled
by refining the quotients to respect the summands.

Products with $P$ preserve these \v{C}ech diagrams and finite
disjoint unions. Finally, rectangular quotients
$P\times Q\epi P_i\times Q_j$ suffice in \eqref{pow:eq:canonical}.
Every clopen of the product is a finite union of clopen rectangles,
and a light quotient involves only countably many such clopens.
Thus the two successive colimits for $H^\sharp(Q)$ compute
$F^\sharp(P\times Q)$.
\end{proof}

\begin{lemma}\label{pow:lem:ed}
A map $f:F\to G$ of ordinary light sheaves is infinitely connected
if and only if $f^\sharp(\bN)$ is an equivalence.
\end{lemma}
\begin{proof}
A finite simplex boundary problem on $\bN$ descends to a light
quotient by compactness of the finite simplicial sets in the
filtered colimit. For infinitely connected $f$ it has a solution
on some light surjection onto that quotient. The map out of $\bN$
lifts to this cover. Choose lifts on $\N$ and extend by the
Stone--\v{C}ech property. Pulling back the solution solves the
original problem.

Conversely, every nonempty light $T$ is a quotient of $\bN$ by
extending a dense sequence. Solve a boundary problem over $T$
after pullback to $\bN$ and descend the solution, with its boundary
identifications, to a light quotient refining $T$. This gives a
solution locally on $T$. Such local solutions for all boundaries
test infinite connectivity, since they test local existence for
$f$ and every iterated diagonal. The empty test is automatic.
\end{proof}

\begin{theorem}\label{pow:thm:square}
Let $f:F\to yS$ be the augmentation of Theorem~\ref{hyp:thm:main}
in $\E_0$. Fix a homeomorphism $e:C\to S$ and put
$\mu(u,v)=e(u+v)$ using bitwise addition modulo two.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For all light surjections $q:T\epi C$ and $q':T'\epi C$,
the pullback of $f$ along $\mu(q\times q')$ has no section, even
after a further cover of uniformly bounded finite multiplicity.
\item $f^\sharp(\bN)$ is an equivalence, yet
$f^\sharp(\bN\times\bN)$ fails to be surjective on components.
\end{enumerate}
\end{theorem}
\begin{proof}
The two-variable case of the topological splitting theorem
(Theorem~\ref{abs:thm:proper}, proved independently below) gives a
continuous right inverse to $\mu(q\times q')$. Hence a section over
$T\times T'$ would give a section over $S$. Theorem~\ref{pow:thm:bounded}
removes the additional cover if present.

Lemma~\ref{pow:lem:ed} applies to $f$. To exhibit a missing component
on the square, choose $\pi:\bN\epi C$ and use $\mu(\pi\times\pi)$
as the target section. A lift together with its identification over
the target would descend to a rectangular light quotient refining
$C\times C$, by Lemma~\ref{pow:lem:extension} and filteredness.
This contradicts (i).
\end{proof}

A joint cover solves this same problem by pulling back the vertex
cover $U_0\to S$. We next give the converse implication for separate
covers. Its proof explains why a square suffices when an arbitrary
\v{C}ech nerve involves powers of every degree.

\Needspace{16\baselineskip}
\begin{theorem}\label{pow:thm:test}
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\E_0$ is hypercomplete.
\item For every infinitely connected map $f:F\to G$ in $\E_0$
and every $y(T\times U)\to G$, a lift to $F$ exists after pullback
along a product of light surjections $T'\epi T$ and $U'\epi U$.
\item For every such $f$, the map $f^\sharp(\bN\times\bN)$ is
an equivalence.
\end{enumerate}
It suffices in \textup{(ii)} to take $T=U=C$.
\end{theorem}
\begin{proof}
Condition (i) implies (ii). The special case $T=U=C$ gives (ii)
in general. For nonempty factors, first pull back along retractions
from $C$ and then restrict the resulting covers along the two
embeddings. Empty factors require no choice.

Assume (ii). Descend a finite boundary problem on the square to
a rectangular quotient $T\times U$. For this boundary inclusion
the relative restriction map
\[
 F^{\Delta^m}\longrightarrow
  F^{\partial\Delta^m}\times_{G^{\partial\Delta^m}} G^{\Delta^m}
\]
is infinitely connected. For $m=0$ this is $f$, and each subsequent
map is equivalent to the diagonal of the preceding one by writing
a sphere as the union of two disks along their boundary. Apply
(ii) to this map. The two quotient maps from $\bN$ lift separately
to the refined factors, which solves the problem on the square.

Suppose now that (iii) holds for every infinitely connected $f$.
Define $R(F)(T)=F^\sharp(\bN\times T)$. By
Lemmas~\ref{pow:lem:extension} and \ref{pow:lem:ed}, condition (iii)
says that $R$ preserves infinitely connected maps. Apply the same
lemmas to $R^{k-1}(f)$ to obtain equivalences
\[
                       f^\sharp\big((\bN)^k\big),\qquad k\ge1.
\]
They hold also on every closed $W\subseteq(\bN)^k$. Indeed any
finite boundary problem on nonempty $W$ descends to a light quotient
$W\epi T$. Extend this quotient map to the whole power by embedding
$T$ as a retract of $C$ and extending its countably many clopen
coordinates separately. A clopen in a closed subspace extends by
clopen separation of its two closed pieces. Solve the extended
problem and restrict to $W$.

For a nonempty light $T$ take $\bN\epi T$. Each \v{C}ech power
is closed in a finite power of $\bN$. Ordinary descent for the two
extensions now gives the equivalence of $f(T)$, proving (i).
\end{proof}

The universal comparison of Proposition~\ref{ca:prop:univ} also
admits a product version. Start with $C\times C$ and attach all
hyperspace parameters to the first factor. For a hypercover of
$T\times T'$, embed the two factors separately and take the later
parameters constant. The resulting comparison lies over a product
of maps. A section of this universal augmentation after separate
covers would therefore solve every lifting problem in
Theorem~\ref{pow:thm:test}(ii), by Lemma~\ref{ca:lem:ext}.
Theorem~\ref{pow:thm:square} rules out such a section.

\section{Countable witnesses and forcing absoluteness}\label{pow:sec:forcing}

A forcing extension can add continuous maps and new light profinite
spaces. An existing real code for a closed subspace of $C$ may
acquire new branches. We therefore interpret the codes afresh in
each universe. The key point is that a single section in an ordinary
sheafification has a countable witness, even when the construction
of the whole sheaf involves all covers of the site.

\begin{theorem}\label{pow:thm:absolute}
For real codes of light profinite hypercovers $V_\bullet\to X$,
existence of a section of the augmentation $|yV_\bullet|\to yX$ in
ordinary sheaves is a $\Sigma^1_2$ property. For each fixed code it
is absolute between a universe of $\mathsf{ZFC}$ and its set-forcing
extensions, with the light site interpreted in each universe.
\end{theorem}
\begin{proof}
Use closed subspaces of $C$ as the objects of the light site and add
structure maps to $X$ to obtain the slice. Code a closed subspace by
its pruned binary tree, allowing the empty tree. A continuous map is
given by a clopen table for each output bit. The image of a finite
prefix can be tested using finitely many tables. Thus membership in
the target, equality and composition of maps, and surjectivity are
Borel tests on codes. For surjectivity check that every cylinder
meeting the target meets the image. Finite limits are obtained by
imposing countably many clopen equations in a finite product.
By compactness a cylinder meets the result precisely when every
finite subsystem has a solution there. This also gives Borel codes
for the matching spaces.

\smallskip
\noindent\emph{Cells for ordinary descent.}
Use the projective model of simplicial presheaves on the slice,
localized at the \v{C}ech diagrams of finite covering families,
including the empty cover of the empty object
\cite[Theorem A.6 and Corollary A.8]{DHI}. For a covering family
$p$ of $T$, let $A_p$ be the simplicial replacement computing
the homotopy colimit of its \v{C}ech diagram. In degree $q$ take
the coproduct over strings of $q$ arrows of $\Delta^{\op}$ of the
terms at their starting objects. Each term is a finite presheaf
coproduct of representables of fiber products. Degeneracies insert
identities, so the summands indexed by nondegenerate strings attach
along simplex boundaries and $A_p$ is projectively cofibrant.
Replace the augmentation by its mapping cylinder inclusion
\[
 i_p:A_p\longrightarrow
             (A_p\times\Delta^1)\amalg_{A_p\times\{1\}}yT
\]
at the zero end. To see that this is a projective cofibration,
start with $A_p\amalg yT$ and attach $A_p\times\Delta^1$ along
its two ends by the identity and the augmentation. The first
inclusion of $A_p$ is a cofibration since $yT$ is cofibrant,
and the attachment is one since $A_p$ is cofibrant. The target
deformation retracts onto $yT$.

Use represented horn inclusions and the pushout products
$i_p\mathbin{\square}(\partial\Delta^n\into\Delta^n)$ for every
$n\ge0$. Lifting against the first family makes all values Kan.
For such a presheaf the mapping-space restriction for $i_p$ is a
fibration, and the second family makes it a trivial fibration.
This is precisely ordinary descent. Every cell is a cofibration
inverted by the localization. In each degree its domain and codomain
are countable coproducts of representables and the inclusion selects
whole summands. Every simplicial operator takes each summand to a
single summand by a site arrow.

\smallskip
\noindent\emph{Countable support.}
Start with the simplicial presheaf with levels $yV_n$, which presents
$P_V$. At a successor stage attach all the cells along all attaching
maps. Take unions at limits. At $\omega_1$ the result is a local
fibrant replacement. Indeed, by Yoneda an attaching map is specified
by one simplex per domain summand in each degree, hence factors
through a common earlier stage. The existence of a section is now
equivalent to the presence of a vertex over $X$.

Such a vertex either belongs to the initial presheaf or comes from
one attached cell. For each cell retained, retain all earlier cells
supplying the images of its domain summands. Iterating this rule
over finite dependency chains selects only countably many cells.
These form a subconstruction, since each pushout adds disjoint
summands in every degree. Order the selected cells by stage and
well-order those at each stage in countable order type. We obtain
a countable well-ordered sequence of single attachments containing
the vertex. Conversely, any such sequence with a vertex over $X$
gives a section, since ordinary sheafification inverts the composite
of the attachments.

\smallskip
\noindent\emph{The quantifiers on the witness.}
Fix recursive enumerations of finite prefixes, clopen tables
and simplex operators. Map equality is tested one output bit
at a time on each nonempty cylinder of a common refinement.
All coding conventions are thus fixed before passing to an
extension. A real records a linear order on a subset of $\N$ and the cell and
attaching map at each index. Name each summand by an initial level
or by the cell creating it and its index in that cell. For every
domain summand specify an earlier target summand, possibly initial,
and a site arrow. Include tables of the simplicial operators.
Compatibility with the initial presheaf, the simplicial identities,
the attaching maps and the degreewise pushout descriptions are
countably many Borel conditions. In particular the operators on
a new complementary summand are those of the cell codomain, followed
by the attaching map whenever an image lands in the domain. A vertex
is given by a summand in degree zero and an arrow from $X$ to it
in the slice. No quantification over presheaves is needed.

The remaining condition on the order is well-foundedness, which is
$\Pi^1_1$. Existence of the witness is therefore $\Sigma^1_2$.
Shoenfield absoluteness with a real parameter gives the assertion
\cite{Abs}.
\end{proof}

The incidence construction of $\HH$ in
Proposition~\ref{ca:prop:univ} illustrates the role of reinterpretation.
Code the hyperspaces by finite clopen partitions and their compatible
occupancy lists. The matching spaces and the final countable product
are coded by the same finite consistency tests. In an extension
these codes include every new compatible sequence. Thus the universal
comparison holds again, and the proof of Theorem~\ref{ca:thm:main}
applies to $\HH$ itself. Hypercompleteness of the light site is
therefore absolute as well. Theorem~\ref{hyp:thm:main} decides it
directly. This argument concerns the light bound only and makes no
identification of larger weight bounds across a cardinal collapse.

\part{The internal theory of the light site}\label{part:logic}

\section{Stone types in families}\label{sec:logic}

Consider the augmentation of Theorem~\ref{hyp:thm:main} at the light bound. Its base is
a Stone space. Over each point of the base we have a type, and in every finite degree
the family has the connectivity of a family of contractible types. A proof of
contractibility in the context of the base would choose a point of each fiber
coherently. This is precisely where the two models
\[
       \E_0=\Sh(\St,\Sc),\qquad \E=\E_0^\wedge
\]
part company. Recall that $\St$ consists of second-countable profinite spaces, up to a
choice of skeleton. The second model is the $\infty$-category of light condensed anima
of \cite[Definition 4.6 and Remarks 4.7--4.8]{Clausen}. Hypercompleteness is invariant
under equivalence. Hence the two models are inequivalent even as abstract
$\infty$-categories.

The completeness conjecture in the introduction to \cite{CCGM} concerns the internally
valid properties of the intended model. To apply the augmentation to this question we
must first check that both models satisfy the axioms, including their instances in
varying contexts. The same check will give us models in which even predicates on sets
behave differently.

\head{Internal language.}
We reason intuitionistically inside each model. Validity of a closed proposition means
that its interpretation is terminal. We write $\exists$ for mere existence, using
propositional truncation, and $\epi$ for a surjection, interpreted by an effective
epimorphism. Fix a univalent universe $\mathcal U$ large enough to classify the
augmentation at the light bound and the small families used below. The type $\hProp$ of
small propositions, quantification over it or over $\mathcal U$, and the corresponding
recursions are accommodated in larger universes. All assertions of nonderivability
concern calculi sound in the indicated models for the type formers in use. See
\cite{Shulman} for strict univalent universes in $\infty$-topoi.

Put $\Cant=\two^{\N}$, and let $F=\two[\N]$ be the free Boolean algebra on the natural
numbers. We allow the trivial Boolean algebra, whose spectrum
is empty. By allowing redundant generators and relations, a countably presented Boolean
algebra $B$ is one merely isomorphic to
\[
              F/(r_n=0)_{n\in\N}
\]
for some sequence in $F$ \cite[Remark 1.4]{CCGM}. A Stone type is a type merely
equivalent to a spectrum $\Sp B=\Hom_{\BA}(B,\two)$ of this kind. Write $\TT$ for
univalent type theory with natural numbers, propositional truncation, set quotients and
the following axioms of \cite{CCGM}.
\begin{enumerate}[label=\textup{(A\arabic*)}]
\item For every countably presented $B$, evaluation $B\to\two^{\Sp B}$ is an isomorphism.
\item For a homomorphism $g:B\to B'$ between such algebras, $g$ is injective if and only
if $\Sp(g):\Sp B'\to\Sp B$ is surjective.
\item Given $P\epi S$ with $S$ Stone, there merely exist a Stone type $T$, a surjection
$T\epi S$ and a lift $T\to P$ over $S$.
\item For every sequence $E_{n+1}\epi E_n$, the projection $\lim_n E_n\to E_0$ is surjective.
\end{enumerate}
The type $P$ in (A3) and the $E_n$ in (A4) are unrestricted as to truncation level.

\section{Models and the Whitehead principle}\label{sec:models}

Externally, the variable in a context $yS$ is a point $s$ of a light profinite space. A
relation in a Boolean presentation may depend on $s$. The following description makes
that dependence explicit.

\begin{lemma}[Relative spectra]\label{lem:relative}
In the slice of either light model over $yS$, the spectrum of an algebra with a
specified countable presentation is represented by a map $R\to S$ in $\St$, and
evaluation is an isomorphism. Every $R\to S$ arises this way.
\end{lemma}
\begin{proof}
For an ordinary set $A$ write $\Delta A=\coprod_{a\in A}\unit$. On a test $T$ its
sections are the locally constant functions $T\to A$. Indeed these functions descend
along quotient maps, and compactness gives a finite clopen partition of constancy. The
discrete object functor on sets preserves finite products and set colimits, so the free
algebra is obtained by applying it to the ordinary free algebra. Also $\Cant$ is
represented by $2^{\N}$ with its product topology, since its sections are sequences of
continuous bits.

Thus $r_n$ is a locally constant choice of a Boolean term on $S$. Each equation cuts out
a clopen, and the common zero set
\[
 R=\{(s,a)\in S\times 2^\N\mid r_n(s)(a)=0\text{ for all } n\}
\]
is closed. A section over $T\to S$ assigns values to the generators satisfying these
equations. This represents the spectrum.

Under this identification, evaluation on $T\to S$ takes values in $\Cl(T\times_S R)$.
Every such clopen extends to $T\times 2^\N$. Its two complementary pieces in $T\times_S
R$ are disjoint compact sets, so one can separate them by a finite union of clopen
rectangles with cylinders in the second factor. Refining the first factors to a
partition writes the extension as a locally constant term on $T$.

For injectivity, locally represent two sections of the quotient by terms and denote
their symmetric difference by $d$. If their evaluations agree, the clopen $\{d=1\}$ is
covered by the sets $\{r_n=1\}$. Compactness and the finite Boolean truth tables give
\[
                  d\leq \bigvee_{n<N}r_n
\]
in the free algebra on this test for some $N$. The two sections therefore agree locally, hence globally.

Conversely, choose a countable separating family of clopens of $R$ and use it to embed
$R$ over $S$ in $S\times 2^\N$. The complement of the closed image is a countable union
of basic clopen rectangles. Setting each of their characteristic terms equal to zero
gives the desired presentation.
\end{proof}

\begin{prop}\label{prop:sound}
Both $\E_0$ and $\E$ satisfy \textup{(A1)--(A4)}.
\end{prop}
\begin{proof}
Representables cover every context and in both models effective epimorphisms admit local
lifts on these tests. We may therefore specify the required presentations locally.
Lemma~\ref{lem:relative} proves (A1). A homomorphism now acts by inverse image on
clopens along a map $R'\to R$ over $S$. A surjection stays surjective upon base change
and gives an injection on clopens. If a point is missed, the compact image misses a
nonempty clopen, whose inverse image is empty. This proves (A2), since an epimorphic map
of representables is exactly a surjection of spaces.

A lift of $P\epi yR$ exists over a finite jointly surjective family. The disjoint union
$U$ of this family still maps onto $R$, and $yU$ is the coproduct of its represented
summands in sheaves. The lifts thus give one lift from $yU$. The last part of
Lemma~\ref{lem:relative}, applied to $U\to S$, makes this a solution to (A3) in the
required slice.

For (A4), start with a section of $E_0$ over $S_0$. At step $n$ choose a surjection
$S_{n+1}\epi S_n$ and a lift to $E_{n+1}$ with a path identifying its image with the
previous section pulled back to $S_{n+1}$. The inverse limit of the tests is light
profinite and maps onto $S_0$ by compactness. On this limit the sections and adjacent
paths give a point of $\lim_n E_n$, by the homotopy equalizer description of a
sequential limit using the identity and shift on the product. This argument works in
every slice. Compare \cite[Lemma 4.9]{Clausen}.
\end{proof}

\subsection{An internal test for hypercompletion}

For any small type $X$ define propositions by recursion on the natural numbers,
\[
 C_0(X)=\tr{X}_{-1},\qquad
 C_{n+1}(X)=\tr{X}_{-1}\times\prod_{x,y:X} C_n(x=y).
\]
The first test asks for local points. The next asks in addition for local paths between
points, and the recursion continues with paths between paths.

\Needspace{13\baselineskip}
\begin{corollary}[Internal Whitehead principle]\label{hyp:cor:internal}
The closed proposition
\begin{equation}\label{hyp:eq:whitehead}
  \mathsf W=\prod_{X:\mathcal U}
   \left(\left(\prod_{n:\N}C_n(X)\right)
       \longrightarrow\operatorname{isContr}(X)\right)
\end{equation}
holds in $\E$ and fails in $\E_0$. In particular $\TT$ does not entail it.
\end{corollary}
\begin{proof}
For a family over a context, $C_0$ says that the projection is an effective epimorphism.
The recursion adds the previous test on its diagonal. Since $\N=\coprod_{n\in\mathbb
N}\unit$, the conjunction tests infinite connectivity. In $\E$ every infinitely
connected projection is an equivalence.

In $\E_0$ take the context $yS$ and classify the family $|yU_\bullet|\to yS$ of
Theorem~\ref{hyp:thm:main}. Its infinite connectivity \cite[Lemma 6.5.3.11]{HTT}
supplies the premise. A center of contraction in this context would be a section.
Quantification over $\mathcal U$ includes this instance, so the theorem and
Proposition~\ref{prop:sound} give the claim.
\end{proof}

\subsection{Variation along a poset}

The Whitehead principle also holds in every $\Fun(I,\E)$, since effective epimorphisms
and diagonals are computed objectwise. To test the remaining strength of $\TT$ we will
let predicates vary along the arrows of $I$. First we verify that the axioms survive
this change of model.

\begin{theorem}[Stability under diagrams]\label{thm:diagram}
For every small poset $I$, with arrows pointing upwards, both $\Fun(I,\E)$ and
$\Fun(I,\E_0)$ satisfy \textup{(A1)--(A4)}.
\end{theorem}
\begin{proof}
Write $\mathcal V$ for either model. The left adjoint to evaluation at $i$ takes $yS$ to
a diagram $L_i S$ equal to $yS$ on $\uparrow i$ and initial elsewhere. These tests
detect equivalences and cover every diagram. In the slice
\[
 \Fun(I,\mathcal V)_{/L_i S}\simeq\Fun(\uparrow i,\mathcal V_{/yS})
\]
the constant diagram functor $D$ is left adjoint to evaluation at the initial stage $i$.
In particular every cover of the terminal object admits a refinement by a constant
cover. Evaluate at $i$, refine by a cover of $S$, and use the adjunction to extend the
lifts.

The functor $D$ preserves limits, colimits and truncations. It also preserves dependent
products of constant data. Indeed for $A\to B$ in the base slice and $Z\to DB$ the
identity
\[
 \colim(Z\times_{DB}DA)\simeq(\colim Z)\times_B A
\]
follows from universality of colimits. Applying $\colim\dashv D$ in the slices now gives
the mapping property of the dependent product.

Choose presentations after a constant cover. The codes $\N\to F$ are constant since $D$
is fully faithful, again by initiality of $i$. Consequently the presented algebras,
homomorphisms between them, spectra and evaluation all come from the base slice. This
proves (A1) and (A2) without assuming that a universe classifying diagrams is constant.

For (A3) the source of $P\epi DS'$ may vary. Apply (A3) at $i$ and, after a cover of the
base, choose $T\epi S'$ with a lift $T\to P_i$. The adjunction $D\dashv\mathrm{ev}_i$
extends it over $DS'$ to $DT\to P$. Finally $\N$ is a coproduct of units, so a tower in
this slice is an ordinary sequence of maps of diagrams. Its limit and the test for
surjectivity are objectwise. Applying (A4) at each stage proves the result.
\end{proof}

\section{Double negation and discrete sets}\label{sec:dns}

For a small set $X$, let $\dec(X)$ mean that equality on $X$ is decidable. For arbitrary
small predicates on $X$ consider the shift
\begin{equation}\label{eq:dns}
 \dns(X)=\prod_{P:X\to\hProp}
 \left(\left(\prod_{x:X}\neg\neg P(x)\right)
 \longrightarrow\neg\neg\prod_{x:X}P(x)\right).
\end{equation}
In the two light models the outer double negation has a simple interpretation in terms
of ordinary points. This determines exactly when the shift is valid.

\begin{theorem}[Double-negation shift]\label{thm:dns}
In $\E$ and $\E_0$, uniformly in small sets $X$, one has
\[
                 \dns(X)\longleftrightarrow\neg\neg\dec(X).
\]
In particular $\dns(\N)$ holds in both models. The model $\Fun(\omega,\E)$, with the
usual order on $\omega$, validates $\neg\dns(\N)$.
\end{theorem}
\begin{proof}
The forward implication holds intuitionistically. Apply the shift to each row of a
predicate on $X\times X$ and then to the outer index. This gives $\dns(X\times X)$. For
$(x,y)$ take the proposition $(x=y)\vee\neg(x=y)$, which always holds under double
negation. Since $X$ is a set, the two alternatives are disjoint propositions, and the
resulting conclusion is $\neg\neg\dec(X)$.

In either light model every noninitial object has a global point. It receives a map from
a nonempty representable, and that representable has a point. Hence the only
subterminals are $\zero$ and $\unit$. For any proposition $Q$ over a context $B$ we
obtain
\begin{equation}\label{eq:point}
 B\models\neg\neg Q
 \quad\Longleftrightarrow\quad
 b^*Q\simeq\unit\text{ for every } b:\unit\to B.
\end{equation}
Indeed substitution at $b$ preserves negation. Conversely if $\neg Q$ is noninitial its
total space has a point contradicting the right side. This argument detects $\neg\neg
Q$. It gives no general point test for $Q$ itself.

A set object $Y$ over the terminal context with decidable equality is discrete. For
$h:yT\to Y$ the equality test on the two pullbacks of $h$ cuts out a clopen equivalence
relation in $T\times T$. Each class is open, so compactness leaves only finitely many
classes. On each class $h$ equals the constant map with value at any chosen member, by
the kernel pair description. Thus $\Delta\Hom(\unit,Y)\to Y$ is epi. It is mono as well,
since distinct global points have initial equalizer.

Now suppose $\neg\neg\dec(X)$ and $\prod_x\neg\neg P(x)$ hold over $B$. At each
$b:\unit\to B$, formula \eqref{eq:point} makes $X_b$ a set with decidable equality. It
is therefore a coproduct of units, on each of which $P$ holds by the same formula. This
proves the conjunction at $b$. Applying \eqref{eq:point} over $B$ gives the required
shift for the varying set $X$.

In the diagram model consider the single predicate
\[
 P_n(k)=\begin{cases}\zero&k<n,\\ \unit&k\geq n.\end{cases}
\]
Each $\neg P_n$ is initial since every stage has a future stage at which $P_n$ holds.
Yet $\prod_nP_n$ is initial, as is seen at each stage separately. The premise of the
shift is terminal and its conclusion initial for this predicate.
\end{proof}

\Needspace{14\baselineskip}
\begin{corollary}[Double-negation shift on posets]\label{cor:frames}
For a small poset $I$ and an ordinary small set $A$ the following criteria hold in $\Fun(I,\E)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\dns(\Delta A)$ holds exactly when, in every cone $\uparrow i$, every $A$-indexed
family of cofinal upward closed subsets has cofinal intersection.
\item $\dec(X)\to\dns(X)$ holds for all small sets $X$ exactly when the maximal elements
of $I$ are cofinal.
\end{enumerate}
In particular $\Fun(\omega_1,\E)$ validates $\dns(\N)$ but fails the universal
implication in \textup{(ii)}.
\end{corollary}
\begin{proof}
Over $L_i(*)$, where $*$ is the one-point space, a subterminal is an upward closed
subset of $\uparrow i$, since $\E$ has only two subterminals. Its negation is initial
exactly when the subset is cofinal. This gives necessity in (i).

For sufficiency, suppose the premise holds over $L_i S$ and the conclusion fails. The
negation of the conjunction then has a section over some nonempty $L_j T$ mapping to
$L_i S$, with $j\ge i$. Restrict along a point of $T$ to $L_j(*)$. The resulting cofinal
subsets of $\uparrow j$ have empty intersection, a contradiction. For $\omega_1$ and
$A=\N$, above any given stage one can choose a stage in each set and take their
countable supremum.

If maximal elements are cofinal, any such nonempty test for a failure of the shift for a
decidable set restricts to one at a maximal element, contradicting
Theorem~\ref{thm:dns}. Conversely take for $A$ the set of nonmaximal stages,
small in the chosen universe since $I$ is small. For $j\in
A$ the condition $k\nleq j$ is cofinal in every cone, since from $k\leq j$ one can pass
strictly beyond $j$. The intersection is the set of maximal stages. Apply (i) to the
decidable set $\Delta A$.
\end{proof}

\section{A predicate on Cantor space}\label{sec:two}

There are only two stages in the arrow model $\Fun([1],\E)$, and every stage lies below
a maximal one. It follows from Corollary~\ref{cor:frames} that even the full equivalence
of Theorem~\ref{thm:dns} holds there. Indeed $\dns(X)$ is stable under double negation,
as a product of implications with double-negated conclusions. Thus $\dec(X)\to\dns(X)$
implies $\neg\neg\dec(X)\to\dns(X)$.

To see what still changes between the two stages, consider the extension of a bit
defined on a proposition $U$. Put
\[
 J(U)=\operatorname{isEquiv}(\two\longrightarrow\two^U),\qquad
 L(Q)=\prod_{U:\hProp}\big(J(U)\to (U\to Q)\to Q\big).
\]
The arrow defining $J$ is restriction of constant bits. Thus $L(Q)$ asks that a proof of
$Q$ on any such $U$ extend whenever bits extend uniquely. We use Cantor space to index a
union of propositions with this extension property.

\Needspace{13\baselineskip}
\begin{theorem}\label{thm:psi}
The sentence
\begin{equation}\label{eq:union}
 \Psi=\prod_{P:\hProp}\ \exists R:\Cant\to\hProp,\quad
  \big(\forall z:\Cant,\ L(R(z))\big)\ \wedge\
  \big(P\leftrightarrow\exists z:\Cant,\ R(z)\big)
\end{equation}
holds in both light models and fails in $\Fun([1],\E)$ and $\Fun(\omega,\E)$. In
particular, adjoining $\mathsf W$, the equivalence of Theorem~\ref{thm:dns} and all true
first-order arithmetic sentences to $\TT$ still does not imply $\Psi$.
\end{theorem}
\begin{proof}
In either light model take $P\subseteq yS$. Let $\mathcal I$ be the family of closed
$K\subseteq S$ such that $yK\subseteq P$. A map $f:T\to S$ belongs to $P$ precisely when
$f(T)\in\mathcal I$, by descent along $T\epi f(T)$. There are at most continuum many
closed sets, since a countable base determines the complement of each. Choose distinct
codes $c_K\in 2^\N$ and let $R$ be the subobject
\[
 \coprod_{K\in\mathcal I} yK \longrightarrow yS\times\Cant,
 \qquad t\longmapsto(t,c_K)\quad(t\in K).
\]
Disjointness of the codes gives a monomorphism, and its projection has image $P$. A
section of this coproduct carries a locally constant index.

To verify the extension property take $U\subseteq yT$ satisfying $J(U)$ over $yT$.
Restriction to each point shows that $U$ contains every point, since $\two\to\two^\zero$
fails to be an equivalence. In fact every map $U\to\Delta A$ extends uniquely over $yT$.
Its values on points specify a function $T\to A$. Composing with the characteristic
function of each singleton in $A$ and applying $J(U)$ shows that each fiber is clopen.
The resulting continuous function agrees with the original map on $U$, since on every
representable mapping into $U$ the two functions agree pointwise.

Given $T\to S$ and $z:yT\to\Cant$, extend the index of a section of $R(z)$ on $U$ by
this argument. On the clopen part indexed by $K$, the map lands in $K$ and $z$ equals
$c_K$ at every point. These statements are equalities or factorizations of continuous
maps, hence hold on the whole part. This proves $L(R(z))$ and establishes
\eqref{eq:union}.

In either diagram model take $P$ to be false at zero and true at every later stage. For
any diagram $Z$, restriction gives an equivalence
\[
                \Map(Z,\two)\longrightarrow\Map(Z\times P,\two).
\]
Indeed mapping to a constant diagram factors through the colimit, and the two sources
agree on the final subcategory of stages $k\ge1$. This proves $J(P)$.

If $\Psi$ held, the constant-cover argument of Theorem~\ref{thm:diagram} would give a
relation $R$ over a nonempty constant test $yT$. At stage zero the relation is empty. At
stage one its projection covers $yT$, so after a nonempty refinement we have a witness
$z$ there. This $z$ extends to the constant diagram because $\Cant$ is constant, and
membership persists from stage one onwards. Thus $P\to R(z)$. Now $J(P)$ and $L(R(z))$
give membership already at zero, a contradiction. The arrow model proves the last
assertion by the arithmetic observation below.
\end{proof}

\head{Arithmetic and the four models.}
In a nondegenerate Grothendieck $\infty$-topos each finite context of numbers is a
coproduct of units. Restricting a first-order arithmetic formula to any tuple gives
$\unit$ or $\zero$ according to ordinary truth. Indeed the atomic computations agree,
the two truth values obey the classical truth tables, and number quantifiers take the
corresponding external meet or join. In particular every model in the table satisfies
all true first-order arithmetic sentences as well as (A1)--(A4). Write $\mathsf D$ for
the universally quantified equivalence of Theorem~\ref{thm:dns}.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Model & $\dns(\N)$ & $\mathsf D$ & $\Psi$ & $\mathsf W$ \\
\midrule
Light condensed anima $\E$ & Yes & Yes & Yes & Yes \\
Ordinary light sheaves $\E_0$ & Yes & Yes & Yes & No \\
$\Fun([1],\E)$ & Yes & Yes & No & Yes \\
$\Fun(\omega,\E)$ & No & No & No & Yes \\
\bottomrule
\end{tabular}
\end{center}
A negative entry indicates failure of validity. For example, the final stage of $[1]$
validates $\Psi$, so the arrow model also fails to validate $\neg\Psi$. The row for
$\E_0$ shows that adjoining $\mathsf D$, $\Psi$ and true arithmetic leaves $\mathsf W$
underivable.

\section{Finite proofs and arithmetic complexity}\label{sec:finite}

Even the true statements that a particular machine never halts rule out a sound
computably enumerable calculus proving every internal truth of $\E$. To locate this
obstruction within Stone duality we first restrict the language to images of maps
between effectively presented Stone types. A second restriction, using open payoffs on
Cantor space, leads to proofs by finite computation.

\subsection{A coherent language of Stone spaces}

The language $\mathcal L_{\rm coh}$ has a sort for the spectrum of each presentation
$F/(r_n)$ given by a primitive recursive sequence of terms. In a context of finitely
many variables use disjoint blocks of coordinates. An atom equates two Boolean terms, or
two sequences of terms specified by primitive recursive programs, evaluated on these
coordinates. Formulas are built from atoms, $\top$ and $\bot$ by finite conjunction,
finite disjunction and mere existential quantification over the sorts. A sequent asserts
the universal closure of $\varphi\to\psi$ in its context. Programs are part of the
syntax, so recognizing a code requires no decision about totality.

\begin{theorem}\label{thm:coherent}
Each sequent $s$ translates effectively to a $\Pi^0_2$ sentence $a_s$ such that
\[
 \TT\vdash (s\longleftrightarrow a_s),\qquad
 \E\models s\ \Longleftrightarrow\ \N\models a_s .
\]
Conversely each $\forall n\,\exists m\,R(n,m)$ with primitive recursive $R$ is
effectively and provably equivalent over $\TT$ to such a sequent. Thus validity is
$\Pi^0_2$-complete under computable many-one reductions. Either adjoining true $\Pi^0_2$
arithmetic or allowing the external $\omega$-rule gives completeness for this fragment.
\end{theorem}
\begin{proof}
Represent a formula in context $X$ by the image of a projection $A\to X$ from another
coded Stone type. For atoms add equations setting the symmetric differences equal to
zero. Conjunction takes the fiber product over $X$, and an existential quantifier
forgets a variable. For a disjunction add a tag bit with separate auxiliary coordinates
for each branch. Impose all the equations of a branch, including those for its auxiliary
sorts, only when that branch is selected. The unused block then admits zero padding even
for an empty sort. Truth adds no constraint and falsity adds $1=0$. These constructions
preserve the stated coding. Their image descriptions follow by elimination of mere
witnesses into propositions.

For the two projections $A\to X$ and $B\to X$, the sequent says exactly that $A\times_X
B\to A$ is surjective. By (A2) this amounts to injectivity of the induced substitution
$g:H\to K$ between their presented algebras. To test its kernel, let $D_H(t,u)$ be the
check that $u$ certifies a finite inequality
\[
              t\leq\bigvee_{j<N}r_j
\]
in the free algebra for $H$. One can use $u=N$ and check the inequality by a truth table
on all the variables occurring. Decode malformed term codes as zero. For each fixed
presentation the term lists, bounds on variables and truth table checks are primitive
recursive. Internally
\[
              [t]_H=0\longleftrightarrow\exists u\, D_H(t,u).
\]
Indeed the terms admitting such a bound form the least ideal containing the relations.
Membership of the symmetric difference in this ideal defines the equivalence relation
for the presented set quotient, and set quotients are effective.

Every element is merely represented by a term. The zero-kernel test therefore becomes
\begin{equation}\label{eq:arith}
 \forall t,u\ \exists v\
 \big(\neg D_K(g(t),u)\vee D_H(t,v)\big),
\end{equation}
where $g(t)$ denotes term substitution. If the first check fails, take $v=0$. Otherwise
injectivity gives $[t]_H=0$ and hence a certificate. Conversely any certificate of
vanishing in $K$ rules out the first disjunct and gives vanishing in $H$. Pair the
universal indices to obtain $a_s$. The semantic equivalence follows from
Proposition~\ref{prop:sound} and the calculation of arithmetic truth above.

For the reverse translation use generators $b_n$ and set $r_{\langle n,m\rangle}=0$,
where the term $r_{\langle n,m\rangle}$ is $b_n$ if $R(n,m)$ holds and the zero term
otherwise. For its spectrum $X_R$ take the sequent
\[
                        x:X_R\ \vdash\ x=0^\infty
\]
in the ambient Cantor coordinates. Witnesses for each $n$ force each bit to vanish.
Conversely the sequent and (A1) give $b_n=0$ in the algebra. In a finite certificate for
this equality set only $b_n$ to one. Some relation on the right must evaluate to one,
supplying an $m$ by finite search. This extracts witnesses only under propositional
truncation. Finally each true numeral instance of the existential in \eqref{eq:arith}
has a finite witness verifiable by computation, which gives the assertion about the
$\omega$-rule.
\end{proof}

\begin{corollary}[Uniqueness on a closed subspace]\label{cor:singleton}
For every computably enumerable extension $T$ of $\TT$ sound in $\E$, some primitive
recursively presented closed subspace of Cantor space equals $\{0^\infty\}$ in $\E$ but
has no proof of that equality in $T$.
\end{corollary}
\begin{proof}
For machine $e$ impose $x_n=0$ if it has not halted on input $e$ by time $n$, and $0=0$
otherwise. This is a uniform primitive recursive presentation by bounded simulation.
Zero always belongs. The uniqueness sequent $s_e$ is valid precisely for nonhalting,
since after a halt a later single nonzero bit gives a second point.

Choose an index $d$ for the program which on input $e$ enumerates $T$-proofs until it
sees a proof of $s_e$ and then halts. A proof of $s_d$ would force the machine to halt
on $d$, contradicting soundness. Hence it never halts on $d$, and $s_d$ is valid. A
proof of equality to the singleton would imply $s_d$.
\end{proof}

\subsection{Alternating quantifiers over Cantor space}

Fix any finite word $Q_1\cdots Q_k$ in $\forall$ and mere $\exists$. For a primitive
recursive test $R_n$ on $k$ binary strings of length $n$, let
\[
 b_n=Q_1s_1\in 2^n\,\cdots\,Q_ks_k\in 2^n\ R_n(s_1,\ldots,s_k).
\]
Each $b_n$ is decidable. An increasing test preserves success on coordinatewise
extension, and a decreasing test preserves it on restriction. In the syntax use
cumulative disjunctions or conjunctions over prefixes, so this property is provable.

\Needspace{11\baselineskip}
\begin{prop}\label{prop:payoff}
For $x_i:\Cant$, the following equivalences hold in $\TT$.
\begin{align*}
 Q_1x_1\cdots Q_kx_k\,\exists n\,R_n(\vec x\res n)
   &\longleftrightarrow\exists n\,b_n &&\text{for increasing }R,\\
 Q_1x_1\cdots Q_kx_k\,\forall n\,R_n(\vec x\res n)
   &\longleftrightarrow\forall n\,b_n &&\text{for decreasing }R.
\end{align*}
Every closed sentence of the first form valid in $\E$ has a
finitary proof in $\TT$. Validity in $\E$ is respectively
$\Sigma^0_1$-complete and $\Pi^0_1$-complete for the two forms,
with the same answers in $\E_0$.
\end{prop}
\begin{proof}
For a decidable prefix-closed binary tree present its paths by setting the
characteristic terms of forbidden cylinders equal to zero. If there is no path, (A1)
gives $1=0$ in the algebra. A finite certificate for this equality covers Cantor space
by finitely many forbidden cylinders, so a level at least as long as all their prefixes
is empty. Conversely, if each level is inhabited then $0\ne1$ in the algebra by that
same certificate test. Thus the map from $\two$ is injective, and (A2) gives mere
existence of a path.

Eliminate the quantifiers from the right, keeping the earlier variables as parameters.
For $\forall x$ and increasing payoff, the tree of prefixes at which the test still
fails has no path, so one level suffices uniformly in $x$. For $\exists x$ and
decreasing payoff, a witness at each level makes every level of the success tree
inhabited and yields a path. The reverse implications and the other two interchanges use
restriction to a prefix or extension by zeros. At each step the finite predicates retain
monotonicity because the restriction maps on strings are onto.

In either light model the resulting arithmetic sentences have
their ordinary truth values. Universal quantification over
$\N$ tests all numerals, and a merely existing numeral in the
closed context can be chosen since covers of the point split.
For the open payoff, a true $b_n$ has a proof by finite computation. The equivalences
give the two complexity upper bounds. For hardness let the tests ignore the strings and
record halting by stage $n$, or its complement.
\end{proof}

\section{Recovering the light site from Cantor space}\label{sec:generator}

Internal validity alone has a simple limitation. With componentwise universes
$\E\times\E$ has the same closed internal truths as $\E$, but has four subterminals. To
recover the model we use a condition on how the internal object $\Cant=\two^\N$ maps to
other objects of the ambient $\infty$-topos $\X$.
\begin{equation}\label{eq:gen}
 \text{For each }X\in\X\text{ there is an external set }I
        \text{ and a map }\coprod_{i\in I}\Cant\epi X .
\end{equation}
An arbitrary internal index would make this vacuous by allowing the projection $X\times\Cant\to X$.

\begin{theorem}[Cantor generation]\label{thm:gen}
Let $\X$ be a nondegenerate Grothendieck $\infty$-topos satisfying \textup{(A1)--(A3)}.
If \eqref{eq:gen} holds, then $\X^\wedge\simeq\E$. Among hypercomplete such topoi,
$\X\simeq\E$ exactly when \eqref{eq:gen} holds. It suffices to assume \textup{(A3)} for
the coproducts indexed by sieves on the small site used below.
\end{theorem}
\begin{proof}
We recover first the test objects, then the covering sieves, and finally the hypercompletion.

\head{Global witnesses.}
Every noninitial object has a point by \eqref{eq:gen}, since $\Cant$ contains the zero
sequence. Thus the only subterminals are $\zero$ and $\unit$, and every effective
epimorphism to $\unit$ splits. We may choose a global witness externally for any merely
inhabited closed type. Moreover $\Gamma\Delta A=A$ for every ordinary set $A$, since a
global section decomposes $\unit$ into disjoint subterminals.

\head{The test objects.}
For $S\in\St$ set $K(S)=\Sp(\Delta\Cl(S))$. The discrete object functor preserves finite
limits and set colimits, so it preserves Boolean presentations. A countable algebra has
a countable presentation by its operation tables. Conversely an internal countably
presented algebra over the terminal context has an actual presentation by the splitting
property. Its relations form a global map $\Delta\N\to\Delta F_{\rm ord}$, where $F_{\rm
ord}$ is the ordinary free algebra. By the formula for $\Gamma\Delta$ these are an
ordinary sequence of relations. Hence every global Stone type is equivalent to some
$K(S)$ by classical Stone duality.

By (A1), pullback of clopens identifies maps $K(S)\to K(T)$ with Boolean homomorphisms
$\Delta\Cl(T)\to\Delta\Cl(S)$. These are precisely the ordinary homomorphisms, again by
$\Gamma\Delta$. Thus $K$ is fully faithful. It preserves finite limits because finite
colimits of countable Boolean algebras are countable, their presentations are preserved
by $\Delta$, and spectra turn them into limits. It takes finite disjoint unions to
coproducts. Indeed the value on $(1,0)$ of a homomorphism from a binary product to
$\two$ decides through which projection it factors. The empty case uses the trivial
algebra. By (A2) and preservation and reflection of injections by $\Delta$, $K(f)$ is
epi exactly when $f$ is onto. In particular the ordinary Cantor space represents $\Cant$
under $K$.

\head{The topology.}
Suppose the arrows $S_i\to S$ of a sieve induce an effective epimorphism
\[
                     \coprod_{i\in I}K(S_i)\epi K(S).
\]
Apply (A3) and choose a global witness. We obtain a Stone cover $K(T)\epi K(S)$ lifting
to the coproduct. Its index map $h:K(T)\to\Delta I$ defines a function $T\to I$ on
points. The fiber of each value is clopen, since by (A1) every map $K(T)\to\two$
represents a clopen of $T$. Compactness gives a finite set $I_0$ containing the image on
points. The indicator of $I\setminus I_0$ composed with $h$ vanishes on points, hence is
the zero morphism by the same clopen calculation. Thus the lift factors through the
finite subsum, which therefore covers. Conversely a finite jointly surjective family
gives a cover by the finite coproduct and surjection properties of $K$. Applied to a
sieve generated by a family, the calculation selects finitely many arrows, each
factoring through some family member. This gives precisely the topology of $\St$.

\head{Passage to hypercompletion.}
The $K(S)$ are sets, so hypercompletion preserves them and their epimorphism topology.
Indeed coproducts and images of sets are computed in the same ordinary topos. They cover
every object of $\X^\wedge$ by applying hypercompletion to \eqref{eq:gen}. Let $R$ be
restricted Yoneda on $\X^\wedge$ and $F:\PP(\St)\to\X^\wedge$ its left adjoint, the
colimit-preserving extension of $K$. Since $K$ preserves finite limits, so does $F$ by
\cite[Proposition 6.1.5.2]{HTT}.

We verify that the counit $\epsilon_Z:FRZ\to Z$ is an equivalence. Every map $K(S)\to Z$
factors through it by naturality, since $\epsilon_{K(S)}$ is invertible by full
faithfulness of $K$. Thus the counit is epi for every $Z$. Moreover the maps $K(S)\to
FRZ$ obtained by applying $F$ to the elements $yS\to RZ$ are jointly epi, by the
representable cover of a presheaf. Write $A,B$ for two such test objects with their maps
to $Z$. Pulling the diagonal of $\epsilon_Z$ back along
\[
                    A\times_Z B\longrightarrow FRZ\times_Z FRZ
\]
gives the counit of $A\times_Z B$. Indeed its source is $A\times_{FRZ} B\simeq
FR(A\times_Z B)$ by left exactness, compatibly with the map to $A\times_Z B$. These
tests cover the target of the diagonal. Since connectivity is local on the target,
induction on the degree of connectivity, simultaneously for all $Z$, proves that every
counit is infinitely connected. Hypercompleteness proves the claim.

We have exhibited a left exact localization. A sieve is the image of the sum of its
arrows. Preservation of images and the topology calculation show that $F$ inverts
exactly the covering sieve inclusions. It therefore factors through $\E_0$.

The induced reflector $\E_0\to\X^\wedge$ inverts no proper monomorphism. Pull an
inverted mono back along each map to its target from a representable. The resulting
subobjects are closed sieves, which by the preceding calculation must cover, hence are
maximal. Representables detect equivalences. By \cite[Proposition 6.5.2.16]{HTT}, every
map inverted by the reflector is infinitely connected. Conversely a colimit-preserving
left exact functor preserves infinite connectivity, and the target is hypercomplete.
Thus this reflector is precisely hypercompletion.

In $\E$ the object $\Cant$ is represented by the ordinary Cantor space. Every nonempty
light profinite space is its continuous image, by successively choosing branches in a
pruned binary tree for a closed embedding. Since representables cover every object,
\eqref{eq:gen} follows.
\end{proof}

The same representable covers prove \eqref{eq:gen} in $\E_0$, where
Theorem~\ref{hyp:thm:main} rules out hypercompleteness. In the opposite direction, in
the hypercomplete model $\Fun(\omega,\E)$ there is no map from the constant Cantor space
to $L_1(*)$, which is empty at stage zero. The external covering condition and the
internal Whitehead principle thus impose separate restrictions.

\part{Cubical presheaves and the two descent conditions}\label{part:cubical}

\section{The underlying category of cubical presheaves}\label{sec:cobar}

The preceding results separate the covering topology from the assertion that infinitely
connected maps are equivalences. To see where each condition enters a cubical
presentation, we first identify the category obtained before imposing either one. Two
comparisons are needed. One removes chosen cobar structure. The other replaces an
internal category of Boolean algebras by a skeleton of ordinary algebras. The latter
step must account for families over the entire cubical object of algebras.

We follow the notation and numbering of Coquand, H\"ofer and Sattler \cite{CHS},
abbreviated CHS. Write $T$ for their base descent operation and $D$ for the cobar
operation. For an internal strict category $C$ with fibrant family of arrows, let
$\M(C)$ consist of closed fibrant $DT$-modal types over the terminal context. We take
all maps of the underlying presheaves. In particular a map need not preserve chosen
fillers. Write $W$ for the maps admitting type-theoretic homotopy inverses. All
localizations in this part are $\infty$-categorical.

\subsection{Forgetting cobar structure}

Let $\mathcal L(C)$ consist of levelwise fibrant, levelwise $T$-modal internal
presheaves, with all strict natural maps. The class $W_0$ consists of levelwise
equivalences. For a varying object space $C_0$, such an equivalence has a witness over
$C_0$ in the base. Levelwise fibrancy supplies homogeneous fillers at each $x:C_0$,
uniform in the cubical parameters. CHS Theorem~21 strengthens this to a fibration over
$C_0$.

\begin{lemma}\label{lem:cobar}
Forgetting structure and applying $D$ give relative functors inducing inverse equivalences
\[
                 \M(C)[W^{-1}]\simeq\mathcal L(C)[W_0^{-1}].
\]
\end{lemma}
\begin{proof}
CHS Theorem~29 identifies $DT$-modality with $D$-modality together with base
$T$-modality of the underlying family. By CHS Proposition~17 the forgetful functor
preserves and detects weak equivalences on $\M(C)$. In the other direction, for
levelwise fibrant $A$ the object $DA$ is fibrant and $D$-modal, and $\tau_A:A\to DA$ is
a levelwise equivalence by CHS Lemmas~12, 14 and 16. Base $T$-modality passes across
this equivalence. Thus $D$ takes $\mathcal L(C)$ into $\M(C)$, and CHS Proposition~13
shows that it takes $W_0$ into $W$. The natural maps $\tau_A$ compare both composites to
the identity by weak equivalences, using detection on $\M(C)$.
\end{proof}

For a small ordinary category $A$ viewed as constant, $\mathcal L(A)$ consists of strict
$A^\op$-diagrams in the base category $\B$ of fibrant $T$-modal types. The restriction
maps are arbitrary maps subject to functoriality. Classical choice assembles
componentwise witnesses of homotopy equivalence into a simultaneous witness. Write
$W_{\B}$ for homotopy equivalences in the base.

\begin{prop}[Constant site]\label{prop:strict}
Suppose $\B$ and Kan complexes admit relative functors in both directions whose
composites are linked to the identity by zigzags of natural weak equivalences. Then
\[
                   \M(A)[W^{-1}]\simeq\Fun(NA^\op,\Sc).
\]
The conclusion also holds if $\B[W_{\B}^{-1}]\simeq\Sc$ and $\B$ is a saturated category
of fibrant objects with functorial factorization and small products preserving
fibrations and trivial fibrations.
\end{prop}
\begin{proof}
In the first case apply the functors and zigzags objectwise. Functorial Kan replacement
compares strict diagrams in Kan complexes with all simplicial presheaves by objectwise
weak equivalences. The conclusion follows from \cite[Corollary 7.9.9]{Cisinski} and
Lemma~\ref{lem:cobar}.

For the second assertion, small products with the stated properties give homotopy
completeness in \cite[Definition 7.7.2]{Cisinski}. Functorial factorization supplies the
objectwise factorization on diagrams. Saturation now gives the hypotheses of the dual of
\cite[Example 7.9.6 and Theorem 7.9.8]{Cisinski} for the nerve of $\B$. This identifies
the localization of strict diagrams with diagrams in the localization.
\end{proof}

\subsection{Restriction to ordinary tests}

For the rest of this part take $T=\id$ and the Dedekind cubical base of
Appendix~\ref{app:base}. Restriction to a full family of representatives will detect
equivalences. To prove that it also recovers arbitrary diagrams we construct an inverse
using a strict right Kan extension.

\begin{lemma}[Restriction]\label{lem:restriction}
Let $i:A\to C$ be a strict functor from a constant small category to a CHS site. Assume the following.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each $a,b$, the map from the constant cubical set on $A(a,b)$ to $C(ia,ib)$ is an isomorphism.
\item Each vertex of $C_0$ is equivalent to some $ia$ by arrows inverse up to cubical
paths in the hom objects.
\end{enumerate}
Restriction $\mathcal L(C)\to\mathcal L(A)$ induces an equivalence after localization at $W_0$.
\end{lemma}
\begin{proof}
An internal presheaf sends the arrows in (ii) to homotopy equivalences, since its action
is cubical. Thus a map which is an equivalence at the $ia$ is one on every vertex fiber.
By CHS Theorem~21 the families are fibrant over $C_0$. Lemma~\ref{lem:fibers} upgrades
these fiberwise tests to a single equivalence over $C_0$. This proves detection.

For $P\in\mathcal L(A)$ take the strict right Kan extension of its cobar replacement.
Internally in cubical sets it is
\[
        G(P)(x)=\Nat_{A^\op}\big(C(i-,x),D_A P\big).
\]
Composition in $C$ gives the presheaf structure. To fill a homogeneous open box of
strict natural maps, fix $a$ and $u:C(ia,x)$. Keep $u$ constant in the filling
direction, evaluate the given partial maps at $u$, and use the filler in $(D_A P)(a)$.
For $v:b\to a$, the restriction of this filler equals the filler at $u\circ i(v)$
because CHS Lemma~12 supplies fillers commuting with restriction. This is the reason for
the cobar replacement. The resulting maps are strictly natural and uniform in $x$ and
the remaining parameters.

By (i) and strict Yoneda, $i^*G(P)\cong D_A P$. Detection thus implies that $G$
preserves weak equivalences. For $B\in\mathcal L(C)$, restriction of an element along
each $ia\to x$ followed by $\tau$ gives a natural map $B\to G(i^*B)$. Its restriction is
the cobar unit under Yoneda, so the map belongs to $W_0$. Together with $P\to D_A P\cong
i^*G(P)$ this gives the two required comparisons.
\end{proof}

\begin{theorem}[The Boolean site]\label{thm:chs}
Use Dedekind cubes with all monomorphisms as cofibrations and $T=\id$. Let $C$ be the
opposite of the category of countably presented Boolean algebras in h-sets from CHS
Construction~39, taking the full object type of such algebras in a fixed smaller
universe. For $A$ a skeleton of ordinary countable Boolean algebras taken oppositely,
\[
             \M(C)[W^{-1}]\simeq\Fun(NA^\op,\Sc)\simeq\PP(\St).
\]
The constant site $\St$ gives the same localization.
\end{theorem}
\begin{proof}
Take an ambient universe containing the indicated object type.
We use the arrow formula of CHS Construction~39 directly on
the full type of algebras with a mere countable presentation.
Over a variable pair of algebras the arrow type is a dependent
sum over the underlying function. Its fibers are dependent
products of maps between path types. This gives a fibrant
family over $C_0\times C_0$. The comparison below needs no projectivity
assumption on an internal universe of presentation indices
as in CHS \S6.1.2. In particular we will choose presentations
externally only at closed vertices.

We check the two
hypotheses of Lemma~\ref{lem:restriction} for inclusion of constant algebras. In the
algebra direction a CHS arrow $h:B\to B'$ carries, for each operation $o$, tuple $u$ and
output $v$, a map of path types
\[
              (o_B(u)=v)\longrightarrow(o_{B'}(hu)=h(v)).
\]
Such data compose strictly. Between constant cubical algebras a function in a cube of
parameters is constant in those parameters, since cubes are connected. Paths in the
constant sets express ordinary equality. The extra data therefore exist precisely for
homomorphisms and are then unique. Taking opposites proves (i).

For (ii), let $B$ be a closed fibrant h-set and let $j^*$ denote restriction to chains
as in Appendix~\ref{app:base}. There is a cubical map
\[
                 B\longrightarrow \Delta\pi_0(j^*B)
\]
to the constant cubical set, obtained by taking the component of any vertex of a cube.
Edges connect the vertices, so this is well defined and natural. The simplicial set
$j^*B$ is a Kan $0$-type. Indeed the endpoint pair of the cubical path object restricts
to a Kan fibration and the constant path inclusion to a homotopy equivalence.
Restriction preserves pullbacks, so the simplicial path spaces between vertices are
modeled by restrictions of the cubical path types. Each such type is a proposition. It
is contractible if it has a vertex and empty otherwise, since every cube has vertices.
The component map thus restricts to a weak equivalence and is a cubical equivalence by
Proposition~\ref{prop:base}. Naturality and preservation of finite products by $\pi_0$
on Kan complexes show that it respects the Boolean operations.

Consequently closed h-sets with functions modulo homotopy are equivalent to ordinary
sets, with constants giving the inverse. A closed merely inhabited type has a vertex in
this base. If it had none, the type would be empty and elimination of its truncation
into the empty type would give a contradiction. This lets us choose a presentation from
a closed witness of countable presentability. Natural numbers and their decidable
subtypes correspond to the usual sets by the natural numbers universal property and
finite limits. Free algebras and set quotients correspond under the equivalence of
h-sets by their universal properties. Thus the ordinary algebra is countable. In the
converse direction ordinary operation tables give a countable presentation.

A homotopy inverse of an equivalence preserving operations preserves them as well, by
applying the equivalence to the identities to be proved. The extra arrow data are
propositions for h-sets. Hence inverse homotopies lift to paths of arrows as in CHS
Lemma~40. This proves (ii). Lemmas~\ref{lem:cobar} and \ref{lem:restriction},
Propositions~\ref{prop:strict} and \ref{prop:base}, and classical Stone duality give the
asserted equivalences.
\end{proof}

\section{Sheafification and Postnikov completion}\label{sec:post}

Fix the comparison of Theorem~\ref{thm:chs}. Denote the objects corresponding to $yS$
and to a sieve $R\subseteq yS$ by $\widehat S$ and $\widehat R$. Mapping spaces are
derived. The two descent conditions can now be applied successively to closed cubical
types.

\Needspace{17\baselineskip}
\begin{theorem}[Two localizations]\label{thm:local}
The closed types $X$ satisfying
\begin{equation}\label{eq:sieve}
   \Map(\widehat S,X)\xrightarrow{\ \sim\ }\Map(\widehat R,X)
       \quad\text{for every covering sieve }R\subseteq yS
\end{equation}
present $\E_0$. Among them the closed types satisfying
\begin{equation}\label{eq:post}
      X\xrightarrow{\ \sim\ }H(X):=\lim_{n\ge0}\tau_{\le n}^{\E_0}X
\end{equation}
present $\E$. The second localization is proper and fixes every finitely truncated object.
\end{theorem}
\begin{proof}
Condition \eqref{eq:sieve} is the sieve definition of sheafhood. The proof of (A4) in
Proposition~\ref{prop:sound} shows that $\E_0$ is replete. By \cite[Lemma 4.10, (1)
$\Rightarrow$ (6)]{Clausen} the map in \eqref{eq:post} is infinitely connected. Its
target is hypercomplete, being a limit of truncated sheaves. It therefore realizes
hypercompletion. Compare \cite[Theorem A]{MR}. The truncations must be taken in sheaves,
since objectwise truncation of a presheaf can destroy descent.

In particular take $Z=|yU_\bullet|_{\E_0}$ from Theorem~\ref{hyp:thm:main}. Its
infinitely connected augmentation to the set $yS$ induces compatible equivalences
$\tau_{\le n}^{\E_0} Z\simeq yS$ for $n\ge0$. Thus the map $Z\to H(Z)$ is the very
augmentation for which a section is impossible.

To justify restricting the category of closed types before localization, give $\M(C)$
its category of fibrant objects structure, with fibrations the display maps up to
isomorphism. Dependent sums and substitution give composition and pullback. Contractible
fibers remain contractible under substitution. The path object with its endpoint pair is
functorial for all underlying maps and gives the mapping path factorization.
Invertibility modulo homotopy gives a homotopy inverse, hence weak equivalences are
saturated. Pullbacks along displays compute homotopy pullbacks. Under the comparison one
evaluates them on the chosen representatives and applies $j^*$, obtaining ordinary
pullbacks along Kan fibrations.

Each of the two full classes is closed under equivalences and homotopy limits. Thus both
inherit the fibrant object structure and functorial path objects. By \cite[Theorems 3.12
and 4.11]{Low}, mapping spaces are computed by nerves of categories of spans whose left
leg is a trivial fibration. Whenever the source belongs to the class, the middle object
belongs to it too. The same spans and maps of spans consequently compute the mapping
spaces in the full class and in $\M(C)$.
\end{proof}

\subsection{The truncation bound for nullity}

For a presheaf family $p:P\to B$, nullity of $X$ means that $X\to X^{P_b}$ is an
equivalence internally for $b:B$. On the generating objects of the slice this is the
requirement that
\[
          \Map(yT,X)\longrightarrow \Map(yT\times_B P,X)
\]
be an equivalence for each $b:yT\to B$. In particular \eqref{eq:sieve} is nullity for
the single family of propositions
\[
                    \coprod_{(S,R)}R\longrightarrow\coprod_{(S,R)}yS
\]
indexed externally by all covering sieves. A map from a representable selects one
summand by Yoneda and pulls the sieve back to a covering sieve. Conversely each original
test occurs by taking the identity of $yS$.

This interpretation also applies to a family in the cubical presentation. In a span as
above the trivial fibration admits a section by contractibility of its fibers. We may
thus represent a derived map by an actual map, then by a display via mapping path
factorization. The fibration categories of displays present
the slices \cite[Theorem~3.1]{Kapulkin}.

For a display $p$, pullback between the display slices has the
ordinary right adjoint $\Pi_p$. In this presheaf model currying
and evaluation are strict inverses on underlying maps, by the
strict function $\eta$-rule. They are available here because
maps need not preserve chosen filling operations. In the fiber
notation $a:A$ for $p$, the strict natural isomorphism
\[
 \prod_{a:A}\sum_{b:B(a)}C(a,b)
 \ \cong\
 \sum_{s:\prod_{a:A} B(a)}\prod_{a:A}C(a,s(a))
\]
identifies the image of a display over $B$ with the projection
on the right. If all $C(a,b)$ are contractible, the fibers of
this projection are contractible by function extensionality.
Thus $\Pi_p$ preserves fibrations and trivial fibrations. It
preserves the terminal object and pullbacks of fibrations by
adjunction. This verifies exactness and identifies its derived
functor with the right adjoint to base change
\cite[Definition~5.1 and Theorems 4.1 and 5.3]{Kapulkin}.
This argument identifies the locality
condition for a given family at the level of the underlying category. It does not
construct strict computation rules for a syntactic reflector.

\begin{corollary}\label{cor:cubicalnull}
Suppose for each $b:yT\to B$ the pullback $yT\times_B P\to yT$ is finitely truncated,
with bound allowed to depend on $b$. If every light hypersheaf is null for $p$, then
every ordinary light sheaf is null for $p$.
\end{corollary}
\begin{proof}
Each pullback is inverted by hypersheafification. Ordinary sheafification preserves
truncated maps by left exactness. Since its target $yT$ is a set, the resulting source
is finitely truncated as well. Hypercompletion fixes both, so ordinary sheafification
already inverts the pullback. The mapping space test gives the result.
\end{proof}

Thus no collection of such families can impose \eqref{eq:post} while retaining all
hypersheaves. Corollary~\ref{ca:cor:cubical} supplies one higher family that does so,
namely the presheaf realization of the universal hypercover over its represented base.

\subsection{The topology determined by the Stone axioms}

Within ordinary subcanonical topologies the first localization is forced as soon as the
two-point test has its expected meaning.

\begin{prop}\label{prop:topology}
Let $J'$ be a subcanonical Grothendieck topology on $\St$. Suppose the two point
inclusions exhibit the represented two-point space as $\unit\amalg\unit$ in
$\Sh_{J'}(\St,\Sc)$. If \textup{(A1)--(A3)} hold there, then $J'$ is the finite jointly
surjective topology.
\end{prop}
\begin{proof}
Subcanonicity gives nondegeneracy. Since Yoneda preserves existing limits, the two-point
assumption identifies the represented Cantor space with $\Cant$. More generally
$yS\simeq K(S)$ in the notation of Theorem~\ref{thm:gen}. Indeed the Boolean operation
equations cut out $S$ inside $2^{\Cl(S)}$. Yoneda preserves this limit, and the internal
homomorphisms $\Delta\Cl(S)\to\two$ are cut out by the same equations because the domain
is a coproduct of units.

For nonempty $S$ a continuous surjection from Cantor space induces an injection on
clopens, hence by (A2) an effective epimorphism of representables. The represented empty
space is initial, as the pullback of the two different points of $\two$. Representables
cover all sheaves, so \eqref{eq:gen} holds. The covering calculation of
Theorem~\ref{thm:gen} now applies to the $yS$. A sieve is covering precisely when its
arrows are jointly epi in sheaves, which determines $J'$.
\end{proof}

\subsection{The internal Postnikov construction}

The limit in \eqref{eq:post} also admits a type-theoretic construction. Assume uniformly
available finite truncations, function extensionality and (A4) for arbitrary types. A
type is $d$-connected if its $d$-truncation is contractible, and a map is $d$-connected
when all its fibers are. Call a type local if precomposition with each infinitely
connected map induces an equivalence of function types.

\begin{prop}\label{prop:internal}
Internally the unit $X\to H(X)$ is infinitely connected and exhibits a reflection into
the local types. If the univalent universe of small types is closed under countable
limits and finite truncations, the type of small local types is local in the larger
universe.
\end{prop}
\begin{proof}
Applying (A4) to the finite partial products of a sequence of merely inhabited types
gives countable choice for arbitrary types. The connectivity estimate we need loses one
degree. A tower of $k$-connected types, $k\ge0$, has $(k-1)$-connected limit. For $k=0$,
merely choose one point per term and then paths comparing consecutive points, again by
countable choice. This gives mere inhabitance also for larger $k$. For the induction
step, paths between two cones form a limit of paths between their components. Its
transition maps are induced by the original maps and conjugated by the two cone paths,
by function extensionality applied to compatible sequences. The induction hypothesis
yields the required connectivity of these path types. Taking fibers over a fixed
compatible sequence gives the same estimate for maps between towers.

Fix $d\ge-1$. In the tail $n\ge d+1$ each unit $X\to\tau_{\le n}X$ is at least
$(d+1)$-connected. Apply the estimate to this map out of the constant tower. Since
omitting a finite initial segment preserves the limit, $X\to H(X)$ is $d$-connected for
every $d$. Truncation elimination on fibers shows that truncated targets are local.
Locality is closed under limits, so $H(X)$ is local. Connectivity of the unit now gives
the universal property. In particular locality is equivalent to the small predicate
$\operatorname{isEquiv}(X\to H(X))$.

To recover a compatible tower of small $n$-types $A_n$ with $\tau_{\le n}A_{n+1}\simeq
A_n$, put $A=\lim_n A_n$. For $d\ge0$ the maps from the tail to $A_{d+1}$ are
$(d+1)$-connected, so $A\to A_{d+1}$ is $d$-connected. Composing with $A_{d+1}\to A_d$
yields $\tau_{\le d}A\simeq A_d$. The cone paths identify the two maps at each
transition after precomposition by $A\to\tau_{\le d+1}A$, hence also before
precomposition by truncation elimination. By univalence these equivalences and squares
give equality of compatible sequences. Thus truncation and passage to the limit identify
the type of small local types with
\[
          \lim_{n\ge0}\mathcal U_{\le n},\qquad
          \mathcal U_{\le n+1}\to\mathcal U_{\le n},
          \quad B\longmapsto\tau_{\le n}B .
\]
Univalence makes each $\mathcal U_{\le n}$ an $(n+1)$-type. Their limit is local.
\end{proof}

\Needspace{15\baselineskip}
\subsection{A single section in an intermediate localization}

Theorem~\ref{main:null} tests descent after all base changes of the universal
hypercover. For a left exact reflection, a section before base change suffices, since
all its pullbacks are again sections.

\begin{theorem}\label{thm:interval}
Let $L:\E_0\to\mathcal Y$ be an accessible left exact reflection with
$\E\subseteq\mathcal Y\subseteq\E_0$ as full replete subcategories.
Then $\mathcal Y$ satisfies \textup{(A1)--(A4)} and \eqref{eq:gen}. For the universal
augmentation $q:Q=|y\U_\bullet|_{\E_0}\to yB$ the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $Lq$ has a section over $yB$.
\item $Lq$ is an equivalence.
\item $\mathcal Y=\E$.
\end{enumerate}
\end{theorem}
\begin{proof}
The reflector fixes all truncated objects. For maps between local objects the two
categories agree on effective epimorphisms. Indeed $L$ preserves images. An image mono
inverted by $L$ is inverted by hypercompletion, hence is an equivalence, since an
infinitely connected mono is invertible. Thus the same representable covers test local
existence. Limits of local objects are computed in $\E_0$, and dependent products
between local objects are local by the slice adjunction for a left exact reflection. The
proofs of Proposition~\ref{prop:sound} therefore apply, including the higher type
instances of (A3) and (A4). Applying $L$ to the Cantor covers gives \eqref{eq:gen}.

Clearly (iii) implies (ii) and (ii) implies (i). Suppose (i) holds and take
$X\in\mathcal Y$. The map $X\to H(X)$ and all its iterated diagonals are infinitely
connected in $\E_0$ with local sources and targets. For each such map and each $yT$
mapping to its target, the proof of Theorem~\ref{main:null} supplies a lift on the
source of some base change $q_g$ of $q$. Reflect this lift. Left exactness makes $Lq_g$
a pullback of $Lq$, so a section now gives a lift on $yT$ itself. Hence every fiber of
$X(T)\to H(X)(T)$ has a point, and the same is true of all its iterated path spaces.
Each fiber is contractible. This proves $X\simeq H(X)$, hence (iii).
\end{proof}

\part{The binary cover in rational cohomology}\label{part:coh}

\section{The extension class of the cover}\label{abs:sec:ext}

At the first stage of the hypercover, a lift chooses a bit at each infinite coordinate.
After linearization a lift may instead be a rational combination of choices of total
mass one. The obstruction to such a lift is an extension class. We shall follow its
products through changes of base and changes of coefficients. A single countable compact
space will detect all the products.

Write $\nn=\N\cup\{\infty\}$ for the convergent sequence $J$ of Section~\ref{sec:test},
with $0\in\N$. Recall that $I=\N_{>0}$, $S=\nn^I$ and $C=2^I$. Suppressing the free
Cantor factor in $U_0$ leaves the surjection
\[
 p:Y\longrightarrow S,\qquad
 Y=\{(x,u)\in S\times C\mid x_i<\infty\ \Longrightarrow\
                       u_i=x_i\bmod 2\}.
\]
For now all coefficients belong to one abelian category. Put
\[
 \A=\Sh(\St,\Q\text{-}\mathsf{Vect}),\qquad
 H^m(X,F)=\Ext^m_\A(\Q[X],F),
\]
where $\Q[X]$ denotes the free rational sheaf on $yX$. The class in question is
\begin{equation}\label{abs:eq:e}
 0\longrightarrow L\longrightarrow\Q[Y]\xrightarrow{\Q[p]}\Q[S]
     \longrightarrow0,\qquad e\in H^1(S,L).
\end{equation}
Thus $e$ is the boundary of $[\id_S]$. Take exterior products in the order of the factors and write
\[
                  e_m=e^{\boxtimes m}\in H^m(S^m,L^{\otimes m}).
\]
Tensor products are over $\Q$ unless otherwise specified. For $x:X\to S^m$ only the
first variable of $\Ext$ changes in forming $x^*e_m$. A \emph{lift from $\mathcal R$}
means a morphism $r:\mathcal R\to L^{\otimes m}$ together with $\xi\in H^m(X,\mathcal
R)$ such that $r_*\xi=x^*e_m$. Even the choice of $r$ is allowed to vary.

\begin{theorem}\label{abs:thm:main}
For every $m\ge1$, $e_m\ne0$ and $e_m$ has no lift from $\Q[D]$ for any $D\in\St$. For
$m\ge2$ it also has no lift from
\[
              J_q=\ker\big(\Q[D]\xrightarrow{\Q[q]}\Q[B]\big)
\]
for any continuous map $q:D\to B$ in $\St$. The same assertions hold for $x^*e_m$ if $x$
admits arbitrarily long independent blocks in the sense of
Section~\ref{abs:sec:cochain}.

There is a countable compact subspace $H\subset Z=S^I$ of Cantor--Bendixson rank
$\omega+1$ on which all these conclusions hold for every $m$, with $x$ the first $m$
projections. They hold as well for the composite
\[
 T\times T'\xrightarrow{q_1\times q_2} C\times C
    \xrightarrow{+} C\xrightarrow{\sim} Z\longrightarrow S^m
\]
for any surjections $q_1,q_2$ in $\St$, where addition is bitwise modulo two.
\end{theorem}

The bound $m\ge2$ is necessary since $L=J_p$. The condition on the map defining $J_q$
also matters. An arbitrary linear morphism between free sheaves can have $L^{\otimes m}$
itself as kernel (Remark~\ref{abs:rem:linear}).

Two constructions put the conclusion in perspective. First, the products assemble into
the powers of a single class. Their persistence at every finite stage leaves open the
behavior of the sequential colimit.

\begin{theorem}\label{abs:thm:self}
There is a self-extension $u\in\Ext^1_\A(A,A)$ with $u^m\ne0$ for every $m\ge1$. It
remains nonzero on restriction to the slice over any effective
epimorphism $U\to1$ in $\E_0$. Its boundary map $\partial_u:HA\to\Sigma HA$ on Eilenberg--Mac Lane spectra has
nonzero iterates, and in ordinary sheaves of spectra
\[
 \colim\big(HA\xrightarrow{\partial_u}\Sigma HA
        \xrightarrow{\Sigma\partial_u}\Sigma^2 HA\longrightarrow\cdots\big)
       \simeq 0 .
\]
\end{theorem}

Second, a surjection from a free sheaf onto $L$ gives a nonzero class in degree two by
Theorem~\ref{abs:thm:main}. The choice of the surjection can force a further
obstruction.

\begin{theorem}\label{abs:thm:noncech}
There is a space $E\in\St$ of labelled edges with an epimorphism $\Q[E]\epi L$ sending
each edge to the difference of its endpoints, such that for $J$ the kernel the
connecting image of $e$ in $H^2(S,J)$ has no \v{C}ech representative on any cover of
$S$.
\end{theorem}

We first prove Theorem~\ref{abs:thm:main}. A lift would express an explicit product of
bit differences as a coboundary plus a cocycle with the proposed coefficients. To
isolate the product we must project to a summand indexed by a moving point of the base.
This projection can jump when base points coalesce. We keep count of the possible
coalescences, then use an alternating average to separate the product from both terms of
the proposed expression.

\section{Cochains on independent blocks}\label{abs:sec:cochain}

For indexing the coordinates in this part put $[N]=\{1,\ldots,N\}$. An \emph{independent
block of length $N$} for $x=(x_1,\ldots,x_m):X\to S^m$ is a map $b:\nn^{mN}\to X$ in
$\St$ and injections $\iota_g:[N]\to I$ such that
\[
       (x_g b(t))_{\iota_g(i)}=t_{g,i}
                 \qquad (1\le g\le m,\ i\in[N]).
\]
No condition beyond continuity is imposed on the other coordinates. Through
Section~\ref{abs:sec:cones} we assume that $N$ can be taken arbitrarily large. The
coordinate numbered $i$ in group $g$ will mean $\iota_g(i)$.

\subsection{From an extension to a finite cochain identity}

Evaluation at $*$ is exact since every cover of $*$ splits. At this test, free sheaves
and tensor products have their usual algebraic values. In particular
\[
       L(*)=\bigoplus_{s\in S}\ker\big(\Q[Y_s]\longrightarrow\Q\big),
\]
where the brackets on the right denote free vector spaces on sets of points. Tensoring
in $\A$ is exact. Indeed tensoring presheaves objectwise preserves injections and
abelian sheafification is exact. Right exactness follows by adjunction. We have
$\Q[X]\otimes\Q[T]\simeq\Q[X\times T]$. Also, $J_q$ is generated locally by differences
$[d]-[d']$ with $q(d)=q(d')$, by computing the kernel before sheafification.

We use the natural identification
\begin{equation}\label{abs:eq:coh-identification}
                  H^m(X,F)\simeq\pi_0 K(F,m)(X).
\end{equation}
For clarity, choose an injective resolution $F\to I^\bullet$. Apply connective
truncation and Dold--Kan to $I^\bullet(T)[m]$ in cohomological indexing. The resulting
space satisfies descent. Indeed the augmented free complex of a covering \v{C}ech nerve
contracts locally, so applying each $\Hom(-,I^q)$ gives exact augmented rows. For a finite covering family we take its disjoint union,
whose fiber powers expand into the family of all intersections.
The first-quadrant total complex thus computes the complex on the base. Passage from
complexes to their associated spaces preserves limits. Local exactness of the resolution
identifies the resulting $m$-truncated sheaf with $K(F,m)$, and its components over $X$
are $H^m(I^\bullet(X))$. This description respects connecting maps and works over $\Z$
and on representable slices as well. Restriction to a slice preserves Eilenberg--Mac
Lane objects, and evaluation at its terminal test gives the same cohomology for a
restricted coefficient.

Suppose $x^*e_m=r_*\xi$ for $\mathcal R=\Q[D]$ or $J_q$. This includes possible
vanishing by taking $r=0$. We use augmented semisimplicial objects $V_\bullet\to X$ in
$\St$ with surjections to the relative boundary matching spaces in all degrees. Call
such an object a hypercover in this section. Write $\delta$ for the alternating sum of
face pullbacks, beginning with sign $+$.

\Needspace{14\baselineskip}
\begin{lemma}\label{abs:lem:chain}
On some such $V$ there are lifts $y_g:V_0\to Y$ of the $x_g$, a section $\theta\in
L^{\otimes m}(V_{m-1})$ and a cocycle $\psi\in\mathcal R(V_m)$ with
\begin{equation}\label{abs:eq:chain}
  \delta\theta+r\psi
       =\bigotimes_{g=1}^m\big([y_g(v_g)]-[y_g(v_{g-1})]\big),
\end{equation}
where $v_0,\ldots,v_m$ are the ordered vertices. One can arrange finite presentations on
clopen pieces for $\theta$, for $\psi$, and for the image under $r$ of each generator
occurring in $\psi$. A generator for $J_q$ here means a difference in a fiber of $q$.
\end{lemma}

\begin{proof}
We first specify how we compute a connecting map. On a
semisimplicial hypercover $V$ and for an injective resolution $F\to I^\bullet$,
use the total complex with terms $I^q(V_p)$ and differential
$\delta+(-1)^p\dd$. Its augmentation from $I^\bullet(X)$ is a
quasi-isomorphism. Indeed the augmented free sheaf complex
on $V$ is exact. Locally each cycle has a finite formal presentation,
and a further refinement makes its boundary formally zero. For each
base map in the list choose a cone vertex. Cone off the faces and
then the simplices, in increasing dimension, using matching
surjections after further refinements. Give identical faces the
same cone. Then
$\partial\,\mathrm{cone}(c)=c-\mathrm{cone}(\partial c)$ fills
the cycle locally. Applying $\Hom(-,I^q)$ for each injective term
gives exact augmented rows, as in the simplicial computation
\cite[Lemma~25.5.2, Tag 01GW]{Stacks}.

For a short exact sequence $0\to K\to F\to L'\to0$ take compatible
injective resolutions forming a degreewise split short exact
sequence, by the injective horseshoe lemma. Evaluation at $V_p$
and totalization therefore give a short exact sequence of complexes.
A cocycle in $L'(V_p)$ that admits a lift $b\in F(V_p)$ has
connecting image represented by $\delta b\in K(V_{p+1})$.
Indeed $b$ lies in the bottom row and its vertical differential
vanishes. The augmentations identify this connecting map with
the one in sheaf cohomology. This calculation requires a lift
of the particular cochain, and makes no assumption that
$F(V_p)\to L'(V_p)$ is onto.

Begin with the \v{C}ech nerve of the fiber product over $X$ of the covers $x_g^*Y$. The
difference of two lifts of a generator represents its connecting image. For the product,
start with the last factor and introduce preceding factors on the left. To introduce
factor $g$, lift the remaining cocycle by tensoring it on the left with $[y_g(v_0)]$.
The face omitting $v_0$ uses $[y_g(v_1)]$, and the other faces use $[y_g(v_0)]$.
Closedness of the remaining cocycle leaves precisely the difference times that cocycle
on the last vertices. In the derived category this connecting
map is the boundary of factor $g$ tensored with the identity
of the remaining coefficient, by exactness of tensoring. We use
the identification of successive shifts in which each new
suspension is placed on the left. Starting on the right thus
puts the suspensions in factor order without permuting them.
This gives the sign in \eqref{abs:eq:chain}.

Now take injective resolutions of $\mathcal R$ and $L^{\otimes m}$
with a comparison over $r$.
Represent $\xi$ in the first total complex. Eliminate entries of positive resolution
degree in increasing order of the semisimplicial degree $p$. The first remaining such
entry is vertically closed, hence becomes a vertical boundary on a finite cover of
$V_p$. Replace $V_p$ by the disjoint union of that cover. In higher degrees $j$,
successively use
\[
            V_j^{\rm old}\times_{M_j^{\rm old}}M_j^{\rm new},
\]
where $M_j$ is the relative matching space. Subtract the total differential of the
chosen primitive with sign $(-1)^p$. Its only other contribution lies in the next
column. At the end the remaining vertically closed entry belongs to $\mathcal R(V_m)$
and gives $\psi$. The difference between the right side of \eqref{abs:eq:chain} and
$r\psi$ has a total primitive. Since this difference has resolution degree zero, the
same elimination applies to the primitive, giving $\theta$.

Finally refine in degrees $m-1$ and $m$ to obtain the stated presentations. The identity
$L=J_p$ and the tensor presentation give terms of the form
\begin{equation}\label{abs:eq:term}
       a\bigotimes_{g=1}^m([z_g]-[z'_g]),\qquad
                 pz_g=pz'_g,\quad a\in\Q.
\end{equation}
The maps are continuous on each piece. Passing to a finite disjoint union makes the
pieces clopen, with fixed lists and rational coefficients. Refine again for the finitely
many generator images under $r$, retaining the earlier presentations by pullback.
\end{proof}

\subsection{Projection at a point}

At a point $s\in X$ put $\mathbf x=x(s)$. Project $L^{\otimes m}(*)$ onto the summand
indexed by $\mathbf x$ and evaluate in the $m$ factors on the bits numbered $\mathbf
i=(i_1,\ldots,i_m)\in[N]^m$. Denote the scalar operation by $P_{\mathbf x,\mathbf i}$
and the whole array by $P_{\mathbf x}$. The term \eqref{abs:eq:term} contributes only if
its \emph{base tuple} $(pz_g)_g$ equals $\mathbf x$. It then gives $a$ times a product
of bit differences. In particular the entry vanishes whenever any of the tested base
coordinates is finite.

For each of the presentations the resulting tensor has the form
\begin{equation}\label{abs:eq:bound}
  V(\mathbf i)=\sum_{\nu=1}^{s'}a_\nu\prod_{g=1}^m b_{\nu g}(i_g),
 \quad s'\le M,\qquad \sum_\nu|a_\nu|\le M,\qquad |b_{\nu g}|\le1 .
\end{equation}
Its entries lie in a fixed finite subset of $\Q$. These bounds hold uniformly for the
image under $r$ of \emph{every} generator. Indeed the universal generator is
parametrized by $D$ or $D\times_B D$. A finite cover of that compact space suffices to
present its image, every point lifts to the cover, and projection only discards terms.
We may increase $M$ finitely many times below. It is independent of the block length
$N$.

\section{A finite diagram of bit assignments}\label{abs:sec:hist}

Fix a block of length $N$. To vary the finite coordinates while retaining all their parities, use words
\[
            h\in(\{0,1\}^m)^N,\qquad h(g,i)\in\{0,1\}.
\]
Call such a word a history. A prefix of length $k$ specifies the parities of the first
$k$ positions in each group. Choose finite coordinates of these parities there and put
$\infty$ in the remaining positions of the block. Applying $b$ gives a point of $X$. We
shall need many distinct choices of lifts over this same point, one for each
continuation of the prefix.

At this point a diagram consists of a simplex of $V$ for each ordered tuple of histories
extending the prefix, through dimension $m+1$. Repetitions are allowed, and deletion of
an entry must give the assigned face. At the vertex for $h$ the lifts $y_g$ must have
bits $h(g,i)$ on the block. We use one diagram per prefix. For a fixed tuple having that
prefix, call $k$ the \emph{cut} and use a superscript $k$ for values in its diagram.

Count the distinct base tuples in the presentation of $\theta$ on a chosen
$(m-1)$-simplex, including $\mathbf x$ in the count. Denote this number by $c_\theta$.
On an $m$-simplex define $c_\psi$ by counting together the base tuples in the images
under $r$ of all terms of $\psi$, again including $\mathbf x$. For $J_q$ these are
presentations of the images of the actual differences. Both counts are bounded
independently of $N$.

\begin{lemma}[Collisions of base tuples]\label{abs:lem:hist}
The diagrams can be chosen so that, for $\chi=\theta,\psi$, a tuple agreeing through
position $l$ satisfies
\[
                    c_\chi^k\le c_\chi^l \qquad(0\le k\le l).
\]
If equality holds, the tensor at cut $k$ vanishes on every entry having some index $\le
l$. For $\theta$ this means $P_{\mathbf x}\theta$, and for $\psi$ it holds for the
projected image of each generator term separately.
\end{lemma}

\begin{proof}
Construct a subtree at a prefix of length $k$ by descending induction on $k$, allowing
any fixed finite values with the specified prefix parities. At $k=N$ surjectivity
supplies a vertex. Its bits are forced, and the matching surjections fill all the
repeated tuples.

For a child with next letter $a\in\{0,1\}^m$, apply the inductive construction with next
coordinates $2r+a_g$. As $r\to\infty$, the base converges to that of the parent. There
are only finitely many tuples in the child diagram. Pass to a subsequence on which all
its simplices converge. We may also fix the clopen presentation pieces, the partitions
by equality of all the relevant base tuples (including $\mathbf x$), and the finitely
many bit values in the presentations. Use the limit for the parent's subdiagram on this
child. Retain a sufficiently late actual child with its descendants for their own cuts.

Equal base tuples stay equal at the limit. Thus their count can only decrease in passing
to the parent. If the count stays fixed, the partition stays fixed, including the block
containing $\mathbf x$. Exactly the same terms contribute to the projection and their
bit values agree by continuity. This argument compares the projections without assuming
that projection to a moving summand is continuous.

Take these limits for each child. The resulting subdiagrams have a common base and
satisfy the face and bit requirements. Fill the mixed tuples in order of dimension using
the matching surjections. This completes the induction. Equality of the counts at two
cuts implies equality at every intermediate cut. Hence the specified projections agree
with those at cut $l$, where all tested positions through $l$ are finite.
\end{proof}

Fix a cut $k$ and a common prefix. Denote the projected cochain $P_{\mathbf x}\theta$ by
$T$. Let $\Psi$ be the formal cochain of values of $\psi$ in the free vector space
$\Q[D](*)$, using $J_q(*)\subseteq\Q[D](*)$ in the kernel case. For free coefficients
put $V_d=P_{\mathbf x}r([d])$. In the kernel case choose a reference point $d_b$ in each
nonempty fiber of $q$ and put
\[
                V_d=P_{\mathbf x}r([d]-[d_{q(d)}]).
\]
The references are chosen once, with no continuity requirement. Their contributions
cancel on each generator pair. All $V_d$ satisfy \eqref{abs:eq:bound}.

For any assignment $F=(F_d)_{d\in D}$ in a vector space let $F\Psi$ mean evaluation by
the linear extension of $[d]\mapsto F_d$. On the tuples of the diagram,
\eqref{abs:eq:chain} gives
\begin{align}
 (\delta T)_{\mathbf i}+(V\Psi)_{\mathbf i}
     &=\prod_{g=1}^m\big(h_g(g,i_g)-h_{g-1}(g,i_g)\big),
                   \label{abs:eq:hist}\\
             \delta\Psi&=0. \label{abs:eq:psi}
\end{align}
Here $h_a$ is the history at vertex $a$. Equation~\eqref{abs:eq:psi} holds before
evaluation in any tensor space. Consequently one can change the assignment $V_d\mapsto
F_d$ nonlinearly and still have $\delta(F\Psi)=0$, provided that the same assignment is
used on all faces.

\section{An alternating average of the bit differences}\label{abs:sec:ramsey}

We seek a linear functional on \eqref{abs:eq:hist} which has a fixed nonzero value on
the right and arbitrarily small values on the left. Choose positions in the order
\begin{equation}\label{abs:eq:positions}
        k<l<t_1<j_1<t_2<j_2<\cdots<t_m<j_m .
\end{equation}
In one argument with $m\ge2$ we will also need $k'<l'$ between $j_1$ and $t_2$.

Sample the histories $h_0,\ldots,h_m$ jointly. Before $t_1$ they all agree. Starting at
$t_a$, separate $h_{a-1}$ from the remaining group. At each position, in each of the $m$
coordinates, give each current group of histories a fair bit. Use independent bits for
distinct groups of histories, coordinates and positions. Thus separated histories can
still agree by chance. Evaluate the cochains at cut $k$ unless another cut is specified.

For $\rho\in\Sigma_m$ put $i_g=j_{\rho(g)}$ and let
\[
              Z_\rho=\prod_{g=1}^m (2h_m(g,i_g)-1).
\]
For any tensor-valued observable $U$ define
\[
       \mathcal A_N(U)=\sum_{\rho\in\Sigma_m}\sgn(\rho)\,
                       \mathbb E[Z_\rho U(\mathbf i)] .
\]
The value of this functional on the product in \eqref{abs:eq:hist} is
\begin{equation}\label{abs:eq:target}
                            2^{-m}.
\end{equation}
Indeed the $g$-th difference vanishes before $t_g$. At $j_g$ its positive bit is shared
with $h_m$ and its negative bit is independent, giving expectation $1/2$ against the
sign. At any later probe both bits are independent of the sign. Independence between
coordinates leaves only the identity permutation.

\subsection{The estimate for adjacent probes}

On a face omitting an interior history, one separation time disappears. We call $j_a$
the $a$-th probe. We shall exchange the probes on either side of the missing separation
time. The estimate for doing so uses only the bound \eqref{abs:eq:bound}.

\begin{lemma}\label{abs:lem:hilbert}
Let $R\ge2$. Let a real $R\times R$ matrix be an average of sums of $a\,uv^{\mathsf t}$,
with $\|u\|_\infty,\|v\|_\infty\le1$ and $\sum|a|\le M$ in each sum. If the strict upper
and lower triangles differ entrywise from $b$ and $b'$ respectively by at most
$\epsilon$, then
\[
               |b-b'|\le 2\epsilon+
                  \frac{\pi MR}{R\sum_{a=1}^{R-1}1/a-R+1}.
\]
\end{lemma}
\begin{proof}
Pair the matrix with $H_{ij}=1/(j-i)$ for $i\ne j$, $H_{ii}=0$. Its $\ell^2$ operator
norm is at most $\pi$. Indeed integration by parts gives the entries of $H$, up to
overall sign, by compressing multiplication by $\mathrm i(\pi-t)$ on $L^2(0,2\pi)$ to
$R$ successive Fourier modes. Each rank-one term contributes at most $\pi R|a|$. The
total upper triangular weight is $\sum_{a=1}^{R-1}(R-a)/a$ and the lower weight is its
negative. Dividing by the upper weight gives the bound.
\end{proof}

\subsection{One choice of positions for all comparisons}

Fix $\epsilon>0$ and $R$. For each block fix the diagrams,
presentations, reference points and the order of column selection
in Lemma~\ref{abs:lem:interpolate} before sampling. All expectations used below involve a bounded number of
ordered positions. For each one record just the positions determining its marginal
sampling law and its observable. In particular, when a separation time disappears we
define the expectation directly for the smaller list, even on subsets with no room to
reinsert that time. The coloring for a marginal uses only its retained positions. For a
given length, color an ordered subset by the vector of all such expectations rounded to
within $\epsilon$. Include all permutations, all choices of the distinguished coordinate
in the second cone argument below, and all comparisons of counts. The bounds and the
number of entries depend on $m$ and the presentations alone. Thus for fixed $\epsilon$
the number of colors is independent of $N$. Applying the finite Ramsey theorem
successively to the finitely many lengths we obtain, for $N$ sufficiently large, a
simultaneously homogeneous subset of size at least $R+4m+10$.

Use positions in this subset. Three comparisons suffice.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Consider a bounded integer statistic nondecreasing in a cut or threshold $v$. If
two choices of $v$ lie in one gap of the other retained positions, and the underlying
sample can be kept fixed, the probability of strict increase is at most $2\epsilon$.
Indeed the two expectations round to the same value, and the increase is at least one on
that event. For a diagram count the common sample is the tuple of histories, evaluated
at its two cuts.

\item On a face omitting $h_a$ with $1\le a<m$, the marginal law loses the split at
$t_{a+1}$. Suppose no retained parameter separates $j_a$ and $j_{a+1}$, and the
observable depends on these probes only by tensor evaluation and the signs. For a tensor
satisfying \eqref{abs:eq:bound}, the expectations for $\rho$ and $(a\ \,a+1)\rho$ then
differ by at most
\begin{equation}\label{abs:eq:swap}
             4\epsilon+\frac{\pi MR}{R\sum_{b=1}^{R-1}1/b-R+1}.
\end{equation}
Indeed place the reduced list anew in the homogeneous set, leaving $R$ candidates for
the two adjacent probes. Keep all other positions fixed. Independently vary the probes
in coordinates $\rho^{-1}(a)$ and $\rho^{-1}(a+1)$ among the candidates. Their
expectations form a square matrix. The law is fixed even on the diagonal, where both
probes use the same position. For each sample the varying signs are row and column
factors of absolute value one. With the remaining coordinates fixed,
\eqref{abs:eq:bound} therefore gives the hypotheses of Lemma~\ref{abs:lem:hilbert}. The
two triangles lie within $\epsilon$ of the two rounded values. Passing back to the
original placement costs at most $2\epsilon$ more.

\item On the face omitting $h_m$, the factor of $Z_\rho$ at $j_m$ has mean zero and is
independent of the surviving histories and the other signs. Thus the expectation
vanishes if no other datum uses that bit.
\end{enumerate}
In (ii) the permutations have opposite signs. We call a contribution \emph{negligible}
if its absolute value is at most a constant times
\[
                \epsilon+\frac{R}{R\sum_{b=1}^{R-1}1/b-R+1},
\]
with constant depending only on $m$ and the finite presentations. This quantity tends to
zero as $\epsilon\to0$ and $R\to\infty$, with $N$ chosen afterwards. In particular a
uniformly bounded observable supported on an exceptional event in (i) has negligible
expectation.

\begin{lemma}\label{abs:lem:theta}
The contribution $\mathcal A_N(\delta T)$ is negligible.
\end{lemma}
\begin{proof}
The last face gives zero by (iii). The interior faces cancel up to the error in (ii). On
the first face the histories $h_1,\ldots,h_m$ have separation times $t_2,\ldots,t_m$ and
agree through $j_1$. For their counts the two cuts $k$ and $j_1$ lie in the same gap.
Thus $c_\theta^k=c_\theta^{j_1}$ except on an event of probability at most $2\epsilon$.
On equality Lemma~\ref{abs:lem:hist} gives zero, since every permutation uses $j_1$. For
$m=1$ the single remaining history is uniform and has no separation times, so the
comparison still applies.
\end{proof}

\section{Eliminating the coefficient cocycle}\label{abs:sec:cones}

It remains to show that $\mathcal A_N(V\Psi)$ is negligible. For a tensor $W$ of positive order define
\[
 \lambda(W)=\min\{\min_g i_g\mid W(\mathbf i)\ne0\},\qquad
                   \lambda(0)=\infty .
\]
Take an auxiliary history $q_0$ agreeing with the common prefix through $k$ and having
independent fair bits thereafter. Apply \eqref{abs:eq:psi} to $(q_0,h_0,\ldots,h_m)$ in
the diagram at cut $k$. For any assignment $F$ we obtain
\begin{equation}\label{abs:eq:cone}
 F\Psi(h_0,\ldots,h_m)=
 \sum_{a=0}^m(-1)^a F\Psi(q_0,h_0,\ldots,\widehat h_a,\ldots,h_m).
\end{equation}
This cone identity holds sample by sample. The freedom to choose $F$ after fixing the
cut and probe parameters will allow us to discard terms with small $\lambda$.

\subsection{Free coefficients}

For $\mathcal R=\Q[D]$ set $F_d=V_d\one_{\lambda(V_d)>l}$. The original tuple agrees
through $l$, and the cuts $k,l$ both precede $t_1$. By comparison (i) in
Section~\ref{abs:sec:ramsey}, $c_\psi^k=c_\psi^l$ outside an event of probability at
most $2\epsilon$. Whenever equality holds, Lemma~\ref{abs:lem:hist} gives
$\lambda(V_d)>l$ for every occurrence in $\Psi$. Thus replacing $V$ by $F$ on the left
of \eqref{abs:eq:cone} costs a negligible error.

On the right, the last face gives zero. On each interior face $t_{a+1}$ disappears from
the law, and the only extra parameters $k,l$ precede all the probes. The tensor bounds
survive the replacement, so \eqref{abs:eq:swap} applies. It remains to treat
$(q_0,h_1,\ldots,h_m)$. Its law depends on $k,t_2,\ldots,t_m$. A contributing generator
must satisfy
\[
                         l<\lambda(V_d)\le j_1.
\]
Count occurrences in the presentation on this face for which $\lambda(V_d)\le v$. This
statistic is bounded and nondecreasing in $v$. Its list of parameters retains $k$ to
determine the base of $V_d$, but loses $t_1$. Hence $l$ and $j_1$ lie in one gap, and
the expected number in the displayed interval is at most $2\epsilon$. The rational
coefficients are bounded, so this face too is negligible. Together with
Lemma~\ref{abs:lem:theta} this contradicts \eqref{abs:eq:target} for sufficiently
accurate comparisons.

\subsection{Interpolation for a pair of generators}

For $\mathcal R=J_q$ we know only that $V_d-V_{d'}$ vanishes on the early coordinates of
each presented pair. Discarding individual generators could destroy this cancellation.
We first subtract a tensor determined by the early entries, so that the subtraction is
the same on both sides of such a pair.

\Needspace{16\baselineskip}
\begin{lemma}\label{abs:lem:interpolate}
Let $V$ have order $m\ge2$ and satisfy the bounds and finite range condition of
\eqref{abs:eq:bound}. There are tensors $R_l(V)$ and bounded integers $D_l(V)$
nondecreasing in $l$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The entries with at least one index $\le l$ determine $V-R_l(V)$.
\item The tensors $R_l(V)$ satisfy the same type of bounds uniformly in $l,N$.
\item If $l'\ge l$ and $D_l(V)=D_{l'}(V)$, then $R_l(V)$ vanishes at every entry with
indices $\le l'$ in at least two distinct slots.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $E_i(l)\subseteq\Q^N$ be spanned by the columns obtained by varying slot $i$ while
fixing all other slots with at least one of their indices $\le l$. These columns lie in
the span of the $i$-th factors of \eqref{abs:eq:bound}. With $\pi_l$ restriction to
$[l]$, put
\[
        D_l(V)=\sum_{i=1}^m\big(\dim E_i(l)+\dim\pi_l E_i(l)\big).
\]
Both dimensions are nondecreasing and at most $M$.

Form a matrix $U_i$ of actual columns whose restrictions give a basis of $\pi_lE_i(l)$.
Select rows $I_i\subseteq[l]$ such that $U_i[I_i]$ is invertible. In both selections use
the first admissible list in a fixed lexicographic order. Define
\[
 P_i v=U_i\big(U_i[I_i]\big)^{-1}v[I_i],\qquad
 R_l(V)=\left(\bigotimes_{i=1}^m(1-P_i)\right)V,
\]
using $P_i=0$ at rank zero. The early entries determine the entire selected columns, and
every summand in the expansion of $V-R_l(V)$ uses a row in $[l]$ in at least one slot.
This proves (a).

The square matrices inverted above range over a finite set, since their orders are
bounded and their entries come from a fixed finite set. Hence the norms of the $P_i$ on
$\ell^\infty$ are uniformly bounded. Applying $1-P_i$ to each factor in
\eqref{abs:eq:bound} and rescaling proves (b). The new entries again have finite range
by expansion in a bounded number of entries with coefficients from finite sets.

Under the hypothesis of (c), $E_i(l)=E_i(l')$, and restriction to $[l]$ and to $[l']$
has the same kernel on this space. By interpolation $P_i v$ agrees with $v$ on $[l]$ for
all $v\in E_i(l')$, hence also on $[l']$. At an entry in (c) choose one low slot $i$ and
first expand the operators on all other slots. A second low slot remains low in each
term, since replacement indices belong to $[l]$. The resulting column in slot $i$
belongs to $E_i(l')$. Applying $1-P_i$ gives zero at the desired entry.
\end{proof}

\subsection{The second cone}

Use the ordering
\[
        k<l<t_1<j_1<k'<l'<t_2<j_2<\cdots<t_m<j_m .
\]
On the original tuple replace $V_d$ by $R_l(V_d)$. Except when $c_\psi^k<c_\psi^l$, the
tensors of each presented pair agree on all entries with some index $\le l$. Part (a) of
Lemma~\ref{abs:lem:interpolate} therefore preserves their difference. The exceptional
event again gives a negligible error.

Apply \eqref{abs:eq:cone} with the new assignment. The last face vanishes and the
interior faces cancel to within \eqref{abs:eq:swap}. In these comparisons $k',l'$ are
absent since neither the law nor the observable has yet used them. We are left with the
face $(q_0,h_1,\ldots,h_m)$.

For a fixed permutation let $g=\rho^{-1}(1)$. Set slot $g$ of $R_l(V_d)$ equal to $j_1$
and denote the resulting $(m-1)$-tensor by $W_d$. Before evaluating the remaining
probes, replace $W_d$ by
\[
                        F_d=W_d\one_{\lambda(W_d)>l'} .
\]
To estimate the cost, sum $D_v(V_d)$ over the generator occurrences of this face,
including both members of each pair. The sampling law uses $k,t_2,\ldots,t_m$. For this
sum the only other position is $v$, so comparison (i) applies with $v=l,l'$. If the sum
stays fixed, each summand stays fixed. Since $j_1<l'$, part (c) of the lemma gives
$W_d=0$ at all entries with another index $\le l'$. Thus the replacement costs a
negligible error.

Choose $q_1$ agreeing through $k'$ with $h_1,\ldots,h_m$ and independent thereafter,
using fresh bits independent also of the auxiliary choices for $q_0$. The cocycle
equation on $(q_0,q_1,h_1,\ldots,h_m)$, still at cut $k$, gives
\begin{align}
 F\Psi(q_0,h_1,\ldots,h_m)
  ={}&F\Psi(q_1,h_1,\ldots,h_m) \notag\\
    &+\sum_{a=1}^m(-1)^{a+1}
        F\Psi(q_0,q_1,h_1,\ldots,\widehat h_a,\ldots,h_m).
                    \label{abs:eq:cone2}
\end{align}
The following list records which positions are retained when
comparing counts. Write $T_b=(t_b,\ldots,t_m)$, empty for $b>m$.
In each row the two choices in the last column occupy the same
gap in the middle column. The first three rows include the
earlier comparisons for $\theta$ and the free case. The last
three concern the kernel case, with $g$ fixed when it occurs.
\[
\begin{array}{lll}
\toprule
\text{Statistic} & \text{Fixed positions} & \text{Alternatives for }v\\
\midrule
 c_\theta^v(h_1,\ldots,h_m) & T_2 & k,j_1\\
 c_\psi^v(h_0,\ldots,h_m) & T_1 & k,l\\
 \#\{\lambda(V_d)\le v\}\text{ on }(q_0,h_1,\ldots,h_m)
      & k,T_2 & l,j_1\\
 \sum D_v(V_d)\text{ on }(q_0,h_1,\ldots,h_m) & k,T_2 & l,l'\\
 c_\psi^v(q_1,h_1,\ldots,h_m) & k',T_2 & k,j_1\\
 \#\{\lambda(W_d)\le v\}\text{ on }(q_0,q_1,h_2,\ldots,h_m)
      & k,l,j_1,k',T_3 & l',j_2\\
\bottomrule
\end{array}
\]
Rows two and four control the two replacements in the kernel
case. The last two control the exceptional faces of
\eqref{abs:eq:cone2}.

On the first line on the right, the tuple separates just after $k'$ and then at
$t_2,\ldots,t_m$. For the count $c_\psi$ the positions $k,j_1$ enter only as alternative
cuts, both before this first separation. Except on an event of probability at most
$2\epsilon$, Lemma~\ref{abs:lem:hist} gives equality of the tensors of each pair at all
entries having some index $\le j_1$. Their corrections in part (a) agree since $l<j_1$,
and the entire slices $W_d,W_{d'}$ therefore agree. The pair still cancels after
filtering.

For $2\le a<m$ the split at $t_{a+1}$ disappears. Exchanging $j_a,j_{a+1}$ preserves
$g$, and the assignment $F_d$ is independent of the remaining probes. The sign at $j_1$
is fixed in the matrix comparison, so \eqref{abs:eq:swap} applies. For $a=m$,
independence at $j_m$ again gives zero.

For $a=1$ the tuple $(q_0,q_1,h_2,\ldots,h_m)$ has a law determined by
$k,k',t_3,\ldots,t_m$. A contributing generator must satisfy
\[
                         l'<\lambda(W_d)\le j_2 .
\]
The number of occurrences with $\lambda(W_d)\le v$ uses $k,l,j_1,k'$ and the surviving
separation times. Thus $l'$ and $j_2$ lie in the same gap for $v$, and the previous
count argument applies. When $m=2$ there are no later separation times.

Every term on the left of \eqref{abs:eq:hist} now has negligible alternating average.
The number of estimates and their constants are fixed before the choice of block. Choose
$\epsilon$ small and $R$ large enough that their sum is less than $2^{-m}$, then take
$N$ large enough for simultaneous homogeneity. This contradicts \eqref{abs:eq:target}
and proves both nonlifting assertions on any base with arbitrarily long independent
blocks.

\section{Simultaneous lifting on proper sets of coordinates}\label{abs:sec:proper}

To treat the last change of base in Theorem~\ref{abs:thm:main}, it suffices to split the
map to $C$ obtained by adding two separately covered variables. We give a more general
splitting argument. It will apply unchanged to the section problem for the hypercover.

Let $\Lambda=\{1,\ldots,r\}$ for $r\ge2$, or $\Lambda=I$. For $w\in C^\Lambda$ define $\sigma(w)\in C$ by
\[
 \sigma(w)_j=
 \begin{cases}
 \displaystyle\sum_{i=1}^r w_i(j)\pmod2 & \Lambda=\{1,\ldots,r\},\\[3pt]
 \displaystyle\sum_{i=1}^j w_i(j)\pmod2 & \Lambda=I .
 \end{cases}
\]
In the second case each bit still uses only finitely many coordinates.

Make a countable well-ordered sequence of choices. At stage $\alpha$ one may use the
coordinates in a proper subset $\Lambda_\alpha\subsetneq\Lambda$ and the choices at a
set $P_\alpha$ of earlier stages. Require
\[
 \beta\in P_\alpha\quad\Longrightarrow\quad
        P_\beta\subseteq P_\alpha,\qquad
        \Lambda_\beta\subseteq\Lambda_\alpha .
\]
Thus the information needed for any earlier choice being used is available at the
current stage. Let $D_\alpha$ be the space of records
\[
  \big(w|_{\Lambda_\alpha},(t_\beta)_{\beta\in P_\alpha}\big)
       \in C^{\Lambda_\alpha}\times\prod_{\beta\in P_\alpha}T_\beta
\]
in which each $t_\beta$ projects to its required record. Specify any surjection
$T_\alpha\epi D_\alpha$ in $\St$ and choose $t_\alpha$ over the current record. These
compatibility equations are closed. In particular the space $W\subseteq
C^\Lambda\times\prod_\alpha T_\alpha$ of complete records and all the $D_\alpha$ belong
to $\St$. Let $p_W:W\to C^\Lambda$ forget the choices.

\begin{theorem}\label{abs:thm:proper}
For every such system, $\sigma p_W:W\to C$ has a continuous right inverse.
\end{theorem}

\begin{proof}
We first make the choices on dense $G_\delta$ sets. Suppose $D$ is a dense $G_\delta$ in
a compact metrizable Stone space $K$, $f:D\to B$ is continuous and $T\epi B$ is a
surjection in $\St$. Take nested finite clopen partitions of $T$ of mesh tending to
zero. The inverse image under $f$ of the projection of each cell is relatively closed in
$D$. Delete the relative boundaries of these countably many sets. What remains is a
dense $G_\delta$ in $K$ by the Baire theorem. On this set select recursively the first
possible cell refining the previous cell. The cell choices are locally constant, and
their nested intersection gives a continuous lift of $f$.

Inductively make the choice at $\alpha$ as a continuous function on a dense $G_\delta$
set $U_\alpha\subset C^{\Lambda_\alpha}$. First intersect the inverse images of
$U_\beta$ for $\beta\in P_\alpha$. They are dense $G_\delta$ sets because coordinate
projections are open surjections. The earlier functions give a continuous map from this
intersection to $D_\alpha$. Apply the preceding construction to $T_\alpha\epi D_\alpha$.
Countability allows the very same procedure at limit stages.

Now fix $z\in C$. The freedom to solve $\sigma(w)=z$ for $w_1$ gives a homeomorphism
\[
          C^\Lambda\simeq C\times F,\qquad
           w\longmapsto\big(\sigma(w),w|_{\Lambda\setminus\{1\}}\big),
       \qquad F=C^{\Lambda\setminus\{1\}} .
\]
For each proper $D\subsetneq\Lambda$, projection of the fiber $\sigma^{-1}(z)$ to $C^D$
is open. In fact choose $i_0\notin D$. Its bits can solve every equation in the finite
case and all equations for $j\ge i_0$ in the countable case. A basic cylinder in the
fiber fixes only finitely many further bits. The image is described by the remaining
finitely many conditions, each on finitely many bits, so it is clopen. The exceptional
early equations need not project surjectively.

Consequently each open dense condition defining a $U_\alpha$ pulls back to an open set
in $C\times F$ dense on every vertical fiber. Enumerate these sets as $O_1,O_2,\ldots$,
adding copies of the whole space if necessary. Starting with $V_0(z)=F$, choose nested
nonempty clopens $V_n(z)\subset F$ of diameter at most $2^{-n}$, locally constant in
$z$, with
\[
                       \{z\}\times V_n(z)\subseteq O_n .
\]
On each clopen piece where $V_{n-1}$ is fixed, density on the fiber and openness supply
suitable rectangles over neighborhoods of all points. Pass to a finite subcover and a
subordinate clopen partition. The unique point in $\bigcap_n V_n(z)$ depends
continuously on $z$. Together with $z$ it specifies $w$ satisfying every condition.
Applying the earlier selection functions gives the required lift into $W$.
\end{proof}

\begin{corollary}\label{abs:cor:full}
Given a morphism $F\to G$ of ordinary sheaves of spaces and a map $yC\to G$, the space
of lifts over $C$ is a retract of the space of lifts after pullback to $W$. Existence of
a lift can therefore be tested after any one of these changes of base. The same holds
for the existence of a coefficient lift or of a \v{C}ech representative of a cohomology
class.
\end{corollary}
\begin{proof}
Restrict along the right inverse. For a \v{C}ech representative pull back both the cover
and the cocycle.
\end{proof}

Identify $C$ with $S$. The augmentation of Theorem~\ref{hyp:thm:main} still has no
section after pullback along any $\sigma p_W$. One can even use all the complements
$I\setminus\{i\}$ together and make further choices on them. Allowing all coordinates in
a single step changes the conclusion already for $e$. Indeed one can then pull $Y\to S$
back along $\sigma$, and the tautological lift to $Y$ gives a generator killing the
pulled-back class.

\section{One countable test for all degrees}\label{abs:sec:conseq}

\begin{proof}[Completion of the proof of Theorem~\ref{abs:thm:main}]
The identity of $S^m$ has independent blocks of every length. For the countable test
take successive disjoint intervals $I_n\subset I$ of length $n$. Write $z_{g,i}$ for the
coordinates of $Z=S^I$ and put
\begin{equation}\label{abs:eq:H}
 H=\bigcup_{n\ge1}\{z\in Z\mid z_{g,i}=0
                      \ \text{if }(g,i)\notin\{1,\ldots,n\}\times I_n\}.
\end{equation}
Each piece is a finite product of convergent sequences, hence countable and compact.
Every neighborhood of zero contains all but finitely many pieces, so the union is
compact. For $n\ge m$ the first $m$ groups in piece $n$ give an independent block of
length $n$ by setting unused coordinates to zero.

Away from zero each point has a clopen neighborhood in a single piece. In a finite
product of convergent sequences, the $k$-th derivative consists of the points with at
least $k$ infinite coordinates. Among them a point with exactly $k$ is isolated by
fixing all its finite coordinates, and a point with more can be approached by varying
just one infinite coordinate. Every neighborhood of zero in $H$ contains points of
arbitrarily high finite rank. It follows that $H^{(\omega)}=\{0\}$ and
$H^{(\omega+1)}=\varnothing$.

Finally take $\Lambda=\{1,2\}$ with the two covers on $\{1\}$ and $\{2\}$ in
Theorem~\ref{abs:thm:proper}. Addition after the separate covers has a continuous right
inverse. The last projection $Z\to S^m$ also has a section. A coefficient lift after the
composite would therefore give one over $S^m$.
\end{proof}

\begin{corollary}\label{abs:cor:pd}
The free rational sheaves on Cantor space and on $H$ have infinite projective dimension,
in the sense of nonvanishing $\Ext$ in arbitrarily high degrees. For any epimorphism
$P\epi L^{\otimes m}$ from a free sheaf on a compact test, the boundary of $e_m$ in
\[
            H^{m+1}\big(S^m,\ker(P\to L^{\otimes m})\big)
\]
is nonzero. For $m\ge2$ the same holds with $P=J_q$.
\end{corollary}
\begin{proof}
Each $S^m$ is homeomorphic to Cantor space. The first assertion follows from
nonvanishing and the second by exactness of the cohomology sequence. For example, the
tensor of differences gives a free epimorphism from $\Q[(Y\times_S Y)^m]$.
\end{proof}

\begin{corollary}\label{abs:cor:sums}
Theorem~\ref{abs:thm:main} also excludes lifts from arbitrary direct sums of the
indicated sources, including mixed sums when $m\ge2$. In particular $L^{\otimes m}$ is
no retract of such a sum.
\end{corollary}
\begin{proof}
For $\mathcal R=\bigoplus_\lambda\mathcal R_\lambda$, the cochain construction of
Lemma~\ref{abs:lem:chain} gives a single cocycle on $V_m$ before choosing presentations.
It lies in a finite subsum. Indeed the sheaf condition for finite covers of vector space
sheaves involves only finite limits, so filtered colimits are computed on each test. The
cocycle equation and \eqref{abs:eq:chain} still hold in the finite subsum with the
coefficient map restricted to it.

Finite sums of free sheaves come from finite disjoint unions. So do finite sums of the
$J_q$, by taking the disjoint union of the maps. In a mixed sum use $\Q[D]\simeq
J_{D\amalg *\to *}$ via $[d]\mapsto[d]-[*]$. The theorem now applies. A retraction would
lift $e_m$ by pushing forward along its section.
\end{proof}

\begin{remark}\label{abs:rem:linear}
For a general linear map between free sheaves the conclusion about kernels fails. Let
$p_g$ apply $p$ to the $g$-th factor of $Y^m$. Then
\[
 L^{\otimes m}=
 \ker\left(\Q[Y^m]\xrightarrow{(\Q[p_g])_g}
       \bigoplus_{g=1}^m\Q[Y^{g-1}\times S\times Y^{m-g}]\right).
\]
Imposing the first $a$ equations gives $L^{\otimes a}\otimes\Q[Y]^{\otimes(m-a)}$ by
exact tensoring. Both free sheaves are on Cantor spaces, and the identity of the kernel
supplies a coefficient lift. For $m=2$ changing the sign of the second component sends
each generator to $[p(u),v]-[u,p(v)]$ in the two disjoint summands.
\end{remark}

\section{Cup powers in the slice}\label{abs:sec:relative}

The exterior products $e_m$ have different bases. To obtain powers of one class on one
base, work on $\St/S$. For $R=\Z$ or $\Q$ let $R[Y/S]$ denote the free $R$-module sheaf
on $Y\to S$ in this slice. Put
\begin{equation}\label{abs:eq:relative}
 0\longrightarrow K_R\longrightarrow R[Y/S]
       \xrightarrow{\mathrm{aug}} R\longrightarrow0,\qquad
                 \alpha_R=\partial(1)\in H^1(S,K_R).
\end{equation}
Here cohomology is computed in the slice. The sequence splits on $Y$, so tensoring
preserves its exactness even over $\Z$. Use ordered cup products over $R$ and abbreviate
$K_\Z,\alpha_\Z$ to $K,\alpha$.

\begin{theorem}\label{abs:thm:power}
For every $m\ge1$, the class $\alpha^{\smile m}\in H^m(S,K^{\otimes m})$ has infinite
order and its rational image $\alpha_\Q^{\smile m}$ is nonzero. Both conclusions hold on
a single countable closed $H\subset S$ of Cantor--Bendixson rank $\omega+1$ for which
$Y_H\to H$ has finite fibers of unbounded size.
\end{theorem}
\begin{proof}
Use a bijection $I\times I\simeq I$ to regroup the coordinates of $S$, identifying it
with $Z=S^I$. Transport $H$ from \eqref{abs:eq:H} by this identification. Regrouping
preserves the individual parity conditions. In particular, each $h\in H$ has a finite
number $k$ of infinite coordinates and $|Y_h|=2^k$, with $k$ unbounded.

For $f:X\to S$ write $x_g:X\to S$ for the $g$-th group of coordinates of $f$ and
$Y_X=X\times_S Y$. On $\St/X$ there is a diagram
\[
\begin{array}{ccccccccc}
0&\longrightarrow&f^*K_\Q&\longrightarrow&\Q[Y_X/X]
 &\longrightarrow&\Q&\longrightarrow&0\\
 &&\downarrow\scriptstyle b_g&&\downarrow&&\downarrow\\
0&\longrightarrow&L|_X&\longrightarrow&\Q[Y]|_X
 &\longrightarrow&\Q[S]|_X&\longrightarrow&0 .
\end{array}
\]
Over $t:T\to X$ a generator in the middle of the upper row has specified base $ft$. Take
the $g$-th group of both its base and its labels to obtain an absolute generator of
$\Q[Y]$ on $T$. This defines the middle vertical map. The right map sends $1$ to
$[x_gt]$, and $b_g$ is the induced map on kernels. Naturality of boundaries and cup
products gives
\[
 (b_g)_*f^*\alpha_\Q=x_g^*e,\qquad
 \left(\bigotimes_{g=1}^m b_g\right)_* f^*\alpha_\Q^{\smile m}
               =(x_1,\ldots,x_m)^*e_m .
\]
For $f:H\hookrightarrow S$ the last class is nonzero by Theorem~\ref{abs:thm:main}.
Hence the rational cup power is nonzero on $H$ and on $S$. Extension of scalars carries
\eqref{abs:eq:relative} and its ordered products to the corresponding rational ones. A
class of finite order would have zero image.
\end{proof}

\begin{theorem}\label{abs:thm:sep}
Let $\eta:C\to S$ be any homeomorphism and put $\mu(u,v)=\eta(u+v)$. For surjections
$q:T\epi C$ and $q':T'\epi C$ in $\St$ one has
\[
             \big(\mu\circ(q\times q')\big)^*\alpha_\Q^{\smile m}\ne0
                      \qquad(m\ge1),
\]
with the coefficients pulled back as well. The integral pullbacks have infinite order.
\end{theorem}
\begin{proof}
The map to $S$ has a section by Theorem~\ref{abs:thm:proper}. Restriction along it
recovers the class of Theorem~\ref{abs:thm:power}. The argument works equally for every
$\eta\sigma p_W$.
\end{proof}

\begin{corollary}\label{abs:cor:finitelevel}
For each $d\ge0$ there is a map to $y(C\times C)$ with $d$-connected fibers having no
section after any pair of separate covers and having a section after a joint cover.
There is also a map to $yH$ with $d$-connected fibers having no section over $H$ and
acquiring one over the finite-to-one cover $Y_H\to H$.
\end{corollary}
\begin{proof}
Put $m=d+2$ and pull back $\alpha_\Q^{\smile m}$ along $\mu$ or $H\hookrightarrow S$. In
the corresponding slice take the space of paths from zero to a section representing this
class as in \eqref{abs:eq:coh-identification}. A global path exists exactly when the
class vanishes. Theorems~\ref{abs:thm:power} and \ref{abs:thm:sep} give the failures of
vanishing. On pulling back $Y\epi S$, the augmentation splits, so the class dies. There
the path space is equivalent to the Eilenberg--Mac Lane object in degree $m-1$ of the
pulled-back coefficients. Thus it is $(m-2)$-connected locally and hence globally. These
objects are truncated, so the conclusions hold both in $\E_0$ and in $\E$.
\end{proof}

\section{A nonnilpotent self-extension with zero telescope}\label{abs:sec:tel}

Return to $\A$ and put $P=\Q[Z]$. Separating the first coordinate gives $Z=S\times Z$
and hence $P\simeq\Q[S]\otimes P$. This identification allows us to take one new
boundary at a time while keeping the unused coordinates. Set
\[
           A_n=L^{\otimes n}\otimes P,\qquad
           A=\bigoplus_{n\ge0} A_n .
\]
Tensor \eqref{abs:eq:e} on the left with $L^{\otimes n}$ and on the right with $P$ to get
\begin{equation}\label{abs:eq:un}
 0\longrightarrow A_{n+1}\longrightarrow
          L^{\otimes n}\otimes\Q[Y]\otimes P
       \longrightarrow A_n\longrightarrow0 .
\end{equation}
Let $u_n:A_n\to A_{n+1}[1]$ be its boundary in the derived category of $\A$. Sum the
sequences over $n$ and add the split sequence with kernel and middle term $A_0$ and
quotient zero. The kernel and quotient of the resulting sequence are both $A$, and its
boundary $u:A\to A[1]$ has just the component $u_n$ on $A_n$.

\begin{proof}[Nonvanishing in Theorem~\ref{abs:thm:self}]
Restrict $u^m$ to $A_0$, project to $A_m[m]$, and augment the remaining $P$ to $\Q$. The composite
\[
                    \Q[Z]\longrightarrow L^{\otimes m}[m]
\]
represents the pullback of $e_m$ along $Z\to S^m$, up to the sign for commuting shifts.
Indeed the $g$-th boundary acts on the first unused coordinate, tensored with the
identity on the preceding $L$ factors and the unused tail. After the tail augmentation
this is precisely the ordered exterior product. Since the projection splits, the
composite is nonzero.

For the stable iterates perform the same restriction, projection and augmentation and
precompose with the generator $\Sigma^\infty_+yZ\to H\Q[Z]$. By compatibility with
connecting maps in \eqref{abs:eq:coh-identification}, its class in $\pi_0K(L^{\otimes
m},m)(Z)$ is the same nonzero class. Finally every effective epimorphism $U\to1$ in
$\E_0$ has a section. Indeed local existence over $*$ gives a lift on a cover, and some
member of the cover has a point. Restricting along $1\to U$ recovers the extension.
\end{proof}

\subsection{Moving the telescope to a common base}

The homotopy sheaves of the telescope vanish for degree reasons. In ordinary sheaves of
spectra this observation alone leaves the vanishing of the telescope undecided. We will
lift the entire sequence to a slice where all the boundaries are simultaneously null on
a single cover.

Write $HB$ for the Eilenberg--Mac Lane spectrum of a sheaf $B$. A short exact sequence
in the heart gives a fiber sequence of these spectra. For a presheaf of rational vector
spaces $D$ write $\widehat H D$ for the presheaf $T\mapsto H(D(T))$. With $a$ denoting
ordinary sheafification in the appropriate category,
\begin{equation}\label{abs:eq:HEM}
                       a\widehat H D\simeq H(aD).
\end{equation}
Indeed levelwise space-valued sheafification preserves the loop equivalences by left
exactness, hence computes sheafification of spectra. At level $j$ the bar construction
of the $j$-fold delooping commutes with sheafification by preservation of finite
products and geometric realizations.

\begin{lemma}\label{abs:lem:shriek}
On the slice over $Z$ let
\[
 Y_i=Z\times_{S,i}Y,\qquad K_i=\ker(\Q[Y_i/Z]\to\Q),\qquad
 B_n=\bigotimes_{i=1}^n K_i,\qquad B_0=\Q .
\]
Let $\pi_!$ be left adjoint to restriction $\pi^*$ to this slice on sheaves of spectra.
Then $\pi_!HB_n\simeq HA_n$, compatibly with the boundaries $HB_n\to\Sigma HB_{n+1}$ of
the successive augmentations and those of \eqref{abs:eq:un}.
\end{lemma}
\begin{proof}
Restriction is accessible and preserves limits, so $\pi_!$ exists. For a represented
$W\to Z$ and an absolute sheaf of spectra $F$, both
\[
   \Map(H\Q[W/Z],\pi^*F)\qquad\text{and}\qquad
   \Map(H\Q[W],F)
\]
are naturally $\Map_{\mathsf{Sp}}(H\Q,F(W))$. Indeed the coproduct of copies of $H\Q$
indexed by a set is the Eilenberg--Mac Lane spectrum of its free rational vector space.
Thus by \eqref{abs:eq:HEM} the two sources are obtained by sheafifying the corresponding
representables tensored with $H\Q$, and Yoneda applies. This proves $\pi_!H\Q[W/Z]\simeq
H\Q[W]$, naturally in $W\to Z$.

Take the cube obtained by tensoring the first $n$ slice augmentations. After applying
$H$, its iterated fiber is $HB_n$ by exact tensoring. Its vertices are free on fiber
products over $Z$. The functor $\pi_!$ is exact since it preserves colimits between
stable categories. By the preceding calculation its value at the vertex indexed by
$D\subseteq\{1,\ldots,n\}$ is the Eilenberg--Mac Lane spectrum of the free sheaf on
\[
          \left(\prod_{i=1}^n W_i\right)\times Z,\qquad
           W_i=Y\ (i\in D),\qquad W_i=S\ (i\notin D),
\]
where $Z$ now denotes the unused tail. Naturality identifies the arrows with $p$ in the
corresponding coordinates. Taking fibers gives $HA_n$. Doing this for both choices $Y,S$
of the next coordinate identifies the map of iterated fibers and its fiber sequence with
the one from \eqref{abs:eq:un}, including its boundary.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{abs:thm:self}]
The single surjection $\prod_ZY_i\epi Z$ belongs to $\St$ and splits every slice
augmentation. Hence on this cover all arrows of
\[
 HB_0\longrightarrow\Sigma HB_1\longrightarrow
                \Sigma^2 HB_2\longrightarrow\cdots
\]
are null. The sequential colimit is the cofiber of the identity minus the shift on the
direct sum. Restriction to the cover preserves colimits.
Indeed base change and its right adjoint both preserve finite
limits, so their adjunction passes to spectrum objects levelwise.
On the cover the component nullhomotopies give a nullhomotopy
of the shift, since mapping out of a coproduct gives a product
of mapping spaces. The identity minus the shift is thus invertible.
Ordinary descent makes restriction conservative, so the slice
telescope vanishes. Applying $\pi_!$ and Lemma~\ref{abs:lem:shriek} proves vanishing for the
successive $u_n$ and for every tail.

For the self-extension, $\bigoplus_n HA_n\simeq HA$ by \eqref{abs:eq:HEM} applied to the
filtered colimit of the finite sums, since $\widehat H$ commutes with filtered colimits
objectwise. At stage $j$ the summand $\Sigma^j HA_n$ maps to $\Sigma^{j+1} HA_{n+1}$.
Thus the diagram splits as a coproduct indexed by the integer $n-j$. Each constituent is
a shift of a tail of the previous sequence, possibly preceded by zeros. Commuting the
sequential colimit with this coproduct gives zero.
\end{proof}

\begin{remark}
The same argument in the slice over $S$ shows that the telescope of the relative cup
maps for \eqref{abs:eq:relative} vanishes. There the one cover $Y\epi S$ already splits
the augmentation.
\end{remark}

\section{Two presentations by linear kernels}\label{abs:sec:end}

The self-extension has a countable direct sum in its definition. We can encode that sum
using a single compact space, provided that a map on generators is allowed to take
values in linear combinations.

\begin{prop}\label{abs:prop:one}
Both $A$ and the middle term defining $u$ are kernels of individual linear endomorphisms of $\Q[C]$.
\end{prop}
\begin{proof}
In both cases the summands have the form $L^{\otimes n}\otimes\Q[D_n]$. For $A$ take
$D_n=Z$. For the middle term take $D_n=Y\times Z$ and include the extra free summand
$\Q[Z]$ from the split sequence. Write $U_n=Y^n\times D_n$. As in
Remark~\ref{abs:rem:linear}, the $n$-th summand is the joint kernel on $\Q[U_n]$ of the
$n$ maps induced by replacing one $Y$ by $S$.

We need a uniform bound on the number of output terms of a single generator. Use $n+1$
copies of $U_n$, with inputs $s_0,\ldots,s_n$. Impose the rows
\[
          s_i-s_{i-1},\qquad \Q[p_i](s_{i-1})\qquad(1\le i\le n),
\]
where $p_i$ applies $p$ in slot $i$. The difference rows force all copies to agree,
while the marginal rows test distinct copies. Each generator now occurs in at most three
rows. The extra free summand uses a single copy with no rows.

Let $U$ and $V$ be the one-point compactifications of the disjoint sums of the input and
output spaces, respectively. Both are compact metrizable Stone spaces without isolated
points, hence homeomorphic to $C$. Replace each signed output $[v]$ by $[v]-[\infty_V]$
with the same sign and send $\infty_U$ to zero. This defines a map $\Q[U]\to\Q[V]$.
Indeed each of the three possible contributions, two adjacent differences and one
marginal, has a fixed sign in its slot. A missing output is represented by $\infty_V$.
Each slot is continuous at infinity since only finitely many input components can meet a
given finite set of rows. Projection to any clopen output component recovers its
original row.

Add the augmentation $\Q[U]\to\Q[*]$ to determine the coefficient at $\infty_U$. Embed
$\Q[V]\oplus\Q[*]$ into $\Q[C]$ using a clopen half of $C$ for $V$ and a point in the
other half. It remains to check that compactifying the input has introduced no further
kernel elements.

For any compact test, sections of $\Q[U]$ are detected by their values at points. In
fact pass to a finite cover on which the section is a formal sum with fixed coefficients
on each piece. For every partition of its terms into groups of coefficient sum zero,
impose equality of the arguments inside each group. These finitely many closed subspaces
cover the piece if the section is pointwise zero, and it is formally zero on each of
them. Descent proves the assertion.

A section of the kernel over a compact test has pointwise support uniformly bounded by
some $M$, again by a finite presentation. A nonzero entry at index $n$ requires $n+1$
identical nonzero copies on disjoint components. Thus $n+1>M$ excludes that entry
everywhere. Projecting to the finitely many remaining clopen components recovers the
required sections satisfying the row equations. The augmentation uniquely recovers the
correction at infinity, by point detection. Conversely any such finite list gives a
kernel element by repeating its entries and adding that correction. This identifies the
kernel with the direct sum, since filtered colimits of vector space sheaves here are
computed on compact tests.
\end{proof}

\section{A degree-two class missed by every \v{C}ech cover}\label{abs:sec:edge}

To compute a connecting image of $e$, one tries to lift the difference of two vertices
on the double overlap. The difference always lifts after covering that overlap. For a
\v{C}ech representative one needs a lift obtained by refining the vertices alone. We
shall force a rank contradiction on every such refinement.

\subsection{Labels on the edges}

In this section use a partition $I=\coprod_{a\ge1}B_a$ into infinite sets. These sets
and the labels $c_j$ below are independent of the incidence data of
Section~\ref{hyp:sec:choice}. Choose $c_j\in C$ so that for each $a$ every nonempty
clopen in $C$ contains $c_j$ for infinitely many $j\in B_a$. Let $E$ consist of tuples
\[
       (x,u,v,(\pi_a)_{a\ge1}),\qquad
              (x,u),(x,v)\in Y,\quad \pi_a\in C,
\]
with the following rule. If $j$ is the first member of $B_a$ with $u_j\ne v_j$, set
$\pi_a=c_j$. If there is no such member, $\pi_a$ is free. Each particular first
disagreement is a clopen condition on the endpoints, so the relation defining $E$ is
closed. The projection $E\to Y\times_S Y$ is surjective, giving an epimorphism
\[
 \partial:\Q[E]\epi L,\qquad [e']\longmapsto[(x,v)]-[(x,u)].
\]
Write $J=\ker\partial$. For $a,l\in I$ and clopen $D\subseteq C$ define
\begin{equation}\label{abs:eq:measure}
       M_{a,l,D}([e'])=(v_l-u_l)\one_{\pi_a\in D}[x]\in\Q[S].
\end{equation}
These maps on generators define sheaf morphisms since the scalar is locally constant.
Retain just the boundary and these measurements by putting
\[
  G=\im\left(\Q[E]\xrightarrow{(\partial,M)}
        L\oplus\prod_{a,l,D}\Q[S]\right),\qquad
  J'=\ker(G\epi L).
\]
We prove that even this quotient of the edge sheaf suffices.

\begin{theorem}\label{abs:thm:strong}
For $0\to J'\to G\to L\to0$ the image of $e$ in $H^2(S,J')$ lies outside the image of
\v{C}ech cohomology over all covers.
\end{theorem}

\begin{lemma}\label{abs:lem:cech}
For an exact sequence $0\to K\to F\to L\to0$, the boundary of $e$ in $H^2(S,K)$ has a
\v{C}ech representative on some cover if and only if there exist a surjection $R\epi S$,
a lift $v:R\to Y$ over $S$, and $b\in F(R\times_S R)$ mapping to $[v_2]-[v_1]$.
\end{lemma}
\begin{proof}
Given $b$, the bottom-row computation in the proof of
Lemma~\ref{abs:lem:chain} shows that $\delta b$ takes values
in $K$ and represents the boundary.
Conversely let $\gamma$ be a \v{C}ech representative of the boundary. Its image in
$H^2(S,F)$ vanishes. After refining the vertex cover, $\gamma$ has an $F$-valued
\v{C}ech primitive. Indeed a total primitive in the \v{C}ech double complex of an
injective resolution of $F$ has components in bidegrees $(0,1)$ and $(1,0)$. The former
is vertically closed and becomes a vertical boundary after refining the vertex cover.
Subtracting the corresponding total differential leaves a vertically closed primitive in
bidegree $(1,0)$.

Its projection to $L$ is a cocycle since $\gamma$ takes values in $K$. Its class has the
same boundary as $e$, so the difference of the classes comes from $H^1(S,F)$. Represent
this difference by a one-cocycle after a further cover and correct the primitive by it.
On a common refinement with $Y$ the projected cocycle now differs from $[v_2]-[v_1]$ by
a vertex coboundary. Both assertions about degree one follow from the same double
complex, since only a component in bidegree $(0,1)$ needs elimination and a total
primitive of degree zero is already a vertex cochain. Lift the vertex correction to $F$
after a final refinement and add its coboundary with the required sign. At each step
finite disjoint union replaces a covering family by a single surjection.
\end{proof}

\subsection{Insertion of a new disagreement}

Fix $R\epi S$ with lift $v$ as in Lemma~\ref{abs:lem:cech}. Call a pair in $R\times_S R$
admissible as in Lemma~\ref{hyp:lem:insert}. Its base has a finite set $A$ of infinite
coordinates, and the complementary coordinates lie in the dense $G_\delta$ of that
lemma. The following form of insertion will let us prescribe a label.

\begin{lemma}\label{abs:lem:insert}
In any relative neighborhood of an admissible pair, for any $a$ and nonempty clopen
$D\subset C$, one can find an admissible pair with infinite set $A\cup\{j\}$, where
$j\in B_a$ is arbitrarily late and $c_j\in D$. The old endpoint bits on $A$ are
preserved and those at $j$ are opposite.
\end{lemma}
\begin{proof}
Lemma~\ref{hyp:lem:insert} allows every sufficiently large $j$. The choice of the $c_j$
supplies infinitely many such indices in $B_a$ with $c_j\in D$.
\end{proof}

\subsection{Two bounds on the rank of a matrix}

Suppose $\beta\in G(R\times_S R)$ maps to $[v_2]-[v_1]$. On a compact cover, $\beta$ is
represented by rational sums of at most $M$ edges for a fixed finite $M$. At a pair $z$
over $x$ evaluate each measurement on $\beta$ and take the coefficient of $[x]$, denoted
by $m_{a,l,D}(z)$. For fixed $z,a,l$ these values on clopens $D$ come from a signed
measure of finite support on $C$. Indeed a presenting edge over $x$ contributes a
multiple of the point mass at its label $\pi_a$.

\begin{lemma}\label{abs:lem:stable}
There is a nonempty relatively open set of admissible pairs on which each function
$m_{a,l,D}$ is locally constant.
\end{lemma}
\begin{proof}
At an admissible pair take the union in $S$ of the supports of \emph{all} measurements
on $\beta$, and adjoin $x$. The size of this set is at most $M+1$ since one presentation
works simultaneously. Choose an admissible pair of maximal size and disjoint clopen
neighborhoods of all these points. At every point other than $x$ choose one measurement
detecting it. Its coefficient sum on the corresponding clopen remains nonzero near the
pair. In fact summation on a clopen induces a morphism $\Q[S]\to\Q$, and sections of the
constant rational sheaf are locally constant. Shrink the neighborhood also to keep the
moving $x$ in its original clopen.

On admissible pairs in this neighborhood, maximality leaves exactly one point in each
clopen and none outside. The only point in the clopen of $x$ must be $x$ itself. Each
desired coefficient therefore equals a clopen sum, proving the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{abs:thm:strong}]
Choose an admissible pair in this open set, with infinite set $A$. Take $m>M$ distinct
$a_1,\ldots,a_m$ such that all $B_{a_i}$ miss $A$. Insert one disagreement $l_i$ in each
$B_{a_i}$ successively.

Before the $i$-th insertion consider the finitely many signed measures
\[
                   D\longmapsto m_{a_i,l_b,D}\qquad (b<i)
\]
at the current pair. Choose a nonempty clopen $D_i$ disjoint from their combined finite
support. Shrink the neighborhood so these zero values at $D_i$ persist by
Lemma~\ref{abs:lem:stable}, keeping all earlier conditions. Lemma~\ref{abs:lem:insert}
now gives $l_i\in B_{a_i}$ with $c_{l_i}\in D_i$ and opposite endpoint bits there.

At the final pair form the matrix
\[
                         H_{ib}=m_{a_i,l_b,D_i}.
\]
All entries with $b<i$ vanish. In $B_{a_i}$ the only infinite coordinate of $x$ is
$l_i$, so every edge over $x$ changing that bit has $\pi_{a_i}=c_{l_i}\in D_i$. Hence
$H_{ii}$ is the full difference at that bit, by projecting the prescribed boundary of
$\beta$ to the summand over $x$. It is $1$ or $-1$, giving $\rk H=m$.

Take one presentation at this final pair and discard terms based elsewhere. Each
remaining edge contributes a matrix of rank at most one, with row factor
$\one_{\pi_{a_i}\in D_i}$ and column factor $v_{l_b}-u_{l_b}$ times its coefficient.
Thus $\rk H\le M$, a contradiction. Lemma~\ref{abs:lem:cech} proves the theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{abs:thm:noncech}]
The quotient $\Q[E]\epi G$ over $L$ induces $J\to J'$ taking one connecting image of $e$
to the other. A \v{C}ech representative would map to a representative on the same cover,
contradicting Theorem~\ref{abs:thm:strong}. By Corollary~\ref{abs:cor:full} both
failures persist after all the indicated changes of base on proper sets of coordinates,
upon identifying $C$ with $S$.
\end{proof}

\section{Finite procedures for resolutions}\label{abs:sec:vertical}

The degree-two obstruction concerns just the first double overlap. We now place it in
the sequence of overlaps used in Part~\ref{part:main}. The edge labels in
Section~\ref{abs:sec:edge} came from a partition of $I$. We return to the overlapping
incidence sets of the hypercover only in the last subsection.

Consider an exact augmented complex in $\A$
\begin{equation}\label{abs:eq:resolution}
       \cdots\longrightarrow F_2\longrightarrow F_1
        \longrightarrow F_0\longrightarrow\Q[S]\longrightarrow0.
\end{equation}
For $x:T\to S$ let $P(x)$ be the fiber of the objectwise Dold--Kan space of
$F_{\ge0}(T)$ over $[x]\in\Q[S](T)$ under the augmentation. This defines a presheaf on
$\St/S$. Exactness implies local nonemptiness and vanishing of all its positive homotopy
sheaves, with locally unique components. Write $a$ for ordinary space-valued
sheafification.

\begin{prop}\label{abs:prop:vertical}
If $aP(S)$ has a point, the following procedure admits a finite termination. Start with
$X_0=S$ and $d_0=[\id_S]$. At stage $n$ choose a surjection $R_n\epi X_n$ and $b_n\in
F_n(R_n)$ with boundary the pullback of $d_n$. Set
\[
          X_{n+1}=R_n\times_{X_n}R_n,\qquad
          d_{n+1}=\pr_2^*b_n-\pr_1^*b_n.
\]
Termination at $n$ means that the identity cover of $X_n$ can be used at that stage.
\end{prop}
\begin{proof}
The chain sheaves send finite disjoint unions to products, and the distinguished
generator restricts to the distinguished generators on the pieces. Thus $P$ has the same
property. Apply Lemma~\ref{hyp:lem:ordinal}. After choosing a local vertex $b_n$, the
path between its two restrictions on the double overlap has a representative at a
strictly smaller ordinal whenever a further descent step is needed. By
Lemma~\ref{hyp:lem:paths} its path space is the Dold--Kan fiber for the shifted tail
over the difference $\pr_2^*b_n-\pr_1^*b_n$. Both endpoints lie over the same element of
the discrete augmentation target, so the path can be computed in the whole Dold--Kan
space. Thus the next vertex gives exactly the displayed condition, with the order of
endpoints fixing the sign. These path presheaves also take finite disjoint unions to
products. Strict ordinal descent must end, giving a vertex over the last base itself.
\end{proof}

For $F_0=\Q[Y]$ and $F_1=G$, continue by any resolution of $J'$. Termination at zero
would split \eqref{abs:eq:e}. Termination at one would give the section excluded by
Lemma~\ref{abs:lem:cech} and Theorem~\ref{abs:thm:strong}. Indeed refine $R_0$ to choose
a vertex $v$ over $S$ and a lift to $G$ of $b_0-[v]$. Subtracting the difference of
those lifts from the last filling gives the prohibited lift of $[v_2]-[v_1]$.

\subsection{Prescribed choices before the final step}

Set $F_{-1}=K_{-1}=\Q[S]$ and $K_i=\ker(F_i\to F_{i-1})$ for $i\ge0$. We can prescribe a
standard choice of local lift at each stage. Start with $M_0=S$. Choose a surjection
$D_i\epi M_i$ in $\St$ and $f_i\in F_i(D_i)$, and put $M_{i+1}=D_i\times_{M_i}D_i$.
Require the boundary of $f_0$ to be the distinguished generator and that of $f_{i+1}$ to
be the pullback of $\pr_2^*f_i-\pr_1^*f_i$ on $M_{i+1}$. These choices exist by the
epimorphisms $F_i\epi K_{i-1}$. In the edge example take $D_0=Y$, $D_1=E$ and the
individual generators or their images.

\begin{prop}\label{abs:prop:normal}
If termination at $n$ is possible, it is possible with each $b_i$ for $i<n$ pulled back
from $f_i$ along a map $R_i\to D_i$ over $M_i$. The map $X_i\to M_i$ is induced by the
preceding pair of maps. The last filling in $F_n(X_n)$ remains unrestricted.
\end{prop}
\begin{proof}
Proceed from $i=0$ upwards. Once the earlier choices have the required form, refine
$R_i$ by the pullback of $D_i\epi M_i$. The difference $f_i-b_i$ has zero boundary and
hence lifts after further refinement to some $c\in F_{i+1}$. Pull back all later covers
along the resulting maps of overlaps. Replacing $b_i$ by $f_i$ requires the correction
$\pr_2^*c-\pr_1^*c$ to $b_{i+1}$. This correction is defined on the new $X_{i+1}$
itself, so its two restrictions at the following step agree. All later equations
persist. When $i+1=n$ the correction is already global on the new terminal base.
\end{proof}

In particular for $F_1=G$ and an epimorphism $F_2\epi J'$, termination at two is
equivalent to the existence of the following data.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A surjection $R\epi S$ and a lift $R\to Y$.
\item A surjection $T\epi R\times_S R$ and a map $v:T\to E$ with the prescribed endpoints.
\item A section of $F_2$ on $T\times_{R\times_S R}T$ mapping to the difference of the
two images of $[v]$ in $G$.
\end{enumerate}
The proposition gives necessity, and the data directly give a terminating sequence. The
same assertion holds for $\Q[E]$ and $J$ in place of $G$ and $J'$.

For example, let $P'=E\times_{Y\times_S Y}E$ and let $h:\Q[P']\to J'$ be the difference
of the two edge images. A lift of $h$ to $F_2$ suffices, with $R=Y$ and $T=E$. Such a
lift exists for $\Q[P']\oplus J'\to J'$ with components $h$ and the identity. It also
suffices to lift $h$ after replacing $E$ by a cover of $E$ in both factors. In
particular, a failure to choose a single generator on the overlap would leave the
possibility of a general last filling undecided.

\subsection{Compact parameter spaces for relations}

Fix the free terms $F_0=\Q[Y]$ and $F_1=\Q[E]$. The next reduction replaces arbitrary
later differentials by families of finite relations. A word in $\bigoplus_i\Q[D_i]$ is a
finite list of indices and rational coefficients, with arguments varying in the product
of the indicated $D_i$. Include the empty word.

\begin{prop}\label{abs:prop:reduce}
Every exact continuation receives a chain map, identical through degree one, from an
exact continuation of the following form. For each $n\ge2$ and each word $w$ in degree
$n-1$, let $Z_w$ be the closed space of arguments for which its boundary vanishes.
Choose a compact covering surjection $T_w\epi Z_w$ and set
\[
                  F_n^{\mathrm{new}}=\bigoplus_w\Q[T_w],
\]
sending each generator to the indicated word. All covers may be taken to be pullbacks of
$p:Y\epi S$. If some continuation admits no finite termination, then one of this form
admits none.
\end{prop}
\begin{proof}
Inductively, on each generator space the differential is a fixed finite word of
continuous maps to earlier generator spaces. This holds at the outset for the two
endpoint maps. Applying the differential to a word again gives such a word. Its
vanishing at a point means that the terms can be partitioned into groups with common
component index, equal arguments and coefficient sum zero. For each possible partition
the equality conditions are closed, so the finite union $Z_w$ is compact. The
corresponding finite closed cover shows that the word has zero boundary as a sheaf
section on $Z_w$.

Conversely any section in the kernel is locally a word with its arguments in the
corresponding $Z_w$, by the description of free sheaves and finite sums on a test. After
a further cover it lifts to $T_w$. This proves exactness for any choice of these covers.
There are countably many word types in each degree.

Given the comparison below degree $n$, the universal word over $Z_w$ maps to a cycle in
the prescribed complex. Exactness gives a compact cover on which it lifts to degree $n$.
By Lemma~\ref{lem:llpo} we can refine this cover by a pullback of $p$, using a
reindexing of its countable coordinates. The resulting lifts define the comparison in
degree $n$ on the free generators. This constructs the chain map. Applying it to every
section of a terminating procedure preserves the equations and the termination level,
proving the last assertion.
\end{proof}

\subsection{A uniform bound by diagonalization}

The required covers can vary with the desired length of the obstruction. A single exact
complex can record countably many such choices.

\begin{theorem}\label{abs:thm:diagonal}
With $F_0=\Q[Y]$, $F_1=\Q[E]$ and the indicated differentials, the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every exact continuation admits some finite termination.
\item There is an integer $b$ such that every exact continuation admits termination by stage $b$.
\item There is such a uniform bound for the compact word constructions of
Proposition~\ref{abs:prop:reduce}.
\end{enumerate}
Hypercompleteness of $\E_0$ implies these statements. In particular, if for arbitrarily
large $b$ one can prevent termination through $b$ by choosing the compact word covers up
to that degree, then $\E_0$ fails to be hypercomplete.
\end{theorem}

\begin{proof}
Countable products are exact in $\A$. Indeed to lift a section along a product of
epimorphisms, take one compact covering surjection for each component. Their countable
fiber product still belongs to $\St$ and covers the given test.

Suppose (ii) fails. For each $b\ge2$ choose an exact continuation $F^{(b)}$ without
termination through $b$. Recall that $J=\ker(\Q[E]\to\Q[Y])$. Keep the common terms in
degrees zero and one, and put
\[
      F_2=J\times_{\prod_b J}\prod_b F^{(b)}_2,\qquad
      F_n=\prod_b F^{(b)}_n\quad(n\ge3),
\]
where $J$ maps diagonally. Map $F_2$ to $F_1$ through $J$ and give the map from $F_3$
zero $J$-component. The projection $F_2\to J$ is an epimorphism by product exactness.
Its kernel is the product of the individual kernels, hence the image of $F_3$, and
exactness in higher degrees follows by products. This continuation maps to each
$F^{(b)}$ identically through degree one. Termination at $n$ would give termination at
$n$ for every $b\ge\max(2,n)$, a contradiction. Thus (i) implies (ii). Restriction gives
(iii), and the comparison of Proposition~\ref{abs:prop:reduce} takes (iii) back to (ii).

Under hypercompleteness the infinitely connected object $aP$ of
Proposition~\ref{abs:prop:vertical} would be terminal in the slice, proving (i). Any
choice through degree $b$ can be extended by taking the last kernel in degree $b+1$ with
its inclusion and zeros thereafter. Consequently a failure of every uniform bound at
finite stages gives one infinitely connected object without a section by the product
construction.
\end{proof}

The fiber product in degree two is what forces a common early choice for every
projection. Theorem~\ref{abs:thm:diagonal} concerns termination with the two prescribed
rational terms of \eqref{abs:eq:resolution}. It does not assert that these terms
obstruct all finite lengths. We finish with a direct obstruction for the chain groups of
Part~\ref{part:main}.

\Needspace{14\baselineskip}
\subsection{Sheafifying the individual chain groups}

The last chain used in Theorem~\ref{hyp:thm:main} was a finite list on clopen pieces. A
section of a free sheaf may require an arbitrary cover to admit such a presentation. We
can still control its support at the point of the final insertion.

\begin{prop}\label{abs:prop:sheafchains}
On $\St/S$ replace the terms of \eqref{hyp:eq:chain} by the associated sheaves of
$\FF$-vector spaces. The resulting augmented complex is exact. Its procedure over the
constant generator $1$ admits no finite termination, even with an arbitrary section of
the associated sheaf as the last chain.
\end{prop}

\begin{proof}
Write $\widetilde F_i$ for the associated sheaves. Locally represent a cycle by a
presheaf section, then refine so that its boundary vanishes in the presheaf.
Lemma~\ref{hyp:lem:cone} supplies a local primitive, proving exactness. For $i\ge0$,
\eqref{hyp:eq:chain} identifies $\widetilde F_i$ with the free sheaf on $N_i$ over $S$,
since adjoining clopen decompositions leaves the sheafification unchanged. At a point
its value is the vector space on the actual fiber, since covers of the point split.

Suppose a procedure terminates at $n$, using the identity cover and a zero one-chain to
reach $n=1$ if necessary. Apply the normalization of Proposition~\ref{abs:prop:normal}
over $\FF$ in the slice with constant target. Choose $N_0$ first and at each later stage
the new simplices over the boundary \eqref{hyp:eq:globe}. We obtain the lower maps of
Proposition~\ref{hyp:prop:normal} and a terminal section of $\widetilde F_n(X_n)$. Form
the maps $\varphi_r,w_r$ of Section~\ref{hyp:sec:final} and pull the section back to the
last double overlap $P$.

A finite compact cover presenting the section gives a uniform bound on its pointwise
support. Moreover for any clopen of $N_n$, the sum of the coefficients there is locally
constant on $P$ since its indicator induces a morphism to the discrete coefficient
sheaf.

Restrict to the admissible pairs of Lemma~\ref{hyp:lem:insert} oriented $0,1$ at every
active position. Such pairs exist with empty active set and insertion preserves the
orientation. Choose one with maximal support size $m$, and let $A$ be its finite active
set. Choose distinct $a,b$ outside $\bigcup_{l\in A}B_l$ whose label vectors agree on
all $m$ terms in every state. This is possible by finiteness. Take disjoint clopen
neighborhoods of the terms on which all these equalities persist. At nearby pairs each
neighborhood still has coefficient sum one. By maximality, on nearby oriented admissible
pairs each contains a single support term, with none outside. When $m=0$, maximality
alone gives the same conclusion.

Insert a fresh $j$ as in \eqref{hyp:eq:last}. The final active set is $A\cup\{j\}$, with
nonempty complement. Orientation gives \eqref{hyp:eq:pair} at all old positions and at
$j$. Tracing the earlier parameters down the tower gives \eqref{hyp:eq:inc1} and
\eqref{hyp:eq:inc2}. Thus Lemma~\ref{hyp:lem:states} still applies. At the last stage
every detection outside $A\cup\{j\}$ vanishes. No element of $A$ is incident to $a$ or
$b$. Consequently a detection at $j$ would force opposite bits at $a,b$ on a support
term, contrary to the preserved equalities. The functional at $j$ therefore takes value
zero on the boundary of the last chain and value one on its prescribed boundary.
\end{proof}

\section{The two conditions for completeness}\label{sec:synthesis}

For the cover $Y\to S$, the powers of the rational extension class
remain visible in every finite degree, even though the telescope
of Theorem~\ref{abs:thm:self} vanishes. The passage to an obstruction
in ordinary sheaves used a different feature of the cover. On
each double overlap the two lifts can be made to disagree in a
way that reproduces the original choice problem. This allowed us
to obstruct the last chain at whatever depth a proposed section
might require.

In the light model the resulting example can be written as one map,
\[
       Z=|yU_\bullet|_{\E_0}\longrightarrow
          \lim_{n\ge0}\tau_{\le n}^{\E_0}Z\simeq yS.
\]
Its fibers satisfy every finite connectivity test in
Section~\ref{sec:models}. An internal assertion that these fibers
are contractible would supply the missing section. This identifies
the role of the Whitehead principle in the characterization by
Cantor space.

\begin{corollary}\label{cor:synthesis}
Let $\X$ be a nondegenerate Grothendieck $\infty$-topos satisfying
\textup{(A1)--(A3)} and the external covering condition
\eqref{eq:gen}. Then $\X\simeq\E$ if and only if the Whitehead
principle \eqref{hyp:eq:whitehead} holds in universes large enough
to classify every family under consideration. Axiom \textup{(A4)}
does not suffice in place of this principle.
\end{corollary}
\begin{proof}
Given an infinitely connected map, classify its fibers in the
context of its target. The premise of \eqref{hyp:eq:whitehead}
holds in that context. Its conclusion makes the map an equivalence.
Thus $\X$ is hypercomplete, and Theorem~\ref{thm:gen} applies.
Conversely, Corollary~\ref{hyp:cor:internal} gives the principle
in $\E$. The ordinary model $\E_0$ has the same Cantor covers and
satisfies all four axioms by Proposition~\ref{prop:sound}, yet
the displayed map has no section there.
\end{proof}

The external hypothesis has a separate function. With componentwise
universes $\E\times\E$ satisfies exactly the same closed internal
sentences as $\E$. But its Cantor object has a point in each
component, so it admits no map to $(\unit,\zero)$. In particular
no coproduct of copies of Cantor space covers this noninitial
object. Internal validity can force the missing section without
determining which objects generate the model.

\appendix

\section{Restriction from Dedekind cubes to chains}\label{app:base}

The comparison in Section~\ref{sec:cobar} uses a classical equivalence between Dedekind
cubical types and spaces, announced by Buchholtz \cite{Buchholtz}. We give a lifting
proof for the base in which all monomorphisms are cofibrations. The point requiring care
is that a cubical set can identify two cubes by relations that have no counterpart among
the faces of a single cube.

Let $B_m=[1]^m$ with the product order. Take all monotone maps between the $B_m$ as cube
maps and write $I=yB_1$. The operations $\min$ and $\max$ supply connections and
$yB_m\times I=yB_{m+1}$, as required by CHS Assumption~1. In the idempotent completion
each chain $[n]$ is a retract of $B_n$. The section sends $k$ to a string of $k$ ones
followed by zeros, and the retraction adds the coordinates. Presheaves extend to the
completion by taking images of idempotents. Restriction to the full subcategory of
chains has adjoints
\[
 j_!\dashv j^*\dashv j_*,
 \qquad j^*j_!\cong\id\cong j^*j_*,
 \qquad (j_*Z)(B_m)=\sSet(NB_m,Z)
\]
as in \cite{SW}. In particular $j^*$ preserves limits and colimits and takes $I$ to $\Delta[1]$.

A box fibration is a map with the right lifting property against
\[
       (K\times\{e\})\cup(U\times I)\into K\times I,
       \qquad U\into K\text{ a monomorphism},\quad e=0,1.
\]
Here we work in the base category of cubical sets. The following
use of its classifier of all monomorphisms makes no assertion
about arbitrary monomorphisms of internal diagrams. In the base
this lifting property gives uniform fillers. Fix the
endpoint and form the presheaf of problems, recording on a cube a sieve and a box with
that sieve as side. The universal side is the subpresheaf on which the sieve is maximal.
Fill the universal problem for this monomorphism. Pulling this filler back along the
classifying map of each problem gives a uniform choice of solutions. Conversely uniform
fillers solve arbitrary boxes. Omitting the interval gives the corresponding argument
for lifting against monomorphisms.

\begin{lemma}\label{lem:transfer}
Restriction $j^*$ takes box fibrations to Kan fibrations, and $j_*$ takes Kan fibrations
to box fibrations in the classical metatheory.
\end{lemma}
\begin{proof}
Write $D_n=j_!\Delta[n]$. Its cubes are monotone maps to $[n]$. The image under $j_!$ of
the $k$-th horn is the subpresheaf of maps missing some vertex other than $k$. Indeed
the constituent faces and their intersections have exactly these images and
intersections in $D_n$, and $j_!$ preserves their colimit. The same argument applies to
boundaries.

The order homotopies
\[
                   \operatorname{const}_k\ \leq\ \max(-,k)\ \geq\ \id_{[n]}
\]
preserve the horn, since the only vertex they can add to the image is $k$. Pull a
lifting problem on $D_n$ along these homotopies. The constant end has the given solution
at $k$. Two successive box lifts, using the prescribed horn as side, give the solution
at the identity. Adjunction gives the first assertion. For the second, $j^*$ takes the
box inclusion to the pushout product of a simplicial monomorphism with an endpoint
inclusion. This is anodyne in the classical Kan--Quillen model structure, so the other
adjunction applies.
\end{proof}

We also need to reflect trivial fibrations. The argument below first bounds the size of
a finite poset through which each generating cube factors. This bound decreases whenever
a cube misses a value, even if that cube has very large dimension.

\begin{lemma}[Lifting reflection]\label{lem:lift}
Let $p:E\to Y$ be a box fibration for which $j^*p$ is a trivial Kan fibration. Then $p$
has the right lifting property against every cubical monomorphism.
\end{lemma}
\begin{proof}
For a cubical set $K$ put $M_K=j^*(E^K)$ and $N_K=j^*(Y^K)$. Let $G(K)$ assert that
$q_K:M_K\to N_K$ is a trivial Kan fibration. In particular $G(\unit)$ holds by
hypothesis.

\head{Relative lifting.}
For any monomorphism $A\into C$, the map
\begin{equation}\label{eq:rel}
                 M_C\longrightarrow M_A\times_{N_A}N_C
\end{equation}
is a Kan fibration. Before restriction it is a box fibration, since taking the pushout
product of a box with $A\into C$ gives a box whose side is the pushout product of two
monomorphisms. Apply Lemma~\ref{lem:transfer}. If $G(A)$ and $G(C)$ hold, projection of
the target to $N_C$ is a trivial fibration, and its composite with \eqref{eq:rel} is
$q_C$. Two-out-of-three then makes \eqref{eq:rel} trivial as well. In particular a
boundary lifting problem for $q_C$ can be solved while retaining a solution already
given on $A$.

Consequently $G$ passes to pushouts $C\amalg_A B$ with $A\into C$ mono when it holds on
all three entries. Solve first on $B$ and then on $C$ relative to $A$. Similarly, along
a sequence of monomorphisms one can extend a solution successively, proving closure
under sequential unions.

The property $G$ holds for constant sets by taking products of $j^*p$. It also holds for
$K$ deforming onto a constant set by an interval homotopy. Indeed a boundary problem
asks for a lift on $D_n\times K$ with side $j_!\partial\Delta[n]\times K$. Solve it on
the retract and pull back along the retraction. The homotopy from this end to the
identity moves the base map and the prescribed side together. A box lift gives the
required solution at the identity.

\head{Subquotients with a finite bound.}
For a finite poset $Q$ let $V(Q)(B_m)=\Hom_{\mathrm{Pos}}(B_m,Q)$. We prove $G(X)$ for each presentation
\[
       S\subseteq\coprod_{i\in J}V(Q_i),\qquad
       q:S\epi X,\qquad |Q_i|\le d,
\]
where $q$ is degreewise onto. Induct on $d$. If $d=0$, $X$ is empty. Write $S_i$ for the
$i$-th summand of $S$. Call a cube $(i,u)$ full if $u:B_m\to Q_i$ is onto. The nonfull
cubes form a subpresheaf $P$ covered by the coproduct of the subpresheaves
\[
                 S_i\cap V(Q_i\setminus\{a\}),\qquad a\in Q_i .
\]
Every quotient of a subpresheaf of $P$ thus admits a presentation with bound $d-1$, by
first pulling the cover back to the subpresheaf. In particular $B=q(P)$ satisfies $G$.

Let $U\subseteq S$ be generated by the full cubes. Whenever a full cube occurs in $S_i$,
its target has a least element $b_i=u(0)$. On this component let $h_i$ take the value
$b_i$ at time zero and the original value at time one. This pointwise prescription is
monotone. More precisely, for any full $u:B_m\to Q_i$, restriction $g:B_\ell\to B_m$ and
$t:B_\ell\to[1]$,
\begin{equation}\label{eq:slide}
 h_i(ug,t)=u(g\wedge t),\qquad
 (g\wedge t)_r(x)=\min\{g_r(x),t(x)\}.
\end{equation}
Thus the homotopy stays in $U$.

Form a quotient $r:U\epi C$ by the presheaf equivalence relation generated by pairs of
full cubes of the same dimension with equal image under $q$. Write $v_C:C\to X$ for the
induced map. The important feature of \eqref{eq:slide} is that on a common restriction
of two generating cubes the same substitution $g\wedge t$ works on both, even in
different components. Hence the homotopy descends to $C$. It contracts $C$ onto the
constant set of images of the vertices $b_i$ and fixes those vertices, so $G(C)$ holds.

\head{The remaining identifications.}
Set
\[
 \begin{aligned}
 A&=v_C^{-1}(B),\qquad D'=r(U\cap P),\\
 K&=\langle r(i,u)\mid (i,u)\text{ full and }q(i,u)\in B\rangle ,
 \end{aligned}
\]
where brackets denote the generated subpresheaf. Then
\[
                     A=D'\cup K,\qquad X\cong C\amalg_A B .
\]
For the first equality take a representative in $U$ and distinguish whether it is full.
For the pushout, full representatives with common image have already been identified in
$C$, nonfull ones in $B$, and a mixed pair is identified along $A$. This accounts also
for restrictions that cease to be full.

Formula \eqref{eq:slide} preserves $K$, giving a contraction onto its corresponding
constant set of vertices. Thus $G(K)$ holds. Both $D'$ and $D'\cap K$ are subquotients
of $P$, so the smaller bound applies to them. The pushout describing the union proves
$G(A)$, and the second pushout proves $G(X)$.

\head{Removal of the bound.}
For arbitrary $X$ let $X_n$ be the image of
\[
                 \coprod_{x\in X(B_n)}yB_n\longrightarrow X .
\]
The projection $B_{n+1}\to B_n$ has a section, so $X_n\subseteq X_{n+1}$, and the union
is $X$. Each $X_n$ satisfies the bounded assertion with $d=2^n$. Sequential closure
proves $G(X)$. Now \eqref{eq:rel} is a trivial fibration for every $A\into C$. Its
surjectivity on vertices is exactly the required lifting property.
\end{proof}

\begin{prop}\label{prop:base}
On fibrant objects $j^*$ and $j_*$ give a relative equivalence between Dedekind cubical
sets with all monomorphisms as cofibrations and Kan complexes. Weak equivalences on the
two sides are respectively cubical homotopy equivalences and weak homotopy equivalences.
\end{prop}
\begin{proof}
For fibrant $A$ set $Z=j_*j^*A$ and factor the unit $u:A\to Z$ through the mapping path object
\[
        A\xrightarrow{c}P=A\times_{u,Z,\mathrm{ev}_0}Z^I
                   \xrightarrow{p=\mathrm{ev}_1}Z,
\]
where $c$ uses constant paths. The endpoint pair fibration for $Z$ and fibrancy of $A$
imply that $p$ is a box fibration. Since $j^*$ preserves products, adjunction gives
$(j_*K)^I\cong j_*(K^{\Delta[1]})$. The map $j^*u$ identifies with the identity under
the counit, so $j^*p$ is endpoint evaluation on the path object of the Kan complex
$j^*A$, a trivial fibration.

By Lemma~\ref{lem:lift} choose a section $s$ of $p$. For $g=\pr_A s$ the path coordinate
gives $ug\simeq\id_Z$. Lift against $A\times\partial I\into A\times I$ with endpoints
$c$ and $su$ over the constant homotopy of $u$. Projection to $A$ gives $gu\simeq\id_A$.

The counit is an isomorphism. Both functors preserve products and intervals, so they
preserve homotopy equivalences, and weak equivalences between Kan complexes are homotopy
equivalences. Choose fillers on the $j_*K$ by classical choice in the ambient universe.
Since morphisms need not preserve fillers, the functors with these choices and the
natural unit and counit give the relative equivalence.
\end{proof}

\begin{lemma}[Detection in families]\label{lem:fibers}
A map of fibrant families over a cubical base $B$ is an equivalence over $B$ if it is an
equivalence on each vertex fiber.
\end{lemma}
\begin{proof}
The proposition that the given map is an equivalence forms a fibrant family over $B$
with contractible vertex fibers. Its restriction to chains is a Kan fibration with
contractible vertex fibers. To see triviality without assuming a fibrant base, pull back
to each simplex. Lift the contraction of the simplex to its last vertex starting with
the identity of the total space. The end map lands in that vertex fiber, and the lifted
homotopy restricts on this fiber to a homotopy within the fiber. Hence the total space
is homotopy equivalent to the fiber and is contractible. The pullback over the simplex
is therefore a trivial Kan fibration. This solves every boundary problem over its base
simplex. Lemma~\ref{lem:lift} now supplies a section of the original family, as
required.
\end{proof}

The metatheory enters at distinct steps. Lemma~\ref{lem:cobar} uses the CHS operations,
and on a constant site one may take simultaneous levelwise witnesses as data. The
comparison with ordinary tests uses classical choices of representatives. The lifting
argument uses the classical Kan--Quillen theory for arbitrary monomorphisms. Classically
all monomorphisms are levelwise decidable, as required by CHS Definition~2, whereas the
constructive theory of \cite{GSS} distinguishes its cofibrations from arbitrary
monomorphisms. Thus the passage from boxes to simplicial lifting problems in
Lemma~\ref{lem:transfer} would require a separate justification in intuitionistic
Zermelo--Fraenkel set theory.

\clearpage
\phantomsection

\end{document}